\documentclass[reqno, 10pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,amsfonts,mathrsfs}
\usepackage{fullpage}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{makecell}
\usepackage{listings}
\usepackage{bbm}

\definecolor{codegreen}{rgb}{0,0.6,0}
\definecolor{codegray}{rgb}{0.5,0.5,0.5}
\definecolor{codepurple}{rgb}{0.58,0,0.82}
\definecolor{backcolour}{rgb}{0.95,0.95,0.92}

\lstdefinestyle{mystyle}{
  backgroundcolor=\color{backcolour},   commentstyle=\color{codegreen},
  keywordstyle=\color{magenta},
  numberstyle=\tiny\color{codegray},
  stringstyle=\color{codepurple},
  basicstyle=\ttfamily\footnotesize,
  breakatwhitespace=false,         
  breaklines=true,                 
  captionpos=b,                    
  keepspaces=true,                 
  numbers=left,                    
  numbersep=5pt,                  
  showspaces=false,                
  showstringspaces=false,
  showtabs=false,                  
  tabsize=2
}

\usepackage{listings}
\usepackage[colorlinks=true,
linkcolor=violet,
anchorcolor=blue,
citecolor=violet
]{hyperref}
\allowdisplaybreaks % allow equations break between two pages
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{conjecture*}{Conjecture}
\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem*{remark*}{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cZ}{\mathcal{Z}}

\newcommand{\cS}{\mathcal{S}}

\newcommand{\cU}{\mathcal{U}}

\newcommand{\ov}[1]{\overline{#1}}

\DeclareMathOperator{\sm}{sm}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\wh}[1]{\widehat{#1}}

\newcommand{\pmat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\usepackage{colonequals}
\author{\textbf{Runbo Li}}
\address{Department of Mathematics, Imperial College London, London SW7 2AZ, UK}
\email{runbo.li26@imperial.ac.uk, runbo.li.carey@gmail.com}

\makeatletter
\@namedef{subjclassname@2020}{\textup{}2020 Mathematics Subject Classification}
\makeatother

\title[]{Divisor functions in arithmetic progressions up to $1/2 + 10^{-8}$ with fixed residue classes}
\subjclass[2020]{\textbf{11N37}, \textbf{11N69}, \textbf{11L05}, \textbf{11B30}}
\keywords{\textbf{Divisor functions}, \textbf{Arithmetic progressions}, \textbf{Bombieri--Vinogradov theorem}, \textbf{Gowers norms}}

\begin{document}

\begin{abstract}
For fixed integers $a \neq 0$ and $k \geqslant 1$, we prove that
$$
\sum_{\substack{q \leqslant x^{1/2 + 10^{-8}} \\ (q, a) = 1}} \max_{y \leqslant x} \left| \sum_{\substack{n \leqslant y \\ n \equiv a (\operatorname{mod} q)}} d_k(n) - \frac{1}{\varphi(q)} \sum_{\substack{n \leqslant y \\ (n, q) = 1}} d_k(n) \right| \ll \frac{x}{(\log x)^A},
$$
where $d_k$ denotes the $k$-fold divisor function. For $k \geqslant 4$, this extends the range $q \leqslant x^{1/2} (\log x)^{-B}$ of the classical estimate of Bombieri--Vinogradov type, without any restriction on the factorization of the moduli. The main input is an estimate for a convolution of three sequences in a fixed residue class, which comes from the method of third-order uniformity for primes in a fixed residue class. We give a complete account of this method.
\end{abstract}

\maketitle

\tableofcontents

\newpage
\section{Introduction}

\subsection{Background}
For an integer $k \geqslant 1$, let $d_k(n)$ denote the number of ways of writing $n$ as an ordered product of $k$ positive integers, so that $d_1 = 1$ and $d_2 = \tau$ is the divisor function. For coprime integers $a$ and $q \geqslant 1$ and for $y \geqslant 1$ we put
$$
D_k(y; q, a) := \sum_{\substack{n \leqslant y \\ n \equiv a (\operatorname{mod} q)}} d_k(n), \qquad D_k(y; q) := \sum_{\substack{n \leqslant y \\ (n, q) = 1}} d_k(n), \qquad \Delta_k(y; q, a) := D_k(y; q, a) - \frac{D_k(y; q)}{\varphi(q)}.
$$
The distribution of $d_k$ in arithmetic progressions is a classical problem. One expects that $\Delta_k(x; q, a)$ is small compared with $x/\varphi(q)$ for all $q \leqslant x^{1 - \varepsilon}$. For $k = 2$, Selberg and Hooley showed that this is true for every individual modulus $q \leqslant x^{2/3 - \varepsilon}$. For $k = 3$, Friedlander and Iwaniec \cite{FriedlanderIwaniecd3} were the first to go beyond $x^{1/2}$ for individual moduli, with the exponent $1/2 + 1/230$. This was improved to $1/2 + 1/82$ for individual moduli and $1/2 + 1/42$ on average over the moduli with a fixed residue class by Heath-Brown \cite{HeathBrownd3}, to $1/2 + 1/46$ for individual prime moduli and $1/2 + 1/34$ on average for prime moduli by Fouvry, Kowalski and Michel \cite{FouvryKowalskiMicheld3}, and to $1/2 + 1/30$ for individual square-free and prime power moduli by Sharma \cite{Sharmad3}. The averaged result in \cite{FouvryKowalskiMicheld3} was generalized to all moduli in \cite{ClaudeI3}.

For $k \geqslant 4$, no estimate for individual moduli beyond $x^{1/2}$ is known. On average over the moduli, from the generalized Bombieri--Vinogradov theorem, we have
\begin{equation}\label{eq:BVdk}
\sum_{q \leqslant x^{1/2} (\log x)^{-B}} \max_{(a, q) = 1} \max_{y \leqslant x} \left| \Delta_k(y; q, a) \right| \ll \frac{x}{(\log x)^A}.
\end{equation}
Beyond $x^{1/2}$, Fouvry and Radziwi{\l}{\l} [\cite{FouvryRadziwill1}, Corollary 1.2] proved that, for a fixed non-zero residue class $a$ and for all moduli $q \sim Q \leqslant x^{17/33 - \varepsilon}$,
$$
\sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \Delta_k(2x; q, a) - \Delta_k(x; q, a) \right| \ll_{\varepsilon} \frac{x}{(\log x)^{1 - \varepsilon}},
$$
which saves about $(\log x)^{k - \varepsilon}$ over the trivial bound. The exponent $17/33$ was improved by Wright \cite{Wright26}, Pascadi \cite{Pascadi2026}, Arzeno \cite{ArzenoKL2} and Pouly \cite{Pouly13}. For moduli with suitable factorization properties, much stronger results are available, see Wei, Xue and Zhang \cite{WeiXueZhangdk} for smooth moduli and Nguyen \cite{NguyenThesis} for more results.

For primes, Pouly \cite{PoulyBV1} (Version 1) first proved that for fixed $a \neq 0$ there exists an $\eta > 0$ such that
$$
\sum_{\substack{q \leqslant x^{1/2 + \eta} \\ (q, a) = 1}} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}.
$$
The initial argument of Pouly bounds the Gowers norm of order seven of a convolution by means of the bilinear estimate of Pei \cite{Pei}. Li \cite{LRBBV319} showed that $\eta = 2^{-2^{319}}$ is acceptable. Pouly \cite{PoulyBV2} (see also Version 3 of \cite{PoulyBV1}) improved it to $2^{-2^{52}}$. Pouly \cite{PoulyBV3} improved it again to $10^{-17}$. Zhou \cite{WilliamZhou} improved it to $10^{-8}$. Pouly \cite{PoulyBV4} improved it again to $1/96000$. The heart of these arguments is an estimate for a product $u v n$ of three sequences in a fixed residue class, where $u v$ and $n$ have size close to $\sqrt{x}$, and where only the sequence of $n$ is assumed to be well distributed in arithmetic progressions to small moduli.

\subsection{Main Results}
The main purpose of this paper is to prove the following estimate for the $k$-fold divisor functions.
\begin{theorem}\label{thm:main}
Let $a$ be a fixed non-zero integer, let $k \geqslant 1$ be a fixed integer and let $A > 0$. Then,
$$
\sum_{\substack{q \leqslant x^{1/2 + 10^{-8}} \\ (q, a) = 1}} \max_{y \leqslant x} \left| \sum_{\substack{n \leqslant y \\ n \equiv a (\operatorname{mod} q)}} d_k(n) - \frac{1}{\varphi(q)} \sum_{\substack{n \leqslant y \\ (n, q) = 1}} d_k(n) \right| \ll_{a, k, A} \frac{x}{(\log x)^A}.
$$
\end{theorem}
\begin{remark*}
The proof gives the same estimate with $x^{1/2 + 10^{-8}}$ replaced by $x^{1/2 + \eta}$ for every fixed $0 < \eta < 1/96000000$, with the implied constant depending also on $\eta$. For $k = 2$ and $k = 3$ much stronger results are known, as described above, and for $k = 1$ the estimate is elementary. For $k \geqslant 4$, the estimate improves the range $x^{1/2} (\log x)^{-B}$ of \eqref{eq:BVdk}, and it saves an arbitrary power of $\log x$, in contrast with the estimate of Fouvry and Radziwi{\l}{\l} \cite{FouvryRadziwill1}, whose range $x^{17/33 - \varepsilon}$ is much longer. One should be able to improve the exponent further using the methods in \cite{PoulyBV4}.
\end{remark*}

The arithmetic input is the following estimate, in which a convolution $u v$ of two arbitrary sequences is multiplied by a sequence $\xi_n$ which is well distributed in arithmetic progressions to small moduli. We say that a complex sequence $(\xi_n)$ supported on $n \sim N$ satisfies the \textit{Siegel--Walfisz condition} if there is a constant $B_1 \geqslant 0$ such that for every interval $\mathcal{I} \subseteq (N, 2N]$, every $j, k \geqslant 1$, $(b, k) = 1$ and every $A > 0$ we have
\begin{equation}\label{eq:SW}
\left|\sum_{\substack{n \in \mathcal{I} \\ n \equiv b (\operatorname{mod} k) \\ (n, j) = 1 }} \xi_n - \frac{1}{\varphi(k)} \sum_{\substack{n \in \mathcal{I} \\ (n, j k) = 1}} \xi_n \right| \ll_A \frac{N \tau(j)^{B_1}}{(\log N)^A}.
\end{equation}
\begin{theorem}[Central estimate]\label{thm:central}
Let $a$ be a fixed non-zero integer, and let $0 < \delta_0 < 1/96000000$ and $A, B_0, B_2 > 0$ be fixed. Let $Y$ be large and let $U, V, N, Q \geqslant 1$. Put $M := U V$, and suppose that $M N = Y^2$ and
\begin{equation}\label{eq:centralrange}
\min(U, V) \geqslant M^{3/10}, \qquad Y \leqslant M \leqslant Y^{1 + 2 \delta_0}, \qquad Y (\log Y)^{- B_0} \leqslant Q \leqslant Y^{1 + 2 \delta_0}.
\end{equation}
Let $\alpha_u, \beta_v, \xi_n$ be complex sequences supported on $u \sim U$, $v \sim V$ and $n \sim N$ respectively, with $|\alpha_u| \leqslant \tau(u)^{B_2}$, $|\beta_v| \leqslant \tau(v)^{B_2}$ and $|\xi_n| \leqslant \tau(n)^{B_2}$, and suppose that $\xi_n$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
\begin{equation}\label{eq:central}
\sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \sum_{u, v, n} \alpha_u \beta_v \xi_n \left( \mathbbm{1}_{u v n \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(u v n, q) = 1}}{\varphi(q)} \right) \right| \ll \frac{Y^2}{(\log Y)^{A}},
\end{equation}
where the implied constant depends on $a$, $\delta_0$, $A$, $B_0$, $B_2$ and the constants in \eqref{eq:SW}.
\end{theorem}

Theorem~\ref{thm:central} is the central estimate of \cite{WilliamZhou}, and the proof given there follows the method of Pouly \cite{PoulyBV1} in the form of \cite{LRBBV319}. Since the proofs in \cite{WilliamZhou} are rather condensed, we give a complete proof of Theorem~\ref{thm:central} in Sections~\ref{sec:det}--\ref{sec:central}. The constant $1/96000000$ arises as follows. Let $L = Y^{\lambda}$ be the length of the amplifier in Section~\ref{sec:amplification}. The amplification argument requires that the ratios $M/Y$ and $Q/Y$ are at most $E = L^{1/24}$, while the moduli which survive the amplification are controlled by the third-order Gowers norm of the remainder of a convolution after the subtraction of a model, which is at most $Y^{-c}$ with $c = 1.6 \cdot 10^{-5}$. The choice $\lambda = c/32 = 5 \cdot 10^{-7}$ then gives $E = Y^{\lambda/24}$, and the condition $Y^{2 \delta_0} \leqslant E$ is equivalent to $\delta_0 < \lambda/48 = 1/96000000$.

For the deduction of Theorem~\ref{thm:main} from Theorem~\ref{thm:central}, we decompose $d_k$ into a convolution of $k$ indicator functions of short intervals. A factor of intermediate size is treated by the estimate of Fouvry and Radziwi{\l}{\l} for unbalanced convolutions \cite{FouvryRadziwill1}. If there is no such factor, there are at most six large factors, and we apply either the estimates of Bombieri--Friedlander--Iwaniec, Maynard and Li for triple convolutions away from the centre \cite{BFI2} \cite{MaynardLargeModuliI} \cite{LRBMultilinear1}, or exponential sum estimates for at most three intervals, or Theorem~\ref{thm:central}. The combinatorics is the same as for the primes in \cite{WilliamZhou}, but no combinatorial identity is needed for $d_k$, and so the exponent does not depend on $k$.

\subsection*{Notation}
Throughout this paper, we always suppose that $x$, $X$ and $Y$ are sufficiently large real numbers, and $a$ is a fixed non-zero integer. We use both Landau and Vinogradov notations, and the notation $A \ll x^{o(1)} B$ means that $A \ll_{\epsilon} x^{\epsilon} B$ for every fixed $\epsilon > 0$. All displayed decimal numbers are exact. We write $e(t) := \exp(2 \pi i t)$, $e_q(t) := e(t/q)$, and $n \sim N$ for $N < n \leqslant 2N$. As usual, $\tau$, $\varphi$, $\mu$ and $\omega$ denote the divisor function, Euler's totient function, the M\"obius function and the number of distinct prime factors, $P^{-}(n)$ and $P^{+}(n)$ denote the least and the largest prime factor of $n$ (with $P^{-}(1) = \infty$ and $P^{+}(1) = 1$), and $(m,n)$ and $[m,n]$ denote the greatest common divisor and the least common multiple. If $(n,c)=1$, then $\ov{n}$ denotes an inverse of $n$ modulo $c$; for complex numbers a bar denotes complex conjugation, and $\cC$ denotes the operator of complex conjugation. A function is called \textit{$1$-bounded} if all its values have modulus at most $1$. For a real number $t$, $\|t\|$ denotes the distance from $t$ to the nearest integer. For $v \in \R^2$ we write $\|v\|$ for the Euclidean norm, $\|v\|_{\infty}$ for the maximum norm and $v^{\perp} := (-v_2, v_1)^{t}$, and $\det(v, w)$ denotes the determinant of the matrix with columns $v$ and $w$. For matrices, $\|g\|$ denotes the operator norm. The height of a rational number is the maximum of the absolute value of its numerator and its positive denominator in lowest terms. Functions defined on the integers take the value zero at non-integral arguments.

For a finite abelian group $G$ and $f : G \to \C$ we write $\E_{x \in G} f(x) := |G|^{-1} \sum_{x \in G} f(x)$. For a prime $p$ we identify an integer function supported on $(-p/2, p/2)$ with a function on $\F_p$, by means of the centred representatives, and for $f : \F_p \to \C$ we put
$$
\wh{f}(\xi) := \E_{x \in \F_p} f(x) e_p(-\xi x).
$$
For a function $f$ supported on the integers we also write $\wh{f}(\theta) := \sum_{n} f(n) e(-n \theta)$ for $\theta \in \R/\Z$; the meaning will always be clear from the context.

\section{Outline}\label{sec:outline}
\subsection{Paper structure}
Preliminary lemmas are collected in Section~\ref{sec:prelim}. Sections~\ref{sec:det}--\ref{sec:central} contain the proof of Theorem~\ref{thm:central}. In Section~\ref{sec:det} we prove an estimate for sums over pairs of integer columns with a fixed determinant, in which four functions of linear forms in the first column occur, and which only requires the third-order Gowers norms of two of these functions to be small. In Sections~\ref{sec:graph} and \ref{sec:cube} we prove an estimate for a third-order Gowers cube in which the vertex at the origin carries a convolution. In Sections~\ref{sec:model} and \ref{sec:uniformity} we construct a model for a convolution and prove that the difference between the convolution and its model has a small Gowers norm of order three. In Section~\ref{sec:amplification} we prove a power saving for the count of $m n \equiv a \pmod q$ when the weight of $m$ has a small Gowers norm of order three, and in Section~\ref{sec:central} we evaluate the contribution of the model and complete the proof of Theorem~\ref{thm:central}. In Section~\ref{sec:divisor} we deduce Theorem~\ref{thm:main}. Finally, in Appendix~\ref{app:constants} we collect the numerical constants and the verification of the case analysis of Section~\ref{sec:divisor}.

\subsection{The proof of Theorem \ref{thm:central}}
We describe the proof of Theorem~\ref{thm:central} in a simplified situation, ignoring coprimality conditions and factors $Y^{o(1)}$. Consider the sum
$$
\sum_{q \sim Q} \left| \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \xi_n \right|, \qquad M = N = Q = Y,
$$
where $F$ is a $1$-bounded weight. Following Duke, Friedlander and Iwaniec \cite{DFI97} and Pouly \cite{PoulyBV1}, we amplify the congruence by auxiliary primes $p$ of size $L = Y^{\lambda}$ and apply Cauchy--Schwarz inequality three times. This leads to sums of the shape
$$
\sum_{\det(v, w) = D} W(v, w) \prod_{i = 1}^{4} f_i(\lambda_i(v))
$$
over pairs of integer columns with a small fixed determinant $D$, where $W$ restricts $v$ and $w$ to a box and to residue classes, $\lambda_1, \ldots, \lambda_4$ are pairwise non-proportional linear forms, and the $f_i$ are $F$ or its conjugate. For a primitive column $v$, the admissible columns $w$ form a progression whose position is described by the coordinate $\langle w, v \rangle/\|v\|^2$ modulo the modulus of $W$. We expand this coordinate into Fourier modes. The zero mode leads to complete sums of four functions of linear forms in two variables over $\F_{p_0}$, which are controlled by the third-order Gowers norms of two of the functions. For a non-zero mode, we average over pairs of rational changes of basis $g, g'$ with denominator an auxiliary prime $P$. The integral corrections of the second column in the two bases produce the phase $e_P(C/(X_g X_{g'}))$ in two independent coordinates $X_g, X_{g'}$ modulo $P$, and a box average of this phase is small. These arguments are given in Section~\ref{sec:det}.

We then write the convolution $C = \alpha * \beta$ as $C = F + G$, where $G$ is a model built from Ramanujan sums of small modulus and a smooth cutoff in the logarithm of the variable. The model reproduces the large Fourier coefficients of $C$, so that the Fourier transform of $F$ is uniformly small, and hence $\|F\|_{U^2}$ is small. To pass to $\|F\|_{U^3}$, we bound the mixed cube in which the vertex at the origin carries $C$ and the other seven vertices carry $F$. If this cube is large, then a large proportion of the $h$ have a large Fourier coefficient of $C(x) \ov{F(x + h)}$ at a frequency $\xi(h)$. Since $C$ is a convolution, the frequencies satisfy a constraint along the progressions $h + m v$, and a dense bipartite graph analysis shows that many pairs of different $h$ have the same frequency. This contradicts the smallness of $\|F\|_{U^2}$. The contributions of the model at the other vertices are bounded by means of its multiplicative expansion.

Finally, the contribution of $F$ is bounded by the amplification argument, while the contribution of $G$ is evaluated in Section~\ref{sec:central} by means of the large sieve, the Siegel--Walfisz condition and the bounds of Bettin and Chandee \cite{BettinChandee} for trilinear forms with Kloosterman fractions.

\section{Preliminary Lemmas}\label{sec:prelim}
In this section we collect the lemmas which will be used in later sections.

\subsection{Gowers norms}
Let $G$ be a finite abelian group and let $j \geqslant 1$. For $f : G \to \C$ we define
\begin{equation}\label{eq:gowers}
\|f\|_{U^j(G)}^{2^j} := \E_{x, h_1, \ldots, h_j \in G} \prod_{\omega \in \{0,1\}^j} \cC^{|\omega|} f(x + \omega \cdot h),
\end{equation}
where $|\omega| = \omega_1 + \cdots + \omega_j$ and $\omega \cdot h = \omega_1 h_1 + \cdots + \omega_j h_j$. Thus $\|f\|_{U^1(G)} = |\E_x f(x)|$. For $y \in G$ we put $\Delta_y f(x) := f(x + y) \ov{f(x)}$. For a compactly supported bounded measurable function $f : \R \to \C$ we define $\|f\|_{U^j(\R)}$ by \eqref{eq:gowers}, with the average replaced by the integral with respect to Lebesgue measure.
\begin{lemma}\label{lem:gowersbasic}
Let $G$ be a finite abelian group, let $j \geqslant 1$ and let $f, f_{\omega} : G \to \C$.

$\operatorname{(i)}$. We have
$$
\left| \E_{x, h_1, \ldots, h_j \in G} \prod_{\omega \in \{0,1\}^j} \cC^{|\omega|} f_{\omega}(x + \omega \cdot h) \right| \leqslant \prod_{\omega \in \{0,1\}^j} \|f_{\omega}\|_{U^j(G)}.
$$
The same holds on $\R$.

$\operatorname{(ii)}$. We have $\|f\|_{U^j(G)} \leqslant \|f\|_{U^{j+1}(G)} \leqslant \max_x |f(x)|$.

$\operatorname{(iii)}$. If $j \geqslant 2$ and $\phi$ is a character of $G$, then $\|f \phi\|_{U^j(G)} = \|f\|_{U^j(G)}$. Consequently, if $g = \sum_{\phi} c_{\phi} \phi$, then $\|f g\|_{U^j(G)} \leqslant \|f\|_{U^j(G)} \sum_{\phi} |c_{\phi}|$.

$\operatorname{(iv)}$. We have $\E_{y \in G} \|\Delta_y f\|_{U^j(G)}^{2^j} = \|f\|_{U^{j+1}(G)}^{2^{j+1}}$.

$\operatorname{(v)}$. If $G = \F_p$, then $\|f\|_{U^2(\F_p)}^4 = \sum_{\xi \in \F_p} |\wh{f}(\xi)|^4$, and $\|f(c \cdot + e)\|_{U^j(\F_p)} = \|f\|_{U^j(\F_p)}$ for $c \in \F_p^{\times}$ and $e \in \F_p$.
\end{lemma}
\begin{proof}
These facts are standard. Part (i) is the Gowers--Cauchy--Schwarz inequality, which follows from $j$ applications of Cauchy--Schwarz inequality on pairs of opposite faces of the cube. Parts (ii), (iii) and (iv) follow directly from the definition \eqref{eq:gowers} and part (i), and part (v) follows from Parseval's identity and the definition.
\end{proof}

The following lemma shows that four functions of linear forms in two variables are controlled by the third-order Gowers norms of two of them.
\begin{lemma}\label{lem:fourforms}
Let $p$ be a prime and let $\lambda_1, \ldots, \lambda_4 : \F_p^2 \to \F_p$ be pairwise linearly independent linear forms. Then for all $1$-bounded functions $f_1, \ldots, f_4$ on $\F_p$ we have
$$
\left| \E_{v \in \F_p^2} \prod_{i = 1}^{4} f_i(\lambda_i(v)) \right| \leqslant \|f_1\|_{U^3(\F_p)} \|f_2\|_{U^3(\F_p)}.
$$
\end{lemma}
\begin{proof}
Choose $w \neq 0$ with $\lambda_4(w) = 0$, so that $\lambda_i(w) \neq 0$ for $i \leqslant 3$. Replacing $v$ by $v + s w$ and averaging over $s \in \F_p$, Cauchy--Schwarz inequality in $v$ removes the fourth function, and after the substitution $v \mapsto v - s w$ we obtain
$$
\left| \E_{v} \prod_{i = 1}^{4} f_i(\lambda_i(v)) \right|^2 \leqslant \E_{v} \left| \E_{s} \prod_{i = 1}^{3} f_i(\lambda_i(v) + s \lambda_i(w)) \right|^2 = \E_{h} \E_{v} \prod_{i = 1}^{3} g_{i, h}(\lambda_i(v)),
$$
where $g_{i, h} := \ov{\Delta_{h \lambda_i(w)} f_i}$. Since $\lambda_1, \lambda_2, \lambda_3$ are pairwise independent, there are $c_1, c_2, c_3 \in \F_p^{\times}$ with $c_1 \lambda_1 + c_2 \lambda_2 + c_3 \lambda_3 = 0$, and the triples $(\xi_1, \xi_2, \xi_3)$ with $\xi_1 \lambda_1 + \xi_2 \lambda_2 + \xi_3 \lambda_3 = 0$ are exactly the multiples $r(c_1, c_2, c_3)$. Hence, by Fourier inversion,
$$
\E_{v} \prod_{i = 1}^{3} g_{i, h}(\lambda_i(v)) = \sum_{r \in \F_p} \wh{g_{1, h}}(r c_1) \wh{g_{2, h}}(r c_2) \wh{g_{3, h}}(r c_3).
$$
By H\"older's inequality with the exponents $4, 4, 2$, Lemma~\ref{lem:gowersbasic} (v) and Parseval's identity, the absolute value of the last sum is at most $\|g_{1, h}\|_{U^2(\F_p)} \|g_{2, h}\|_{U^2(\F_p)}$. Applying H\"older's inequality in $h$, the substitution $h \mapsto h \lambda_i(w)^{-1}$ and Lemma~\ref{lem:gowersbasic} (iv), we obtain
$$
\E_{h} \|g_{1, h}\|_{U^2(\F_p)} \|g_{2, h}\|_{U^2(\F_p)} \leqslant \left(\E_{h} \|\Delta_h f_1\|_{U^2(\F_p)}^4 \right)^{1/4} \left(\E_{h} \|\Delta_h f_2\|_{U^2(\F_p)}^4 \right)^{1/4} = \|f_1\|_{U^3(\F_p)}^2 \|f_2\|_{U^3(\F_p)}^2.
$$
Taking square roots gives the claim.
\end{proof}

\subsection{Exponential sums and the large sieve}
\begin{lemma}[Weil bound]\label{lem:weilchar} ([\cite{LidlNiederreiter}, Theorem 5.41]).
Let $\chi$ be a multiplicative character of order $m > 1$ of $\F_p$, and let $f \in \F_p[x]$ be a polynomial which is not of the form $c g^m$ with $c \in \F_p$ and $g \in \F_p[x]$. If $f$ has $d$ distinct roots in its splitting field, then
$$
\left| \sum_{x \in \F_p} \chi(f(x)) \right| \leqslant (d - 1) \sqrt{p}.
$$
\end{lemma}

\begin{lemma}[Kloosterman sums]\label{lem:kloosterman} ([\cite{IwaniecKowalski}, Corollary 11.12]).
For integers $h, k$ and $q \geqslant 1$ we have
$$
\left| \sum_{\substack{x (\operatorname{mod} q) \\ (x, q) = 1}} e_q(h x + k \ov{x}) \right| \leqslant \tau(q) (h, k, q)^{1/2} q^{1/2}.
$$
\end{lemma}

\begin{lemma}[Multiplicative large sieve]\label{lem:largesieve} ([\cite{IwaniecKowalski}, Theorem 7.13]).
For $D, N \geqslant 1$, an interval $\mathcal{I}$ of length $N$ and complex numbers $(a_n)_{n \in \mathcal{I}}$ we have
$$
\sum_{d \leqslant D} \frac{d}{\varphi(d)} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \left| \sum_{n \in \mathcal{I}} a_n \chi(n) \right|^2 \leqslant (D^2 + N) \sum_{n \in \mathcal{I}} |a_n|^2,
$$
where $\sideset{}{^{*}}\sum$ denotes a sum over primitive characters.
\end{lemma}

\begin{lemma}[Trilinear forms with Kloosterman fractions]\label{lem:BC} ([\cite{BettinChandee}, Theorem 1]).
Let $\vartheta \neq 0$ be an integer and $A, M, N \geqslant 1$. Let $\alpha_m, \beta_n, \nu_a$ be complex sequences supported on $[M/2, M]$, $[N/2, N]$ and $[A/2, A]$ respectively. Then for every $\epsilon > 0$,
\begin{align}
\nonumber \sum_{a} \sum_{\substack{m, n \\ (m, n) = 1}} \alpha_m \beta_n \nu_a e\left(\vartheta \frac{a \ov{m}}{n} \right) \ll_{\epsilon} &\ \|\alpha\|_2 \|\beta\|_2 \|\nu\|_2 \left(1 + \frac{|\vartheta| A}{M N}\right)^{1/2} \\
\nonumber &\ \times \left((A M N)^{7/20 + \epsilon} (M + N)^{1/4} + (A M N)^{3/8 + \epsilon} (A N + A M)^{1/8} \right),
\end{align}
where $\ov{m}$ denotes the inverse of $m$ modulo $n$.
\end{lemma}

For a positive integer $m$ and an integer $t$ with $(t, m) = 1$, we write
$$
\operatorname{Kl}_3(t; m) := \frac{1}{m} \sum_{\substack{b_1, b_2, b_3 (\operatorname{mod} m) \\ b_1 b_2 b_3 \equiv t (\operatorname{mod} m)}} e_m(b_1 + b_2 + b_3).
$$
\begin{lemma}[Hyper-Kloosterman sums]\label{lem:Kl3} ([\cite{MaynardLargeModuliI}, Lemmas 20.1 and 20.2]).
Let $m$ be square-free and $(t, m) = 1$.

$\operatorname{(i)}$. We have $|\operatorname{Kl}_3(t; m)| \leqslant 3^{\omega(m)}$.

$\operatorname{(ii)}$. Let $J \geqslant 1$ and let $\Phi$ be a fixed smooth function supported in a compact subinterval of $(0, \infty)$. Then for integers $k \neq k'$ with $(k k', m) = 1$ we have
$$
\sum_{(l, m) = 1} \Phi\left(\frac{l}{J}\right) \operatorname{Kl}_3(t l k; m) \ov{\operatorname{Kl}_3(t l k'; m)} \ll m^{o(1)} \left(1 + \frac{J}{m}\right) m^{1/2} (k - k', m)^{1/2}.
$$
\end{lemma}
\begin{proof}
Part (i) is Deligne's bound for hyper-Kloosterman sums of prime modulus together with the Chinese remainder theorem. Part (ii) is [\cite{MaynardLargeModuliI}, Lemma 20.2] with $s = m$ and $r_1 = r_2 = 1$; see also [\cite{Polymath8a}, Corollary 6.26].
\end{proof}

\subsection{Convolutions away from the centre}
For complex sequences $\eta_k, \lambda_l, \alpha_m$ supported on $k \sim K$, $l \sim L$, $m \sim M$ we write
$$
\Delta_{\eta, \lambda, \alpha}(q) := \sum_{k \sim K} \sum_{l \sim L} \sum_{m \sim M} \eta_k \lambda_l \alpha_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right).
$$
In the following four lemmas, $A > 0$, $B_2 > 0$, $\varepsilon > 0$, $z_0 := x^{1/(\log\log x)^3}$, and the implied constants depend on $a$, $A$, $B_2$, $\varepsilon$ and the constants in \eqref{eq:SW}.
\begin{lemma}\label{lem:LRB87} ([\cite{LRBMultilinear1}, Proposition 8.7]).
Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $\min(K, L, M) > x^{\varepsilon}$ and
$$
x^{1/2 - \varepsilon/2} < Q < x^{4/7 - 10 \varepsilon}, \qquad Q x^{\varepsilon} \leqslant K L \leqslant x^{4/7 - \varepsilon}, \qquad L \leqslant K \leqslant (L K)^{3/4}.
$$
Let $\eta_k, \lambda_l, \alpha_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\alpha_n| \leqslant \tau(n)^{B_2}$, assume that $\eta_k$ and $\lambda_l$ are supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and that $\eta_k$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \Delta_{\eta, \lambda, \alpha}(q) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

\begin{lemma}\label{lem:Maynard85} ([\cite{BFI2}, Theorem 5$^{*}$], [\cite{LRBMultilinear1}, Proposition 8.8]).
Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $\min(K, L, M) > x^{\varepsilon}$ and
$$
Q x^{\varepsilon} < K L, \qquad K^3 Q < L x^{1 - \varepsilon}, \qquad K Q^2 < L x^{1 - \varepsilon}.
$$
Let $\eta_k, \alpha_m$ be complex sequences with $|\eta_n|, |\alpha_n| \leqslant \tau(n)^{B_2}$, and let $\mathcal{I}_L \subseteq [L, 2L]$ be an interval. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{k \sim K} \sum_{m \sim M} \sum_{\substack{l \in \mathcal{I}_L \\ P^{-}(l) \geqslant z_0}} \eta_k \alpha_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

\begin{lemma}\label{lem:Maynard83} ([\cite{MaynardLargeModuliI}, Proposition 8.3]).
Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $\min(K, L, M) > x^{\varepsilon}$ and
\begin{align}
\nonumber &\ x^{1/2} (\log x)^{-A} < Q < x^{7/10 - \varepsilon}, \qquad Q x^{\varepsilon} < K L, \qquad Q K < x^{1 - 2\varepsilon}, \\
\nonumber &\ K L Q^{1/7} < x^{153/224 - 10 \varepsilon}, \qquad K L^4 Q < x^{57/32 - 10 \varepsilon}.
\end{align}
Let $\eta_k, \lambda_l, \alpha_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\alpha_n| \leqslant \tau(n)^{B_2}$, assume that $\eta_k$ and $\lambda_l$ are supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and that $\eta_k$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \Delta_{\eta, \lambda, \alpha}(q) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

\begin{lemma}\label{lem:FR} ([\cite{FouvryRadziwill1}, Corollary 1.1 (iii)]).
Let $M, N, Q \geqslant 1$ and $x' \geqslant 2$ satisfy $M N/2 \leqslant x' \leqslant 4 M N$ and
$$
\exp\left((\log x')^{\varepsilon}\right) \leqslant N \leqslant x'^{101/630 - \varepsilon}, \qquad Q \leqslant x'^{53/105 - \varepsilon}.
$$
Let $\alpha_m, \beta_n$ be complex sequences supported on $m \sim M$ and $n \sim N$ with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_2}$, and assume that $\beta_n$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{\substack{m, n \\ x' < m n \leqslant 2 x'}} \alpha_m \beta_n \left(\mathbbm{1}_{m n \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(m n, q) = 1}}{\varphi(q)} \right) \right| \ll \frac{x'}{(\log x')^A}.
$$
\end{lemma}

\subsection{Divisor sums, rough numbers and smooth numbers}
\begin{lemma}\label{lem:divisorAP} ([\cite{MaynardLargeModuliI}, Lemma 8.7]).
Let $C > 0$ and $\epsilon > 0$ be fixed. For $x \geqslant 2$, integers $a, b$ and $q, y \geqslant 1$ with $|b| < x - y$ and $y \geqslant q x^{\epsilon}$ we have
$$
\sum_{\substack{x - y \leqslant n \leqslant x \\ n \equiv a (\operatorname{mod} q)}} \tau(n)^C \tau(n - b)^C \ll \frac{y}{q} \left( \tau(q) \log x \right)^{O_C(1)}.
$$
\end{lemma}

For $z \geqslant 2$ we write $\sm(n; z)$ for the largest divisor of $n$ whose prime factors are all less than $z$.
\begin{lemma}\label{lem:smooth}
Let $z_0 := x^{1/(\log\log x)^3}$ and let $0 < \varepsilon' \leqslant 1$ be fixed. Then for every fixed $A > 0$,
$$
\# \left\{ n \leqslant x : \sm(n; z_0) > x^{\varepsilon'} \right\} \ll_{\varepsilon', A} \frac{x}{(\log x)^A}.
$$
\end{lemma}
\begin{proof}
Let $\vartheta := 1/\log z_0$, so that $p^{\vartheta} \leqslant e$ for $p < z_0$. By Rankin's trick, the left-hand side is at most
$$
\sum_{\substack{s > x^{\varepsilon'} \\ P^{+}(s) < z_0}} \frac{x}{s} \leqslant x^{1 - \varepsilon' \vartheta} \sum_{P^{+}(s) < z_0} s^{\vartheta - 1} = x^{1 - \varepsilon' \vartheta} \prod_{p < z_0} \left(1 - p^{\vartheta - 1} \right)^{-1} \ll x \exp\left( - \varepsilon' (\log\log x)^3 \right) (\log x)^{e},
$$
by Mertens' estimate. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:rough}
Let $z_0 := x^{1/(\log\log x)^3}$, let $x^{1/10} \leqslant N \leqslant x$, and let $\mathcal{J} \subseteq (N, 2N]$ be an interval. Then the sequence $\xi_n := \mathbbm{1}_{n \in \mathcal{J}} \mathbbm{1}_{P^{-}(n) \geqslant z_0}$ satisfies the Siegel--Walfisz condition \eqref{eq:SW} with $B_1 = 1$, with implied constants independent of $x$ and $\mathcal{J}$. Moreover, if $\xi_n$ satisfies \eqref{eq:SW} and $\lambda_l$ is supported on $l \sim L$ with $|\lambda_l| \leqslant \tau(l)^{B_1}$, then the convolution $\lambda * \xi$, restricted to any interval $(N', 2N']$ with $N' \asymp L N$, satisfies \eqref{eq:SW} with the same constant $B_1$.
\end{lemma}
\begin{proof}
For the first claim, let $\mathcal{I} \subseteq (N, 2N]$ be an interval, $j, k \geqslant 1$ and $(b, k) = 1$. If $k > (\log N)^{A + 2}$, then both terms in \eqref{eq:SW} are $\ll N/\varphi(k) + 1 \ll N (\log N)^{-A}$. Let $k \leqslant (\log N)^{A + 2}$, so that all prime factors of $k$ are less than $z_0$. We detect $(n, j) = 1$ by M\"obius inversion. Only square-free divisors $e \mid j$ with $P^{-}(e) \geqslant z_0$ occur, and such an $e$ is coprime to $k$. The terms with $e > N^{1/2}$ contribute $\ll \tau(j) (N^{1/2} + 1)$ to both sums in \eqref{eq:SW}. For $e \leqslant N^{1/2}$, we write $n = e n'$, so that $n'$ runs over an interval $\mathcal{I}/e$ of length at most $N/e$, with $n' \equiv b \ov{e} \pmod k$ and $P^{-}(n') \geqslant z_0$. The fundamental lemma of sieve theory (see [\cite{Opera}, Chapter 6]), applied with the level $N^{1/3}$ and the sifting range $z_0$, gives
$$
\sum_{\substack{n' \in \mathcal{I}/e \\ n' \equiv b \ov{e} (\operatorname{mod} k) \\ P^{-}(n') \geqslant z_0}} 1 = \frac{|\mathcal{I}/e|}{k} \prod_{\substack{p < z_0 \\ p \nmid k}} \left(1 - \frac{1}{p} \right) \left( 1 + O\left( e^{-s} \right) \right) + O\left( N^{1/3} \right), \qquad s := \frac{\log N^{1/3}}{\log z_0} \gg (\log\log x)^3,
$$
since the primes dividing $k$ never divide $n'$. The same main term is obtained for $\varphi(k)^{-1}$ times the corresponding sum with $(n', k) = 1$ in place of the congruence. Since $e^{-s} \ll_A (\log N)^{-A - 1}$, summing over $e \mid j$ gives \eqref{eq:SW} with $B_1 = 1$. For the second claim, the terms with $(l, j k) > 1$ vanish on both sides of \eqref{eq:SW}. For fixed $l$ with $(l, j k) = 1$ we apply \eqref{eq:SW} to $\xi$ on the interval $\{ n : l n \in \mathcal{I} \} \cap (N, 2N]$, with the residue class $b \ov{l} \pmod k$. Summing the resulting errors over $l \sim L$ with the weights $|\lambda_l| \leqslant \tau(l)^{B_1}$ gives a total error $\ll L N \tau(j)^{B_1} (\log N)^{-A} (\log L)^{O(1)}$, and the claim follows after increasing $A$, since $\log N \asymp \log N'$.
\end{proof}

\section{A determinant estimate}\label{sec:det}
In this section we prove the following estimate for sums over pairs of integer columns with a fixed determinant, which is the main new input of \cite{WilliamZhou} into the amplification argument.
\begin{proposition}\label{prop:det}
Let $c > 0$ and let $J \geqslant 1$ be an integer. Let $Y$ be large and let $2 \leqslant H_1 \leqslant Y^{8 \cdot 10^{-6}}$. Let $D$ and $m$ be integers and $p_0$ a prime with
$$
1 \leqslant |D| \leqslant H_1, \qquad 1 \leqslant m \leqslant H_1, \qquad V_1, W_1, p_0 \in \left[ \frac{Y}{H_1}, Y H_1 \right].
$$
For $v, w \in \Z^2$ let $W(v, w)$ be a $1$-bounded function of the residues of $v$ and $w$ modulo $m$, multiplied by the indicator function of an intersection of at most $J$ half-spaces in $\R^4$, open or closed, whose normal vectors have integer coordinates of modulus at most $H_1$ and whose thresholds are arbitrary. Assume that $W(v, w) = 0$ unless
$$
V_1 \leqslant \|v\| \leqslant 100 V_1, \qquad \|w\| \leqslant W_1.
$$
Let $\lambda_1, \ldots, \lambda_4$ be pairwise non-proportional linear forms on $\Q^2$ whose coefficients are rational numbers of height at most $H_1$, and let $f_1, \ldots, f_4$ be $1$-bounded functions supported on the integers in $(-p_0/2, p_0/2)$. If $\|f_1\|_{U^3(\F_{p_0})} \|f_2\|_{U^3(\F_{p_0})} \leqslant Y^{-c}$, then for every $U \geqslant 1$,
\begin{align}\label{eq:det}
\left| \sum_{\substack{v, w \in \Z^2 \\ \det(v, w) = D}} W(v, w) \prod_{i = 1}^4 f_i(\lambda_i(v)) \right| \ll_{c, J} &\ Y^{2 - 2 \cdot 10^{-5}} \\
\nonumber &\ + Y^{o(1)} \sum_{d \mid |D|} \frac{d W_1}{V_1} \left( \frac{(V_1/d)^2}{U} + m U \left(p_0 + \frac{V_1}{d}\right)^2 Y^{-c} \right).
\end{align}
\end{proposition}
Here $f_i(\lambda_i(v)) = 0$ if $\lambda_i(v)$ is not an integer. The first term in \eqref{eq:det} comes from the non-zero Fourier modes of a coordinate of the second column and from the boundary of the region, and the second term comes from the zero mode. We put
$$
\Phi(v) := \prod_{i = 1}^4 f_i(\lambda_i(v)), \qquad \alpha := 95 \cdot 10^{-6}, \qquad K := \lceil Y^{2 \alpha} \rceil.
$$

\subsection{Reduction to primitive columns}
Write $v = d v_0$ with $d \geqslant 1$ and $v_0$ primitive. Since $\det(v, w) = d \det(v_0, w)$, we have $d \mid D$. For each of the $\tau(|D|) \leqslant Y^{o(1)}$ values of $d$, the corresponding part of the sum in \eqref{eq:det} has the same shape, with $D/d$ in place of $D$, with the weight $(v_0, w) \mapsto W(d v_0, w)$ and with the forms $\lambda_i(d \, \cdot)$, and with $v_0$ restricted to primitive columns. We relabel the variables and put
$$
R_1 := \frac{V_1}{d}, \qquad H := H_1^2.
$$
Henceforth $v$ denotes a primitive column, the normal vectors of the half-spaces and the heights of the coefficients of the forms are at most $H$, and on the support we have $R_1 \leqslant \|v\| \leqslant 100 R_1$ and $\|w\| \leqslant W_1$. Moreover,
\begin{equation}\label{eq:detsizes}
H \leqslant Y^{16 \cdot 10^{-6}}, \qquad \frac{Y}{H} \leqslant R_1 \leqslant Y H, \qquad W_1 \leqslant Y H, \qquad m \leqslant H_1, \qquad |D| \leqslant H_1.
\end{equation}

We write $W(v, w) = w_0(v, w) \mathbbm{1}_{\cZ_0}(v, w)$, where $w_0$ is $1$-bounded and depends only on the residues of $v$ and $w$ modulo $m$, and $\cZ_0$ is an intersection of at most $J$ half-spaces. On the support we may impose the conditions $\|v\|_{\infty} \leqslant 100 R_1$, $\|w\|_{\infty} \leqslant W_1$ and $\|v\|_{\infty} \geqslant R_1/2$, since they follow from the conditions on the Euclidean norms. The last condition is a union of four half-planes, and we split it into the four disjoint pieces $\{v_1 \geqslant R_1/2\}$, $\{v_1 \leqslant -R_1/2\}$, $\{|v_1| < R_1/2, \ v_2 \geqslant R_1/2\}$ and $\{|v_1| < R_1/2, \ v_2 \leqslant -R_1/2\}$. Let $\cZ$ be the intersection of $\cZ_0$ with the box conditions and with one of these pieces. Then $\cZ$ is convex, it is an intersection of at most $J + 12$ half-spaces whose normal vectors have integer coordinates of modulus at most $H$, and it suffices to bound
\begin{equation}\label{eq:primsum}
\Sigma := \sum_{v \text{ primitive}} \Phi(v) \sum_{\substack{w \in \Z^2 \\ \det(v, w) = D}} w_0(v, w) \mathbbm{1}_{\cZ}(v, w).
\end{equation}

\subsection{The coordinate of the second column}
For a primitive column $v$ there is an integral complement $w$ with $\det(v, w) = D$, and the integral complements are exactly the translates of one of them by integer multiples of $v$. Fix residue classes $v \equiv a$ and $w \equiv b \pmod m$. We discard the incompatible choices, so that
$$
\det(a, b) \equiv D \pmod m, \qquad (a_1, a_2, m) = 1.
$$
Since $a$ is primitive modulo $m$, the kernel of $\det(a, \cdot)$ modulo $m$ is generated by $a$, and so for $v \equiv a \pmod m$ the complements in the class $b$ differ by multiples of $m v$. Since $\det(v, v^{\perp}) = \|v\|^2$, every complement $w$ satisfies $w = t v + D v^{\perp}/\|v\|^2$ with $t = \langle w, v \rangle / \|v\|^2$, and so the complements in the class $b$ are exactly
\begin{equation}\label{eq:complements}
w = t v + \frac{D v^{\perp}}{\|v\|^2}, \qquad t \in \theta_b(v) + m \Z, \qquad \theta_b(v) := \frac{\langle w, v \rangle}{\|v\|^2} \pmod m,
\end{equation}
where $w$ is any complement in the class $b$. For fixed $v \equiv a \pmod m$, the classes $b$ compatible with $a$ are exactly $b_0 + j a$ with $j \pmod m$, and $\theta_{b_0 + j a}(v) = \theta_{b_0}(v) + j$. Thus the $m$ progressions $\theta_b(v) + m \Z$ are disjoint, and their union is a single progression $\theta_{b_0}(v) + \Z$ of step one.

For a primitive column $v$ in a class $a$ and a compatible class $b$ we write
$$
N_b(v) := \sum_{\substack{w \equiv b (\operatorname{mod} m) \\ \det(v, w) = D}} \mathbbm{1}_{\cZ}(v, w) = \sum_{t \in \theta_b(v) + m \Z} \mathbbm{1}_{\cZ}\left(v, t v + \frac{D v^{\perp}}{\|v\|^2} \right),
$$
so that $\Sigma = \sum_{v} \Phi(v) \sum_{b} w_0(v, b) N_b(v)$, where $b$ runs over the classes compatible with $v \bmod m$. If $N_b(v) \neq 0$, then $|t| \|v\|_{\infty} \leqslant 2 W_1$ for some lift $t$, and since $\|v\|_{\infty} \geqslant R_1/2$ we see that all relevant lifts satisfy
\begin{equation}\label{eq:trange}
|t| \leqslant \frac{4 W_1}{R_1} \leqslant 4 H_1^3.
\end{equation}

\subsection{Fej\'er smoothing}
For a primitive column $v$ we define the $m$-periodic function
$$
S_v(t) := \sum_{j \in \Z} \mathbbm{1}_{\cZ}\left(v, (t + j m) v \right), \qquad t \in \R,
$$
and we let
$$
\mathcal{F}_K(u) := \frac{1}{K} \left| \sum_{j = 0}^{K - 1} e\left(\frac{j u}{m}\right) \right|^2 = \sum_{|h| < K} \left(1 - \frac{|h|}{K}\right) e\left(\frac{h u}{m}\right)
$$
be the Fej\'er kernel on $\R/m\Z$, so that $\mathcal{F}_K \geqslant 0$ and $m^{-1} \int_0^m \mathcal{F}_K(u) \dd u = 1$. For an $m$-periodic function $S$ we put $(S * \mathcal{F}_K)(\theta) := m^{-1} \int_0^m S(\theta - u) \mathcal{F}_K(u) \dd u$. Unfolding the periodization, we obtain the exact expansion
\begin{equation}\label{eq:fejer}
(S_v * \mathcal{F}_K)(\theta) = \sum_{|h| < K} \left(1 - \frac{|h|}{K}\right) e\left(\frac{h \theta}{m}\right) \frac{1}{m} \int_{\R} \mathbbm{1}_{\cZ}(v, t v) e\left(-\frac{h t}{m}\right) \dd t.
\end{equation}

\begin{lemma}\label{lem:fejer}
We have
$$
\sum_{v \text{ primitive}} \sum_{b} \left| N_b(v) - (S_v * \mathcal{F}_K)(\theta_b(v)) \right| \ll_J Y^2 H_1^{9} Y^{-\alpha} + H^4 Y^{2 - \alpha + o(1)}.
$$
\end{lemma}
\begin{proof}
For $v$ and $b$ we write
$$
N_b(v) - (S_v * \mathcal{F}_K)(\theta_b(v)) = \left( N_b(v) - S_v(\theta_b(v)) \right) + \frac{1}{m} \int_{-m/2}^{m/2} \left( S_v(\theta_b(v)) - S_v(\theta_b(v) - u) \right) \mathcal{F}_K(u) \dd u.
$$
For $Y^{-\alpha} < |u| \leqslant m/2$ we have $\mathcal{F}_K(u) \leqslant K^{-1} (m/(2|u|))^2$, and hence
$$
\frac{1}{m} \int_{Y^{-\alpha} < |u| \leqslant m/2} \mathcal{F}_K(u) \dd u \leqslant \frac{m Y^{\alpha}}{2 K} \leqslant m Y^{-\alpha}.
$$
By the description of the progressions after \eqref{eq:complements} and by \eqref{eq:trange}, for every $u$ we have $\sum_{b} S_v(\theta_b(v) - u) \leqslant 9 H_1^3$. Hence the range $|u| > Y^{-\alpha}$ contributes $\ll H_1^3 m Y^{-\alpha} \leqslant H_1^4 Y^{-\alpha}$ for each $v$, and since there are $\ll R_1^2 \leqslant Y^2 H_1^2$ columns $v$ in the support, this range contributes $\ll Y^2 H_1^6 Y^{-\alpha}$ in total.

Now let $|u| \leqslant Y^{-\alpha}$. If $S_v(\theta_b(v)) \neq S_v(\theta_b(v) - u)$ or $N_b(v) \neq S_v(\theta_b(v))$, then there is a lift $t \in \theta_b(v) + m \Z$ for which the indicator function of $\cZ$ takes different values at two of the three points
$$
(v, w_t), \qquad (v, t v), \qquad (v, (t - u) v), \qquad w_t := t v + \frac{D v^{\perp}}{\|v\|^2},
$$
and the number of such lifts bounds the differences. The column $w_t$ is an integral complement of $v$ of determinant $D$. The three points lie within distance $|D|/\|v\| + |u| \|v\| \ll H_1 Y^{1 - \alpha}$ of each other, and one of them lies in $\cZ$, so that $\|v\|, \|w_t\| \leqslant 200 Y H$. Some defining half-space of $\cZ$ separates two of the points, and so the integral point $(v, w_t)$ lies within $O(H^2 Y^{1 - \alpha})$ of the threshold of one of the at most $J + 12$ defining linear forms, in the value of that form. Distinct triples $(v, b, t)$ give distinct points $(v, w_t)$, and the kernel has total mass one. Thus the range $|u| \leqslant Y^{-\alpha}$ and the first difference contribute at most twice the number of integral points $x = (x_1, x_2, x_3, x_4) = (v, w)$ with
$$
x_1 x_4 - x_2 x_3 = D, \qquad |x_i| \leqslant 200 Y H, \qquad |\mathbf{n} \cdot x - \ell_0| \ll H^2 Y^{1 - \alpha}
$$
for one of the normal vectors $\mathbf{n}$ and thresholds $\ell_0$. We claim that for a non-zero integral vector $\mathbf{n} = (b_1, b_2, b_3, b_4)$ with $\|\mathbf{n}\|_{\infty} \leqslant H$ and an integer $l$, the number of such integral points with $\mathbf{n} \cdot x = l$ is $\ll H Y^{1 + o(1)}$. Since there are $O(H^2 Y^{1 - \alpha} + 1)$ possible values of $l$, this gives the second term in the lemma.

To prove the claim, we use the symmetries $x_1 \leftrightarrow x_4$, $x_2 \leftrightarrow x_3$ and $(x_1, x_4) \leftrightarrow (x_2, x_3)$ of the quadratic form, the last one with a change of sign, to assume that $b_1 \neq 0$ and $x_1 x_4 - x_2 x_3 = \pm D$. Eliminating $x_1$ we obtain the identity
$$
(b_1 x_2 + b_3 x_4)(b_1 x_3 + b_2 x_4) = b_1 l x_4 - (b_1 b_4 - b_2 b_3) x_4^2 \mp b_1^2 D.
$$
For fixed $x_4$ with a non-zero right-hand side, the divisor bound gives $Y^{o(1)}$ possibilities for the two factors, which determine $x_2$ and $x_3$, and then $x_1$ is determined. If the right-hand side vanishes, then $x_4 \neq 0$ divides $b_1^2 D$, which leaves $Y^{o(1)}$ values of $x_4$, and one of the two factors vanishes, which determines one of $x_2, x_3$ and leaves $O(Y H)$ values of the other one. In both cases we obtain $\ll H Y^{1 + o(1)}$ points.
\end{proof}

By \eqref{eq:fejer}, Lemma~\ref{lem:fejer} and the $1$-boundedness of $w_0$ and $\Phi$, we have
\begin{equation}\label{eq:modes}
\Sigma = \sum_{|h| < K} \left(1 - \frac{|h|}{K}\right) \mathcal{N}_h + O_J\left( Y^2 H_1^{9} Y^{-\alpha} + H^4 Y^{2 - \alpha + o(1)} \right),
\end{equation}
where
$$
\mathcal{N}_h := \frac{1}{m} \int_{\R} e\left(-\frac{h t}{m}\right) \sum_{(a, b)} w_0(a, b) \sum_{\substack{v \in \Omega_t \text{ primitive} \\ v \equiv a (\operatorname{mod} m)}} \Phi(v) e\left(\frac{h \theta_b(v)}{m}\right) \dd t, \qquad \Omega_t := \{ v \in \R^2 : (v, t v) \in \cZ \}.
$$
Here $(a, b)$ runs over the at most $m^4$ compatible pairs of classes. For each $t$, the set $\Omega_t$ is an intersection of at most $J + 12$ half-planes, it is contained in $[-100 R_1, 100 R_1]^2$, and $\|v\| \geqslant R_1/2 \geqslant Y/(2H)$ on $\Omega_t$. By \eqref{eq:trange}, $\Omega_t$ is empty unless $|t| \leqslant 4 H_1^3$.

\subsection{Rational changes of basis}
To treat the non-zero modes, we choose a prime $P$ with
$$
Y^{1/5} \leqslant P \leqslant 2 Y^{1/5},
$$
which exists by the prime number theorem. By \eqref{eq:detsizes}, $P$ is larger than $m$, $|D|$, and all numerators and denominators of the coefficients of the forms, so that in particular $P \nmid m D$. Let
$$
\mathcal{G} := \left\{ g \in \operatorname{SL}_2(\Q) \setminus \operatorname{SL}_2(\Z) : P g \text{ is integral}, \ \max(\|g\|, \|g^{-1}\|) \leqslant 30 \right\}.
$$
Since $g^{-1}$ is the adjugate of $g$, the set $\mathcal{G}$ is closed under inversion. For $g \in \mathcal{G}$, the integral matrix $P g$ has determinant $P^2$ and is not divisible by $P$, so that its reduction modulo $P$ has rank one. We denote its kernel by $L_g \subseteq \F_P^2$. Since $(P g)(P g^{-1}) = P^2 I$, the image of $P g^{-1}$ modulo $P$ is contained in $L_g$, and hence the image of $P g$ modulo $P$ is $L_{g^{-1}}$. For a line $L \subseteq \F_P^2$ through the origin we put
$$
\Gamma_L := \{ v \in \Z^2 : v \bmod P \in L \},
$$
which is a lattice of index $P$, and for $g \in \mathcal{G}$ we put $\Lambda_g := g^{-1} \Z^2$, a lattice of covolume one. A column $v \in \Z^2$ satisfies $g v \in \Z^2$ if and only if $v \in \Gamma_{L_g}$.

\begin{lemma}\label{lem:bases}
Let $L \subseteq \F_P^2$ be a line through the origin and let $d(L) := \#\{ g \in \mathcal{G} : L_g = L \}$.

$\operatorname{(i)}$. If $L_g = L$, then $\Gamma_L \subseteq \Lambda_g \subseteq P^{-1} \Gamma_L$ and $[\Lambda_g : \Gamma_L] = P$. For every lattice $\Lambda$ there are $O(1)$ matrices $g \in \mathcal{G}$ with $\Lambda_g = \Lambda$.

$\operatorname{(ii)}$. We have $P/2 \leqslant d(L) \ll P$.

$\operatorname{(iii)}$. For every $v \in \Gamma_L$ with $v \not\equiv 0 \pmod P$, all but $O(1)$ of the matrices $g$ with $L_g = L$ satisfy $g v \not\equiv 0 \pmod P$.
\end{lemma}
\begin{proof}
(i). If $L_g = L$, then $g \Gamma_L \subseteq \Z^2$, that is $\Gamma_L \subseteq \Lambda_g$, and the index is $P$ since the covolumes are $P$ and $1$. Since $P \Lambda_g = P g^{-1} \Z^2$ is contained in $\Z^2$ and its reduction modulo $P$ is contained in $L_g$, we have $P \Lambda_g \subseteq \Gamma_L$. If $\Lambda_g = \Lambda_{g'}$, then $g' g^{-1} \in \operatorname{SL}_2(\Z)$ has norm at most $900$, which leaves $O(1)$ possibilities.

(ii). By (i), the lattices $\Lambda_g$ with $L_g = L$ correspond to some of the $P + 1$ subgroups of order $P$ of $P^{-1} \Gamma_L/\Gamma_L \cong (\Z/P\Z)^2$, and so $d(L) \ll P$. Conversely, let $\Lambda \neq \Z^2$ be one of the $P + 1$ lattices with $\Gamma_L \subseteq \Lambda \subseteq P^{-1} \Gamma_L$ and $[\Lambda : \Gamma_L] = P$. If $\Lambda$ contains a non-zero vector $b/P$ of length less than $1/10$, then $b \in P \Lambda \subseteq \Gamma_L$, $0 < \|b\| < P/10$, and $\Lambda = \Gamma_L + \Z b/P$ since $b/P \notin \Gamma_L$. One coordinate of such a vector $b$ determines the other one modulo $P$, and hence uniquely, so that at most $P/5 + 1$ lattices $\Lambda$ are of this kind. For each of the remaining lattices, let $u$ be a shortest non-zero vector, so that $1/10 \leqslant \|u\| \leqslant 2$ by Minkowski's theorem, and complete $u$ to an oriented basis $(u, w)$ of $\Lambda$, reducing the projection of $w$ onto $u$ to length at most $\|u\|/2$. Then $\|w\|^2 \leqslant \|u\|^{-2} + \|u\|^2/4 \leqslant 101$. Let $g^{-1}$ be the matrix with columns $u$ and $w$. Then $\|g\|, \|g^{-1}\| \leqslant 11$, the matrix $P g^{-1}$ is integral since $P \Lambda \subseteq \Z^2$, and hence $P g$, which is the adjugate of $P g^{-1}$, is integral. Moreover $g$ is not integral since $\Lambda \neq \Z^2$, and $\{ v \in \Z^2 : g v \in \Z^2 \} = \Z^2 \cap \Lambda$ is a lattice containing $\Gamma_L$ and different from $\Z^2$, so that it equals $\Gamma_L$. Hence $g \in \mathcal{G}$ and $L_g = L$. This gives at least $P + 1 - 1 - (P/5 + 1) \geqslant P/2$ matrices for large $P$.

(iii). We have $g v \equiv 0 \pmod P$ if and only if $v/P \in \Lambda_g$. Since $v \in \Gamma_L \setminus P \Z^2$, this holds only for the single lattice $\Lambda_g = \Gamma_L + \Z v/P$, and by (i) there are $O(1)$ such matrices.
\end{proof}

Let $\ell_i$ be the primitive integral row proportional to $\lambda_i$, so that $\|\ell_i\| \ll H^2$, and let $q_i \in \Z^2$ be the primitive vector with $\ell_i q_i = 0$. We call a line $L$ \textit{good} if none of the four rows $\ell_i$ vanishes on $L$ modulo $P$. Since $\ell_i \not\equiv 0 \pmod P$, at most four lines are not good.

\textit{Coordinates on the common input lattice.} For each line $L$ we fix an integral basis $(e, f)$ of $\Z^2$ with $\det(e, f) = 1$ such that $e \bmod P$ spans $L$; we may take $e = (1, a_0)^{t}$ and $f = (0, 1)^{t}$, or $e = (0, 1)^{t}$ and $f = (-1, 0)^{t}$. Every $v \in \Gamma_L$ is uniquely of the form $v = t e + P u f$ with $t, u \in \Z$, and $v \equiv 0 \pmod P$ if and only if $P \mid t$. Let $g \in \mathcal{G}$ with $L_g = L$. The vectors $g e$ and $B_g := P g f$ are integral, $B_g \bmod P$ spans $L_{g^{-1}}$, and $\det(g e, B_g) = P$. Hence there is a unique $r_g \in \F_P$ such that
\begin{equation}\label{eq:coords}
g e \equiv r_g B_g, \qquad g v \equiv X_g(v) B_g \pmod P, \qquad X_g(v) := u + r_g t \in \F_P.
\end{equation}
Thus $X_g$ is a linear form on $\Gamma_L/P \Gamma_L \cong \F_P^2$, whose kernel is $P \Lambda_g/P \Gamma_L$. Consequently, if $L_g = L_{g'} = L$ and $\Lambda_g \neq \Lambda_{g'}$, then $r_g \neq r_{g'}$ and the coordinates $(X_g, X_{g'})$ are independent.

Let $v \in \Gamma_L$ be primitive with $P \nmid t$ and $X_g(v) \neq 0$. Then $g v$ is integral and primitive, since its content divides $P$ (apply $P g^{-1}$) and $g v \not\equiv 0 \pmod P$. Let $w = A e + B f$ be a complement of $v$ with $\det(v, w) = D$. Then $t B - P u A = D$, so that $t B \equiv D \pmod P$, and since $P g w \equiv B B_g \pmod P$, the unique integer $z_g(v) \in [0, P)$ for which $g w + (z_g(v)/P) g v$ is integral satisfies
\begin{equation}\label{eq:zg}
z_g(v) \equiv - \frac{D}{t X_g(v)} \pmod P.
\end{equation}
The column $g w + (z_g(v)/P) g v$ is then an integral complement of $g v$ of determinant $D$. In particular, for two matrices $g, g'$ with $L_g = L_{g'} = L$ we have
\begin{equation}\label{eq:zdiff}
z_g(v) - z_{g'}(v) \equiv \frac{D (r_g - r_{g'})}{X_g(v) X_{g'}(v)} \pmod P,
\end{equation}
since $X_g - X_{g'} = (r_g - r_{g'}) t$. This identity supplies the cancellation which is lost if one fixes all small residue classes before the second moment is taken.

\textit{Residues of the complement.} Since $(P, m) = 1$, the reduction of $g$ modulo $m$ is defined. Fix an input class $a'_0 \pmod m$ with $(a'_{0,1}, a'_{0,2}, m) = 1$ and a compatible complement class $b'_0$ with $\det(a'_0, b'_0) \equiv D \pmod m$. For $g$ with $g a'_0 \equiv a \pmod m$ we have $\det(a, g b'_0) \equiv D \equiv \det(a, b) \pmod m$, and so there is a unique $j_g \pmod m$ with
$$
g b'_0 + \frac{j_g}{P} a \equiv b \pmod m.
$$
Let $n_g \pmod{m P}$ be determined by $n_g \equiv z_g(v) \pmod P$ and $n_g \equiv j_g \pmod m$. If $w$ is a complement of $v$ in the class $b'_0$, then $g w + (n_g/P) g v$ is a complement of $g v$ in the class $b$. The component of $w$ perpendicular to $v$ has length $|D|/\|v\|$, and $\|g\|, \|g^{-1}\| \leqslant 30$, so that for $\|v\| \geqslant Y/(120 H)$ we obtain
$$
\theta_b(g v) = \theta_{b'_0}(v) + \frac{n_g}{P} + O\left( \frac{H^3}{Y^2} \right) \pmod m.
$$
By the Chinese remainder theorem, $n_g/(m P) \equiv \ov{m} z_g(v)/P + \ov{P} j_g/m \pmod 1$, where $\ov{m}$ is the inverse of $m$ modulo $P$ and $\ov{P}$ is the inverse of $P$ modulo $m$. Consequently, for every integer $h$,
\begin{equation}\label{eq:phase}
e\left(\frac{h \theta_b(g v)}{m}\right) = e\left(\frac{h \theta_{b'_0}(v)}{m}\right) e_m\left( h \ov{P} j_g \right) e_P\left( h \ov{m} z_g(v) \right) + O\left( \frac{|h| H^3}{Y^2} \right).
\end{equation}
The first factor on the right-hand side is common to all matrices, and the second one is constant on the fixed input class.

\subsection{A local calculation}
For $C \in \F_P^{\times}$ we put $K_C(x, y) := e_P(C/(x y))$ if $x y \neq 0$, and $K_C(x, y) := 0$ otherwise.
\begin{lemma}\label{lem:box}
For every $C \in \F_P^{\times}$ we have
$$
\left| \E_{\substack{x, y \in \F_P \\ \mathbf{a}, \mathbf{b} \in \F_P^4}} \prod_{S, T \subseteq \{1, 2, 3, 4\}} \cC^{|S| + |T|} K_C\left( x + \sum_{i \in S} a_i, \ y + \sum_{j \in T} b_j \right) \right| \ll P^{-1}.
$$
\end{lemma}
\begin{proof}
Only $x y \neq 0$ contributes, since the factor with $S = T = \emptyset$ vanishes otherwise. For $x y \neq 0$ we substitute $\mathbf{a} = x \mathbf{a}'$ and $\mathbf{b} = y \mathbf{b}'$. For fixed $\mathbf{a}', \mathbf{b}'$ such that $1 + \sum_{i \in S} a'_i \neq 0$ and $1 + \sum_{j \in T} b'_j \neq 0$ for all $S$ and $T$, the alternating product equals
$$
e_P\left( \frac{C}{x y} B(\mathbf{a}') B(\mathbf{b}') \right), \qquad B(\mathbf{a}') := \sum_{S \subseteq \{1, 2, 3, 4\}} \frac{(-1)^{|S|}}{1 + \sum_{i \in S} a'_i},
$$
and for the other $\mathbf{a}', \mathbf{b}'$ it vanishes. After multiplication by the product of the sixteen denominators, $B(\mathbf{a}')$ becomes a polynomial of degree at most $15$ in $\mathbf{a}'$. This polynomial is non-zero, since at $\mathbf{a}' = (1, 1, 1, 1)$ we have $B(\mathbf{a}') = \sum_{k = 0}^{4} \binom{4}{k} (-1)^k/(k + 1) = 1/5 \neq 0$ for $P > 5$. Hence the proportion of $(\mathbf{a}', \mathbf{b}')$ with a vanishing denominator or with $B(\mathbf{a}') B(\mathbf{b}') = 0$ is $O(1/P)$. For each of the other choices, the mean of $e_P(c'/(x y))$ over $x, y \in \F_P^{\times}$ with $c' \neq 0$ is $-1/(P - 1)$. This proves the lemma.
\end{proof}

\subsection{Two changes of basis with a common input}
\begin{lemma}\label{lem:twochanges}
Let $L$ be a line, and let $g, g' \in \mathcal{G}$ satisfy $L_g = L_{g'} = L$ and $\Lambda_g \neq \Lambda_{g'}$, such that $L_{g^{-1}}$ and $L_{g'^{-1}}$ are good. Let $\Omega \subseteq [-10^4 Y H, 10^4 Y H]^2$ be an intersection of a bounded number of half-planes, let $a'_0 \pmod m$ be a residue class and let $C \in \F_P^{\times}$. Then
$$
\left| \sum_{\substack{v \in \Gamma_L \cap \Omega \\ v \equiv a'_0 (\operatorname{mod} m)}} K_C\left(X_g(v), X_{g'}(v)\right) \Phi(g v) \ov{\Phi(g' v)} \right| \ll \frac{Y^2 H^2}{P} P^{-1/256}.
$$
\end{lemma}
\begin{proof}
For $1 \leqslant i \leqslant 4$ we put $d_i := m P g^{-1} q_i$ and $d_{4 + i} := m P g'^{-1} q_i$. These vectors are integral, they lie in $m \Gamma_L$, and $\|d_i\| \leqslant 30 m P \|q_i\| \ll P H^3$. Since $\lambda_i(g d_i) = m P \lambda_i(q_i) = 0$, the function $v \mapsto f_i(\lambda_i(g v))$ is invariant under translations by $d_i$, and similarly the function $v \mapsto \ov{f_i(\lambda_i(g' v))}$ is invariant under translations by $d_{4 + i}$. We have $X_g(d_i) = 0$ since $g d_i \in P \Z^2$. Moreover, $q_i \bmod P$ does not lie on the good line $L_{g^{-1}}$, so that $g^{-1} q_i$ is not integral, and since $(m, P) = 1$ we have $d_i \notin P \Z^2 \supseteq P \Gamma_L$. Thus $d_i$ spans the kernel of $X_g$ on $\Gamma_L/P \Gamma_L$, and the independence of $X_g$ and $X_{g'}$ gives $X_{g'}(d_i) \neq 0$. Similarly $X_{g'}(d_{4 + i}) = 0$ and $X_g(d_{4 + i}) \neq 0$.

Let $R_2 := 10^4 Y H$, and on $\Gamma_L$ we use the normalized counting measure $(P/R_2^2) \sum_{v \in \Gamma_L}$, whose mass on any fixed dilate of $[-R_2, R_2]^2$ is $O(1)$. Put
$$
\mathcal{T}(v) := \mathbbm{1}_{\Omega}(v) \mathbbm{1}_{v \equiv a'_0 (\operatorname{mod} m)} K_C\left(X_g(v), X_{g'}(v)\right),
$$
and let $G_1, \ldots, G_8$ denote the eight functions $f_i(\lambda_i(g v))$ and $\ov{f_i(\lambda_i(g' v))}$, so that $G_i$ is invariant under translations by $d_i$. Let $\mathfrak{S}$ be $P/R_2^2$ times the sum in the lemma. In the sum over $v \in \Gamma_L$, we replace $v$ by $v + j d_1$ and average over $0 \leqslant j < P$. The factor $G_1$ is unchanged, and Cauchy--Schwarz inequality in $v$ removes it. Expanding the square and translating back, we obtain
$$
|\mathfrak{S}|^2 \ll \E_{s_1} \frac{P}{R_2^2} \sum_{v \in \Gamma_L} \mathcal{T}(v) \ov{\mathcal{T}(v + s_1 d_1)} \prod_{i = 2}^{8} G_i(v) \ov{G_i(v + s_1 d_1)},
$$
where $s_1$ is the difference of two independent uniformly distributed elements of $\{0, \ldots, P - 1\}$. The new functions $G_i(v) \ov{G_i(v + s_1 d_1)}$ are still invariant under translations by $d_i$. We repeat this step with the directions $d_2, \ldots, d_8$, using Cauchy--Schwarz inequality also in the previous variables $s_i$. All supports stay inside a fixed dilate of $[-R_2, R_2]^2$, since $P^2 H^3 = o(R_2)$. After eight steps we obtain
\begin{equation}\label{eq:eightsteps}
|\mathfrak{S}|^{256} \ll \E_{\mathbf{s}} \frac{P}{R_2^2} \sum_{v \in \Gamma_L} \prod_{\omega \in \{0, 1\}^8} \cC^{|\omega|} \mathcal{T}\left( v + \sum_{i = 1}^{8} \omega_i s_i d_i \right),
\end{equation}
where $s_1, \ldots, s_8$ are independent and distributed as $s_1$.

Since $d_i \in m \Z^2$, the congruence condition is the same at every vertex. We replace the indicator functions of $\Omega$ at all vertices by $\mathbbm{1}_{\Omega}(v)$. The product changes only if $v$ lies within distance $O(P^2 H^3)$ of one of the boundary lines of $\Omega$, and even counting all integral points, the normalized error is $O(P^3 H^3/R_2) = O(P^{-1})$, by \eqref{eq:detsizes} and $P \leqslant 2 Y^{1/5}$. For fixed $\mathbf{s}$, the remaining summand depends only on the class of $v$ modulo $P \Gamma_L$. We tile the plane by half-open squares of side $m P^2$ which are aligned with the axes. Since $P^2 \Z^2 \subseteq P \Gamma_L$, the Chinese remainder theorem shows that every square contained in $\Omega$ contains the same number of points $v \in \Gamma_L$ with $v \equiv a'_0 \pmod m$ in each class of $\Gamma_L/P \Gamma_L$. The other squares which meet $\Omega$ lie in a strip of width $O(m P^2)$ around the boundary, and as above they contribute $O(P^{-1})$. Hence the right-hand side of \eqref{eq:eightsteps} is $O(P^{-1})$ plus $O(1)$ times the average of
$$
\prod_{\omega \in \{0, 1\}^8} \cC^{|\omega|} K_C\left( X_g(v) + \sum_{i = 5}^{8} \omega_i s_i X_g(d_i), \ X_{g'}(v) + \sum_{i = 1}^{4} \omega_i s_i X_{g'}(d_i) \right)
$$
over the class of $v$ in $\Gamma_L/P \Gamma_L$ and over $\mathbf{s}$. Since $(X_g, X_{g'})$ is a bijection from $\Gamma_L/P \Gamma_L$ to $\F_P^2$, and since the residues $s_i \bmod P$ are independent and uniformly distributed, the elements $s_i X_{g'}(d_i)$ for $i \leqslant 4$ and $s_i X_g(d_i)$ for $i \geqslant 5$ are independent uniformly distributed steps in the two coordinates. Thus this average is the average in Lemma~\ref{lem:box}, and so it is $O(P^{-1})$. Hence $|\mathfrak{S}|^{256} \ll P^{-1}$, and undoing the normalization proves the lemma.
\end{proof}

\subsection{The non-zero modes}
\begin{proposition}\label{prop:nonzero}
Let $\mathcal{Q} \subseteq [-110 Y H, 110 Y H]^2$ be an intersection of a bounded number of half-planes such that $\|v\| \geqslant Y/(4H)$ on $\mathcal{Q}$. Let $a, b$ be residue classes modulo $m$ with $(a_1, a_2, m) = 1$ and $\det(a, b) \equiv D \pmod m$. Then for every integer $h$ with $1 \leqslant |h| \leqslant Y^{1/100}$ we have
$$
\left| \sum_{\substack{v \in \mathcal{Q} \cap \Z^2 \text{ primitive} \\ v \equiv a (\operatorname{mod} m)}} \Phi(v) e\left(\frac{h \theta_b(v)}{m}\right) \right| \ll Y^2 H^5 P^{-1/512}.
$$
\end{proposition}
No Gowers norms are needed here.
\begin{proof}
We call the summation variable the target, and denote it by $v'$. The targets whose reduction modulo $P$ lies on one of the at most four lines which are not good contribute $O(Y^2 H^2/P)$, by counting lattice points. For a target $v'$ on a good line $L'$, we average over the matrices $g$ with $L_{g^{-1}} = L'$ and $g^{-1} v' \not\equiv 0 \pmod P$, with the weight $1/d(L')$. By Lemma~\ref{lem:bases} applied to the inverses, there are $d(L') + O(1)$ such matrices, so that the error per target is $O(P^{-1})$. It is important that the resulting weight depends only on $g$. For such $g$, the column $v := g^{-1} v'$ is integral, primitive and $v \not\equiv 0 \pmod P$, and $L_g$ is the line of $v$ modulo $P$. Conversely, for $g \in \mathcal{G}$ and a primitive $v \in \Gamma_{L_g}$ with $v \not\equiv 0 \pmod P$ and $X_g(v) \neq 0$, the target $g v$ is integral and primitive. Since $\|v\| \geqslant \|g v\|/30 \geqslant Y/(120 H)$, we may apply \eqref{eq:phase}. We split the inputs $v$ according to their class $a'_0 \pmod m$, and for each class we choose a compatible class $b'_0$. The total error in \eqref{eq:phase} is $O(Y^2 H^2 \cdot |h| H^3/Y^2) = O(Y^{1/100} H^5)$. For one input class the remaining sum is
$$
\sum_{\substack{v \text{ primitive},\ v \not\equiv 0 (\operatorname{mod} P) \\ v \equiv a'_0 (\operatorname{mod} m)}} e\left(\frac{h \theta_{b'_0}(v)}{m}\right) \Sigma(v), \qquad \Sigma(v) := \sum_{g} c_g \mathbbm{1}_{\mathcal{Q}}(g v) \Phi(g v) e_P\left( h \ov{m} z_g(v) \right),
$$
where $g$ runs over the matrices with $L_g$ equal to the line of $v$ modulo $P$, $X_g(v) \neq 0$, $L_{g^{-1}}$ good and $g a'_0 \equiv a \pmod m$, and where $c_g := e_m(h \ov{P} j_g)/d(L_{g^{-1}})$, so that $|c_g| \leqslant 2/P$. For a column $v \not\equiv 0 \pmod P$ which is not primitive, we define $\Sigma(v)$ by the same formula, with $z_g(v)$ given by the right-hand side of \eqref{eq:zg}.

All the columns $v$ which occur satisfy $\|v\|_{\infty} \leqslant 10^4 Y H$. By Cauchy--Schwarz inequality, dropping the primitivity in the non-negative second moment, the square of the last sum is
$$
\ll Y^2 H^2 \sum_{\substack{v \not\equiv 0 (\operatorname{mod} P) \\ v \equiv a'_0 (\operatorname{mod} m)}} |\Sigma(v)|^2.
$$
We expand the square. For each $v$, there are $O(P)$ pairs $(g, g')$ with $\Lambda_g = \Lambda_{g'}$ by Lemma~\ref{lem:bases}, so that these pairs contribute $O(Y^2 H^2/P)$. For the other pairs we have $L_g = L_{g'} = L$ for some line $L$, and $v \in \Gamma_L$. There are $\sum_L d(L)^2 \ll P^3$ ordered pairs of this kind. By \eqref{eq:zdiff}, the phase is
$$
e_P\left( h \ov{m} \left( z_g(v) - z_{g'}(v) \right) \right) = K_C\left( X_g(v), X_{g'}(v) \right), \qquad C := h \ov{m} D (r_g - r_{g'}) \neq 0 \text{ in } \F_P,
$$
since $1 \leqslant |h| < P$, $P \nmid m D$ and $r_g \neq r_{g'}$. The zero values of $X_g X_{g'}$ are excluded by $K_C$. The excluded columns $v \equiv 0 \pmod P$ can be put back at the cost $O(Y^2 H^2/P^2)$ for each pair before its weight, as they are simply the elements of $P \Z^2$. Applying Lemma~\ref{lem:twochanges} with $\Omega := g^{-1} \mathcal{Q} \cap g'^{-1} \mathcal{Q}$, we see that these pairs contribute, including the weights,
$$
\ll P^3 \cdot P^{-2} \left( \frac{Y^2 H^2}{P} P^{-1/256} + \frac{Y^2 H^2}{P^2} \right) \ll Y^2 H^2 P^{-1/256}.
$$
Taking square roots, we see that each input class contributes $\ll Y^2 H^2 P^{-1/512}$. Summing over the at most $m^2 \leqslant H$ input classes, and adding the previous errors, we obtain the proposition.
\end{proof}

By Proposition~\ref{prop:nonzero}, applied for each $t$ with $\mathcal{Q} = \Omega_t$, and by the bound $|t| \leqslant 4 H_1^3$ on the support of the integral, the non-zero modes in \eqref{eq:modes} satisfy
\begin{equation}\label{eq:nonzeromodes}
\sum_{0 < |h| < K} |\mathcal{N}_h| \ll K \cdot \frac{1}{m} \cdot H_1^3 \cdot m^4 \cdot Y^2 H^5 P^{-1/512} \leqslant Y^2 H_1^{16} Y^{2 \alpha - 1/2560},
\end{equation}
since $m \leqslant H_1$, $H = H_1^2$ and $P \geqslant Y^{1/5}$. Here we have used $K \leqslant Y^{1/100}$.

\subsection{The zero mode}
For the mode $h = 0$, the coefficient of $\mathbbm{1}_{\Omega_t}(v)$ in $\mathcal{N}_0$ is the periodic weight
$$
W_0(v) := \frac{\mathbbm{1}_{(v_1, v_2, m) = 1}}{m} \sum_{\substack{b (\operatorname{mod} m) \\ \det(v, b) \equiv D (\operatorname{mod} m)}} w_0(v, b),
$$
so that
$$
\mathcal{N}_0 = \int_{\R} \sum_{v \in \Omega_t \text{ primitive}} W_0(v) \Phi(v) \dd t.
$$
The function $W_0$ is $1$-bounded, since there are at most $m$ compatible classes $b$, and so its Fourier coefficients on $(\Z/m\Z)^2$ have $\ell^1$ norm at most $m$, by Cauchy--Schwarz inequality and Parseval's identity.

We need to replace the real half-planes which define $\Omega_t$ by integral ones. Let $T_0 \geqslant 2$, let $\mathcal{T}$ be the set of integral points in $[-T_0, T_0]^2$ and let $\mathcal{H}$ be a half-plane, open or closed. We claim that there is a half-plane $\{ v : c_1 v_1 + c_2 v_2 + c_0 \geqslant 0 \}$ with integers $|c_i| \ll T_0^{3}$ which contains exactly the same points of $\mathcal{T}$ as $\mathcal{H}$. This is clear if $\mathcal{T} \cap \mathcal{H}$ is empty or equal to $\mathcal{T}$. Otherwise, after translating the boundary line slightly we may assume that it does not meet $\mathcal{T}$. Then the set of real triples $(c_1, c_2, c_0)$ with $c_1 v_1 + c_2 v_2 + c_0 \geqslant 1$ for $v \in \mathcal{T} \cap \mathcal{H}$ and $c_1 v_1 + c_2 v_2 + c_0 \leqslant -1$ for $v \in \mathcal{T} \setminus \mathcal{H}$ is a non-empty polyhedron. It contains no line, since $\mathcal{T}$ affinely spans the plane, and so it has a vertex, which is given by three linearly independent active constraints. Cramer's rule and clearing denominators give the claim.

\begin{lemma}\label{lem:zeromode}
For every $U \geqslant 1$ we have
$$
|\mathcal{N}_0| \ll Y^{o(1)} \frac{W_1}{R_1} \left( \frac{R_1^2}{U} + m U (p_0 + R_1)^2 Y^{-c} \right).
$$
\end{lemma}
\begin{proof}
By \eqref{eq:trange}, the integral over $t$ has length $O(W_1/R_1)$, and it suffices to prove the bound $Y^{o(1)} (R_1^2/U + m U (p_0 + R_1)^2 Y^{-c})$ for the sum over $v$ for fixed $t$. We detect the primitivity of $v$ by M\"obius inversion. The terms with a divisor $d' > U$ of $v$ contribute $O(R_1^2/U)$, by counting the non-zero multiples of $d'$ in $[-100 R_1, 100 R_1]^2$. For $d' \leqslant U$ we keep the condition $d' \mid v$ as a congruence condition. We also impose the conditions $\lambda_i(v) \in \Z$ and $|\lambda_i(v)| < p_0/2$, which hold on the support of $\Phi$. The first ones are congruence conditions modulo denominators of size at most $H^2$, and the second ones are linear inequalities.

We replace each half-plane which defines $\Omega_t$ by an integral half-plane as above, with $T_0 = 100 R_1$, so that all linear inequalities now have integral coefficients and thresholds of size $Y^{O(1)}$. We partition the box $[-100 R_1, 100 R_1]^2$ into $O((1 + R_1/p_0)^2)$ rectangles with at most $p_0$ integral points on each side. Each congruence condition is a combination of additive characters with coefficients of total modulus one, except for $W_0$, which costs $m$. Each linear inequality is an interval test on an integral linear form of size $Y^{O(1)}$, which we expand into additive characters of a cyclic group of more than twice that size, at the cost of a factor $O(\log Y)$. On a rectangle, the integral points are mapped injectively into $\F_{p_0}^2$ by reduction modulo $p_0$, and the restriction to the rectangle of an additive character of $\R^2$, viewed as a function on $\F_{p_0}^2$, has Fourier coefficients of total modulus $O((\log p_0)^2)$, by summing geometric series. On the support we have $\lambda_i(v) \in \Z \cap (-p_0/2, p_0/2)$, so that $f_i(\lambda_i(v))$ is the value of $f_i$, viewed as a function on $\F_{p_0}$, at the reduction of $\lambda_i$ modulo $p_0$ evaluated at $v \bmod p_0$. The denominators of the coefficients of the forms are invertible modulo $p_0$, and the reduced forms remain pairwise independent, since the numerators of the non-zero determinants $\det(\lambda_i, \lambda_j)$ have modulus at most $2 H^4 < p_0$.

Thus each rectangle contributes $Y^{o(1)} m$ times the maximum over additive characters $\psi$ of $\F_{p_0}^2$ of
$$
\left| \sum_{v \in \F_{p_0}^2} \psi(v) \prod_{i = 1}^{4} f_i(\lambda_i(v)) \right|.
$$
Since the reductions of $\lambda_3$ and $\lambda_4$ are independent, we may write $\psi(v) = e_{p_0}(c_3 \lambda_3(v) + c_4 \lambda_4(v))$, and absorb the two factors into $f_3$ and $f_4$. By Lemma~\ref{lem:fourforms}, the last sum is at most $p_0^2 Y^{-c}$. Summing over the rectangles costs $O((p_0 + R_1)^2)$ in place of $p_0^2$, and summing over $d' \leqslant U$ costs a factor $U$. This proves the lemma.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:det}}
By \eqref{eq:modes}, \eqref{eq:nonzeromodes} and Lemma~\ref{lem:zeromode}, the sum $\Sigma$ for the content $d$ satisfies
$$
\Sigma \ll_J Y^2 H_1^{9} Y^{-\alpha} + H^4 Y^{2 - \alpha + o(1)} + Y^2 H_1^{16} Y^{2 \alpha - 1/2560} + Y^{o(1)} \frac{W_1}{R_1} \left( \frac{R_1^2}{U} + m U (p_0 + R_1)^2 Y^{-c} \right).
$$
Since $H_1 \leqslant Y^{8 \cdot 10^{-6}}$, $H = H_1^2$ and $\alpha = 95 \cdot 10^{-6}$, the first three terms are at most
$$
Y^{2 - 23 \cdot 10^{-6}}, \qquad Y^{2 - 31 \cdot 10^{-6} + o(1)}, \qquad Y^{2 - 72 \cdot 10^{-6}},
$$
respectively, since $1/2560 > 390 \cdot 10^{-6}$. Summing over the $\tau(|D|) \leqslant Y^{o(1)}$ contents $d$ and recalling that $R_1 = V_1/d$, we obtain \eqref{eq:det}. Now the proof of Proposition~\ref{prop:det} is completed.

\section{A dense graph with a moving frequency constraint}\label{sec:graph}
In this section we prove a combinatorial lemma which will be used in Section~\ref{sec:cube}. It exploits the fact that in a mixed cube of order three only one Fourier frequency has to be chosen for each additive shift. We begin with two lemmas on polynomial phases of degree at most two which are small on a dense set of integers.

\begin{lemma}\label{lem:linear}
Let $C \geqslant 1$. There is a constant $c_C > 0$, depending only on $C$, such that the following holds. Let $M \geqslant 1$, $0 < d \leqslant 1$ and $0 \leqslant E \leqslant c_C d$ with $d M \geqslant 1/c_C$. Let $S$ be a set of at least $d M$ integers contained in an interval of length at most $C M$, and let $\alpha, \beta \in \R$ satisfy $\|\alpha s + \beta\| \leqslant E$ for all $s \in S$. Then there is a reduced fraction $a/q$ with
$$
1 \leqslant q \leqslant \frac{9 C}{4 d}, \qquad \left| \alpha - \frac{a}{q} \right| \leqslant \frac{4 E}{q d M},
$$
and $S$ is contained in a single residue class modulo $q$.
\end{lemma}
\begin{proof}
By Dirichlet's theorem there is a reduced fraction $a/q$ with $1 \leqslant q \leqslant 16 C M$ and $|\alpha - a/q| \leqslant 1/(16 C M q)$. Let $s_0$ be the least element of $S$. For $s \in S$ we have $|(\alpha - a/q)(s - s_0)| \leqslant 1/(16 q)$, and hence
$$
\left\| \frac{a s}{q} + \beta + \left(\alpha - \frac{a}{q}\right) s_0 \right\| \leqslant E + \frac{1}{16 q}.
$$
Thus the points $a s/q$ modulo one lie in an arc of length $2E + 1/(8q)$. Since $(a, q) = 1$, the map $s \mapsto a s/q$ is injective on the residue classes modulo $q$, so that $S$ meets at most $2 q E + 9/8$ residue classes modulo $q$, each of which contains at most $C M/q + 1$ elements of $S$. Hence
$$
d M \leqslant \left(2 q E + \frac{9}{8}\right) \left(\frac{C M}{q} + 1\right) \leqslant 40 C M E + \frac{9 C M}{8 q} + 2.
$$
If $c_C$ is small enough, then $40 C M E \leqslant d M/4$ and $2 \leqslant d M/4$, so that $q \leqslant 9C/(4d)$. Then $2 q E \leqslant 5 C c_C < 7/8$, so that $S$ lies in a single residue class modulo $q$. For $s, s' \in S$ we now have $a(s - s')/q \in \Z$, and so $\|(\alpha - a/q)(s - s')\| = \|\alpha s - \alpha s'\| \leqslant 2E$. Since $|(\alpha - a/q)(s - s')| \leqslant 1/(16 q) < 1/2$, this gives $|(\alpha - a/q)(s - s')| \leqslant 2E$. Taking for $s$ and $s'$ the extreme elements of $S$, which satisfy $|s - s'| \geqslant q(|S| - 1) \geqslant q d M/2$, we obtain the claim.
\end{proof}

\begin{lemma}\label{lem:quadratic}
Let $C \geqslant 1$. There is a constant $c'_C > 0$, depending only on $C$, such that the following holds. Let $M \geqslant 1$, $0 < d \leqslant 1$ and $0 \leqslant E \leqslant c'_C d^7$ with $d^2 M \geqslant 1/c'_C$. Let $S$ be a set of at least $d M$ integers contained in an interval of length at most $C M$, and let $\alpha, \beta, \gamma_0 \in \R$ satisfy $\|\alpha s^2 + \beta s + \gamma_0\| \leqslant E$ for all $s \in S$. Then there is a fraction $a/Q$ with
$$
1 \leqslant Q \ll_C d^{-3}, \qquad \left| \alpha - \frac{a}{Q} \right| \ll_C \frac{E}{d^3 M^2}.
$$
\end{lemma}
\begin{proof}
Let $s_1 < \cdots < s_r$ be the elements of $S$, so that $r \geqslant d M$. The $r - 1$ consecutive gaps have sum at most $C M$, so that at least half of them are at most $4 C/d$. By the pigeonhole principle there is an integer $1 \leqslant h \leqslant 4C/d$ such that $s, s + h \in S$ for at least $d^2 M/(16 C)$ values of $s$. Similarly, the differences $s' - s$ between an element $s$ among the first $\lfloor r/4 \rfloor$ elements and an element $s'$ among the last $\lfloor r/4 \rfloor$ elements lie in $[d M/4, C M]$, and there are at least $d^2 M^2/32$ such pairs. Hence there is an integer $d M/4 \leqslant H' \leqslant C M$ such that $s, s + H' \in S$ for at least $d^2 M/(32 C)$ values of $s$.

For $j \in \{h, H'\}$ and $s, s + j \in S$ we have
$$
\left\| 2 j \alpha s + \alpha j^2 + \beta j \right\| \leqslant 2E.
$$
By Lemma~\ref{lem:linear}, applied with $d^2/(32 C)$ in place of $d$ and $2E$ in place of $E$, which is possible if $c'_C$ is small enough, there are fractions $b_j/q_j$ with $q_j \ll_C d^{-2}$ and $|2 j \alpha - b_j/q_j| \ll_C E/(d^2 M)$. We put $Q := 2 h q_h \ll_C d^{-3}$ and $a := b_h$. Then
$$
\left| 2 H' \alpha - \frac{2 H' a}{Q} \right| = \frac{H'}{h} \left| 2 h \alpha - \frac{b_h}{q_h} \right| \ll_C \frac{E}{d^2},
$$
so that $|2 H' a/Q - b_{H'}/q_{H'}| \ll_C E/d^2$. Two distinct fractions with denominators $Q$ and $q_{H'}$ differ by at least $1/(Q q_{H'}) \gg_C d^5$. Since $E \leqslant c'_C d^7$, these two fractions are equal if $c'_C$ is small enough, and then
$$
\left| \alpha - \frac{a}{Q} \right| = \frac{1}{2 H'} \left| 2 H' \alpha - \frac{b_{H'}}{q_{H'}} \right| \ll_C \frac{E}{d^2 M H'} \ll_C \frac{E}{d^3 M^2}.
$$
\end{proof}

We also need the following elementary fact.
\begin{lemma}\label{lem:twoclasses}
Let $r$ be a prime, $k \geqslant 1$, and let $f(z) = z^2 + c_1 z + c_0$ with $c_0, c_1 \in \Z$. Then the solutions of $f(z) \equiv 0 \pmod{r^k}$ lie in at most two residue classes modulo $r^{\lceil k/2 \rceil}$. In particular, the congruence has at most $2 r^{\lfloor k/2 \rfloor}$ solutions modulo $r^k$.
\end{lemma}
\begin{proof}
Suppose that $z_1, z_2, z_3$ are solutions which are pairwise incongruent modulo $r^{\lceil k/2 \rceil}$. By Lagrange interpolation, the leading coefficient of $f$ is
$$
1 = \sum_{i = 1}^{3} \frac{f(z_i)}{\prod_{j \neq i} (z_i - z_j)}.
$$
Each denominator has $r$-adic valuation at most $2(\lceil k/2 \rceil - 1) \leqslant k - 1$, while $r^k \mid f(z_i)$. Hence the right-hand side is an $r$-adic integer divisible by $r$, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:labels}
There is an absolute constant $c'' > 0$ such that the following holds. Let $M \geqslant 1$, $0 < d \leqslant 1$ and $0 \leqslant E \leqslant c'' d^7$ with $d^3 M \geqslant 1/c''$. Let $S \subseteq [1, 4M] \cap \Z$ contain at least $d M$ elements, and let $\alpha, \beta, \gamma_0, \beta_1 \in \R$ with
$$
\left\| \alpha s^2 + \beta s + \gamma_0 \right\| \leqslant E \qquad (s \in S).
$$
Let $t, p$ be positive integers and let $g : S \to p^{-1}\Z/\Z$ satisfy $\|t g(s) - \alpha s - \beta_1\| \leqslant E/M$ for $s \in S$. Then the number of distinct values of $g$ on $S$ is
$$
\ll M^{o(1)} d^{-1} \left( t + \frac{p E}{M} \right).
$$
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:quadratic} with $C = 4$, after reducing the fraction, we may write $\alpha = a/Q + \alpha_1$ with $(a, Q) = 1$, $Q \ll d^{-3}$ and $|\alpha_1| M^2 \ll E/d^3$. Since $Q \cdot a s^2/Q = a s^2$ is an integer, multiplying the quadratic constraint by $Q$ gives
$$
\left\| Q \beta s + Q \gamma_0 \right\| \leqslant Q E + 16 Q |\alpha_1| M^2 \ll \frac{Q E}{d^3} \ll \frac{E}{d^6} \qquad (s \in S).
$$
Since $E/d^6 \leqslant c'' d$, Lemma~\ref{lem:linear} with $C = 4$ applies if $c''$ is small enough, and gives a reduced fraction $b/q$ with $q \ll 1/d$ and $|Q \beta - b/q| \ll Q E/(q d^4 M)$, such that $S$ lies in a single residue class modulo $q$. Thus $\beta = b/(q Q) + \beta_2$ with $|\beta_2| M \ll E/d^4$.

For $s, s' \in S$, the difference of the rational parts $a s^2/Q + b s/(q Q)$ at $s$ and $s'$ lies in $Q^{-1} \Z$, since $q \mid s - s'$. By the quadratic constraint, its distance to the nearest integer is at most
$$
2E + 16 |\alpha_1| M^2 + 4 |\beta_2| M \ll \frac{E}{d^4},
$$
which is less than $1/Q$ if $c''$ is small enough. Hence the rational part is constant modulo one on $S$. Consequently, the real quadratic polynomial $\phi(s) := \alpha_1 s^2 + \beta_2 s + \gamma_0$ has variation $o(1)$ on $S$ and lies within $E$ of a fixed element of $\R/\Z$, and therefore $\phi(s)$ lies in a fixed real interval $\mathcal{I}_0$ of length $2E$ for all $s \in S$.

Fix $s_0 \in S$ and write $s = s_0 + q n$ for $s \in S$. The constancy of the rational part gives
$$
n \left( a q^2 n + 2 a q s_0 + b \right) \equiv 0 \pmod Q.
$$
Let $r^{k} \| Q$. If $r \mid q$, then the second factor is congruent to $b$ modulo $r$, which is a unit since $(b, q) = 1$, and so $n \equiv 0 \pmod{r^k}$. If $r \nmid q$, then $a q^2$ is a unit modulo $r$, and Lemma~\ref{lem:twoclasses} shows that there are at most $2 r^{\lfloor k/2 \rfloor}$ solutions modulo $r^k$. Hence $S$ meets at most
$$
\mathcal{D} \leqslant 2^{\omega(Q)} \sqrt{Q} \ll Q^{2/3} \ll d^{-2}
$$
residue classes modulo $q Q$. In particular $\mathcal{D} \leqslant d M/4$ if $c''$ is small enough, and $\mathcal{D}^2 \leqslant 4^{\omega(Q)} Q \leqslant M^{o(1)} Q$, since $Q \ll d^{-3} \leqslant M$.

The set of real $s \in [1, 4M]$ with $\phi(s) \in \mathcal{I}_0$ is a union of at most two intervals. Let $J$ be the larger of their lengths. Counting the elements of $S$ in the $\mathcal{D}$ classes and the two intervals, we obtain $d M \leqslant 2 \mathcal{D} (J/(q Q) + 1)$, and hence $J \geqslant d M q Q/(4 \mathcal{D})$. In particular $\mathcal{D} \geqslant d q Q/16$, and so $\mathcal{D} \leqslant 4^{\omega(Q)} Q/\mathcal{D} \leqslant M^{o(1)}/d$. Considering the second difference of $\phi$ at the endpoints and the midpoint of the larger interval, we obtain $|\alpha_1| \leqslant 8E/J^2$.

Now let $s, s' \in S$ lie in the same one of the two intervals and in the same residue class modulo $q Q$. Then $a(s - s')/Q \in \Z$, and so
$$
t g(s) - t g(s') \equiv \alpha_1 (s - s') + O\left( \frac{E}{M} \right) \pmod 1, \qquad |\alpha_1 (s - s')| \leqslant \frac{8E}{J}.
$$
Thus on each interval and in each class, $t g(s)$ lies in an arc of length $O(E/J)$, since $J \leqslant 4M$. The elements $y \in p^{-1}\Z/\Z$ with $t y$ in an arc of length $\ell$ number at most $p \ell + t$. Hence the number of distinct values of $g$ is
$$
\ll \mathcal{D} \left( t + \frac{p E}{J} \right) \ll \frac{M^{o(1)}}{d} t + p E \frac{\mathcal{D}^2}{d M q Q} \ll M^{o(1)} d^{-1} \left( t + \frac{p E}{M} \right).
$$
\end{proof}

\begin{lemma}\label{lem:repeated}
Let $C_0 \geqslant 1$. There is a constant $c_0 > 0$, depending only on $C_0$, such that the following holds for large $X$. Let $X = M N$ with $X^{3/10} \leqslant M \leqslant N$, let $p$ be a prime with $4000 X < p < 8000 X$, and let $X^{-1/1000} \leqslant \rho \leqslant c_0$. Consider a bipartite graph whose left and right vertex sets are sets of integers in $[1, 4M]$, with at least $\rho M^2$ edges, and with labels $f(r), g(s) \in p^{-1} \Z/\Z$ of the left vertices $r$ and the right vertices $s$. Suppose that there is $b \in \R/\Z$ such that
\begin{equation}\label{eq:edge}
\left\| (s - r) (g(s) - f(r)) - b \right\| \leqslant \frac{C_0}{N}
\end{equation}
on all edges $(r, s)$. Then at least $\rho^{15} M^2 X^{-o(1)}$ ordered pairs of distinct right vertices have equal labels.
\end{lemma}
\begin{proof}
\textit{Three left vertices.} We partition $[1, 4M]$ into $\lceil 4 \rho^{-4} \rceil$ intervals of equal length $W \asymp \rho^4 M$, which we call blocks. Some block $\mathcal{B}$ contains the left endpoints of $\gg \rho W M$ edges. For a right vertex $s$ let $d_s$ be the number of its neighbours in $\mathcal{B}$. We discard the right vertices with $d_s < c_1 \rho W$, where $c_1 > 0$ is a sufficiently small absolute constant. The remaining degrees still satisfy $\sum_s d_s \gg \rho W M$. For a remaining vertex $s$, the $d_s - 1$ consecutive gaps between its neighbours in $\mathcal{B}$ have sum at most $W$, so that at least $(d_s - 1)/2$ of them are $O(1/\rho)$. For each such pair $r_0 < r_1$ of consecutive neighbours, at least $d_s/2 - 1$ neighbours $r_2$ of $s$ satisfy $|r_2 - r_0| \geqslant c_1 \rho W/4$, by counting the integers in a short interval. Hence the number of incidences between the right vertices and triples $(r_0, r_1, r_2)$ of common neighbours of this kind is
$$
\gg \sum_{s} d_s^2 \gg \frac{1}{M} \left( \sum_s d_s \right)^2 \gg \rho^2 W^2 M.
$$
There are $O(W^2/\rho)$ possible triples. Hence there is a fixed triple with
$$
1 \leqslant t := r_1 - r_0 \ll \rho^{-1}, \qquad \rho^5 M \ll |l| \ll \rho^4 M, \qquad l := r_2 - r_0,
$$
whose common neighbourhood $S$ satisfies $|S| \gg \rho^3 M$.

\textit{An affine formula at precision $1/(M N)$.} We fix real lifts of $f(r_0)$, $f(r_1)$ and $f(r_2)$. Subtracting \eqref{eq:edge} at the edge $(r_0, s)$ from \eqref{eq:edge} at the edges $(r_1, s)$ and $(r_2, s)$, we obtain
$$
t g(s) \equiv P_1(s) + e_1(s), \qquad l g(s) \equiv P_2(s) + e_2(s) \pmod 1, \qquad |e_i(s)| \leqslant \frac{2 C_0}{N} \qquad (s \in S),
$$
where $P_1(s) := (s - r_0) f(r_0) - (s - r_1) f(r_1)$ and $P_2(s) := (s - r_0) f(r_0) - (s - r_2) f(r_2)$ are real affine functions. Hence $l P_1(s) - t P_2(s) \equiv t e_2(s) - l e_1(s) \pmod 1$, and this is $O(|l|/N)$, since $t \ll \rho^{-1} \ll |l|$. Since $|l|/N \ll \rho^4 M/N \leqslant \rho^4$, Lemma~\ref{lem:linear} applies to the affine function $l P_1 - t P_2$ on $S$, with $C = 4$ and $d \asymp \rho^3$, if $c_0$ is small enough. Replacing its slope by the fraction given there changes it by $O(|l|/(\rho^3 N)) = O(\rho)$ on $S$, and the fraction times $s$ is constant modulo one on $S$. Hence there is a real affine function $P_3$ such that $l P_1(s) - t P_2(s) - P_3(s)$ is an integer and $|P_3(s)| = O(\rho)$ for all $s \in S$. Since $t e_2(s) - l e_1(s)$ is congruent to $P_3(s)$ modulo one and both have absolute value less than $1/2$, we have $P_3(s) = t e_2(s) - l e_1(s)$ on $S$. Eliminating $e_1(s)$, we obtain
\begin{equation}\label{eq:affine}
t g(s) \equiv \alpha s + \beta + \frac{t e_2(s)}{l} \pmod 1, \qquad \alpha s + \beta := P_1(s) - \frac{P_3(s)}{l},
\end{equation}
with an error of size $O(t/(|l| N))$. The gain in precision comes from the long gap $l$.

\textit{Counting the possible labels.} We multiply \eqref{eq:edge} at the edge $(r_0, s)$ by $t$ and use \eqref{eq:affine}. Since $s - r_0$ is an integer, we obtain that
$$
(s - r_0) \left( \alpha s + \beta - t f(r_0) \right) - t b
$$
lies within $E := 9 C_0 t M/(|l| N)$ of an integer for all $s \in S$, and \eqref{eq:affine} gives $\|t g(s) - \alpha s - \beta\| \leqslant E/M$. Here $E \ll \rho^{-6}/N \leqslant X^{-0.49}$, so that $E \leqslant c'' d^7$ and $d^3 M \geqslant 1/c''$ for $d \asymp \rho^3$. By Lemma~\ref{lem:labels} and $p \ll M N$, the number of distinct labels on $S$ is
$$
\ll X^{o(1)} \rho^{-3} \left( t + \frac{p E}{M} \right) \ll X^{o(1)} \rho^{-3} \left( \rho^{-1} + \frac{t M}{|l|} \right) \ll X^{o(1)} \rho^{-9}.
$$
By Cauchy--Schwarz inequality, there are at least $|S|^2 X^{-o(1)} \rho^{9} \gg \rho^{15} M^2 X^{-o(1)}$ ordered pairs $(s, s') \in S^2$ with $g(s) = g(s')$. The diagonal pairs number $|S| \leqslant 4M$, which is negligible since $\rho^{15} M \geqslant X^{0.285}$.
\end{proof}

\section{The mixed cube}\label{sec:cube}
For functions $f, F$ on $\F_p$ we put
$$
\cU(f; F) := \E_{x, h_1, h_2, h_3 \in \F_p} f(x) \prod_{0 \neq \omega \in \{0, 1\}^3} \cC^{|\omega|} F(x + \omega \cdot h),
$$
so that $\cU(F; F) = \|F\|_{U^3(\F_p)}^8$. In this section we prove the following estimate, in which the vertex at the origin carries a convolution.
\begin{proposition}\label{prop:cube}
Let $X$ be large, let $X = U V$ with $X^{3/10} \leqslant U \leqslant V$, and let $p$ be a prime with $4000 X < p < 8000 X$. Let $\alpha_u$, $\beta_v$ and $F$ be $1$-bounded functions, with $\alpha_u$ and $\beta_v$ supported on $u \sim U$ and $v \sim V$, and put
$$
C(x) := \sum_{\substack{u \sim U, \ v \sim V \\ u v \equiv x (\operatorname{mod} p)}} \alpha_u \beta_v \qquad (x \in \F_p).
$$
Put $\sigma := 0.000136$ and $\upsilon := 0.00242$. If $\|F\|_{U^2(\F_p)} \leqslant X^{-\upsilon}$, then
$$
|\cU(C; F)| \leqslant X^{-\sigma} + X^{-\sigma/2} \|F\|_{U^3(\F_p)}^4.
$$
\end{proposition}
\begin{proof}
Since $u v \leqslant 4X < p$, the residue of $u v$ modulo $p$ determines $u v$, and so $\max_x |C(x)| \leqslant X^{o(1)}$ by the divisor bound. For $h \in \F_p$ we put
$$
A_h(x) := C(x) \ov{F(x + h)}, \qquad B_h(x) := F(x) \ov{F(x + h)}.
$$
Fixing the last increment $h_3 = h$ and applying Fourier inversion in the other two increments, we obtain the identity
\begin{equation}\label{eq:cubefourier}
\cU(C; F) = \E_{h \in \F_p} \sum_{\xi \in \F_p} \wh{A_h}(\xi) \ov{\wh{B_h}(\xi)} \left| \wh{B_h}(\xi) \right|^2.
\end{equation}
Let $\Delta := X^{-\sigma}/(2 \max(1, \max_x |C(x)|))$. Since $|\wh{A_h}(\xi)| \leqslant \max_x |C(x)|$ and $\sum_{\xi} |\wh{B_h}(\xi)|^2 \leqslant 1$, the terms in \eqref{eq:cubefourier} with $|\wh{B_h}(\xi)| < \Delta$ contribute at most $X^{-\sigma}/2$. Let $\mathcal{H}$ be the set of $h$ for which some $\xi$ satisfies $|\wh{B_h}(\xi)| \geqslant \Delta$. For $h \in \mathcal{H}$ we choose a frequency $\xi(h)$ which maximizes $|\wh{A_h}(\xi)|$ among the frequencies with $|\wh{B_h}(\xi)| \geqslant \Delta$, and we put
$$
\cE := \E_{h} \mathbbm{1}_{\mathcal{H}}(h) \left| \wh{A_h}(\xi(h)) \right|^2.
$$
By Cauchy--Schwarz inequality, $(\sum_{\xi} |\wh{B_h}(\xi)|^3)^2 \leqslant \sum_{\xi} |\wh{B_h}(\xi)|^4$, and by Lemma~\ref{lem:gowersbasic} (iv), (v), the average over $h$ of the last sum is $\|F\|_{U^3}^8$. Hence, by Cauchy--Schwarz inequality in $h$,
$$
|\cU(C; F)| \leqslant \frac{X^{-\sigma}}{2} + \cE^{1/2} \|F\|_{U^3(\F_p)}^4.
$$
It suffices to show that $\cE < X^{-\sigma}$ for large $X$. We suppose that $\cE \geqslant X^{-\sigma}$, and we shall derive a contradiction if $X$ is large enough.

\textit{The selected frequencies are spread out.} For every $\zeta \in \F_p$, Parseval's identity and Cauchy--Schwarz inequality give
$$
\E_h \left| \wh{B_h}(\zeta) \right|^2 = \sum_{\alpha \in \F_p} \left| \wh{F}(\alpha) \right|^2 \left| \wh{F}(\alpha - \zeta) \right|^2 \leqslant \|F\|_{U^2(\F_p)}^4 \leqslant X^{-4 \upsilon}.
$$
Since $|\wh{B_h}(\xi(h))| \geqslant \Delta \geqslant X^{-\sigma - o(1)}$ for $h \in \mathcal{H}$, it follows that
\begin{equation}\label{eq:atom}
\max_{\zeta \in \F_p} \P_h\left( h \in \mathcal{H}, \ \xi(h) = \zeta \right) \leqslant X^{-4 \upsilon + 2 \sigma + o(1)}.
\end{equation}

\textit{From the convolution to a frequency constraint.} Let $c_h := \mathbbm{1}_{\mathcal{H}}(h) \ov{\wh{A_h}(\xi(h))}$, so that $\E_h |c_h|^2 = \cE$ and
$$
\cE = \frac{1}{p} \sum_{u \sim U} \sum_{v \sim V} \alpha_u \beta_v \E_h c_h \ov{F(h + u v)} e_p(- u v \xi(h)).
$$
By Cauchy--Schwarz inequality in $u$ and $h$, keeping the indicator function of $\mathcal{H}$ on the second side, and since $U V/p \leqslant 1$, we obtain after cancelling $\cE$ that
$$
X^{-\sigma} \leqslant \cE \leqslant \E_{u \sim U} \E_h \mathbbm{1}_{\mathcal{H}}(h) \left| \frac{1}{V} \sum_{v} \beta_v \ov{F(h + u v)} e_p(- u v \xi(h)) \right|^2,
$$
where $\E_{u \sim U}$ denotes the normalized sum over the integers $u \sim U$. We expand the square, writing the two variables as $v + k$ and $v$, and we extend $\beta$ by zero. For $z \in \F_p$ and $t \in \R$ we put
$$
T_z(y) := \ov{F(y + z)} F(y), \qquad \chi_z(h) := \mathbbm{1}_{\mathcal{H}}(h) e_p(- z \xi(h)), \qquad W_k(t) := \frac{1}{V} \sum_{v} \beta_{v + k} \ov{\beta_v} e(v t).
$$
After squaring, the average over $h$ is $\E_h T_{u k}(h + u v) \chi_{u k}(h)$, and Fourier inversion gives
$$
X^{-\sigma} \ll \E_{u \sim U} \E_{|k| < V} \left| \sum_{\lambda \in \F_p} \wh{T_{u k}}(\lambda) \wh{\chi_{u k}}(- \lambda) W_k\left( \frac{u \lambda}{p} \right) \right|,
$$
where $\E_{|k| < V}$ is the normalized sum over $|k| < V$. Since $\sum_{\lambda} |\wh{T_z}(\lambda)|^2 \leqslant 1$, two further applications of Cauchy--Schwarz inequality give
\begin{equation}\label{eq:chisquare}
X^{-2 \sigma} \ll \E_{u, k} \sum_{\lambda \in \F_p} \left| \wh{\chi_{u k}}(\lambda) \right|^2 \left| W_k\left( - \frac{u \lambda}{p} \right) \right|^2.
\end{equation}
We expand $|W_k(t)|^2 = V^{-1} \sum_{|w| < V} \varpi_{k, w} e(w t)$, where $|\varpi_{k, w}| \leqslant 1$ and the coefficients do not depend on $u$. The exact Fourier identity
$$
\sum_{\lambda \in \F_p} \left| \wh{\chi_z}(\lambda) \right|^2 e_p(- y \lambda) = \E_h \mathbbm{1}_{\mathcal{H}}(h) \mathbbm{1}_{\mathcal{H}}(h + y) e_p\left( z (\xi(h + y) - \xi(h)) \right)
$$
with $y = u w$ and $z = u k$ is the reason for keeping the support of $\chi$ in \eqref{eq:chisquare}. For fixed $w$ let $\mu_w$ be the measure on $\R/\Z$ of mass at most one which is the image of the uniform measure on the pairs $(u, h)$ with $u \sim U$, $h \in \F_p$, restricted to $h, h + u w \in \mathcal{H}$, under the map
$$
(u, h) \mapsto \frac{u (\xi(h + u w) - \xi(h))}{p} \pmod 1.
$$
We do not renormalize after the restriction. Taking absolute values after the average over $u$ in \eqref{eq:chisquare} and applying Cauchy--Schwarz inequality once more, we obtain
\begin{equation}\label{eq:mu}
X^{-4 \sigma} \ll \E_{|w| < V} \E_{|k| < V} \left| \wh{\mu_w}(k) \right|^2, \qquad \wh{\mu}(k) := \int_{\R/\Z} e(- k t) \dd \mu(t).
\end{equation}
For every positive measure $\mu$ on $\R/\Z$ of mass at most one we have
$$
\E_{|k| < V} \left| \wh{\mu}(k) \right|^2 \ll \sup_{b \in \R/\Z} \mu\left( \left\{ t : \|t - b\| \leqslant \frac{1}{V} \right\} \right).
$$
Indeed, with $J := 4 \lceil V \rceil$, the left-hand side is
$$
\ll \frac{1}{J} \sum_{|k| < J} \left(1 - \frac{|k|}{J}\right) \left| \wh{\mu}(k) \right|^2 = \int \int \frac{1}{J^2} \left| \sum_{0 \leqslant j < J} e(j (t - t')) \right|^2 \dd \mu(t) \dd \mu(t'),
$$
and the kernel is $\ll (1 + V \|t - t'\|)^{-2}$. Partitioning $\R/\Z$ into arcs of length $1/V$ and summing the inverse squares proves the claim. We choose a maximizing centre $b_w$ for each $\mu_w$. By \eqref{eq:mu}, a proportion $\gg X^{-4 \sigma}$ of the triples $(w, u, h)$ satisfy $h, h + u w \in \mathcal{H}$ and
\begin{equation}\label{eq:freqconstraint}
\left\| \frac{u (\xi(h + u w) - \xi(h))}{p} - b_w \right\| \leqslant \frac{1}{V}.
\end{equation}

\textit{From the graph to collisions.} We introduce an independent uniformly distributed integer $1 \leqslant r \leqslant U$ and write $h = a + r w$ and $s := r + u$. For $a \in \F_p$ and $|w| < V$ we consider the bipartite graph with left vertices $r \in [1, U]$ such that $a + r w \in \mathcal{H}$, right vertices $s \in [1, 3U]$ such that $a + s w \in \mathcal{H}$, and edges $(r, s)$ with $s - r \sim U$ satisfying \eqref{eq:freqconstraint} with $u = s - r$. We give the vertices the labels $\xi(a + r w)/p$ and $\xi(a + s w)/p$ in $p^{-1}\Z/\Z$. Then \eqref{eq:edge} holds with $C_0 = 1$, $b = b_w$ and $N = V$. Since $h$ is uniformly distributed for fixed $r$, $u$ and $w$, the average number of edges over $(a, w)$ is $\gg X^{-4 \sigma} U^2$, and the contribution of $w = 0$ to this average is $O(U^2/V)$. Let $\rho := c_2 X^{-4 \sigma}$ with a sufficiently small absolute constant $c_2 > 0$. Since each graph has $O(U^2)$ possible edges, a proportion $\gg \rho$ of the pairs $(a, w)$ with $w \neq 0$ give graphs with at least $\rho U^2$ edges. Lemma~\ref{lem:repeated} applies to these graphs with $(M, N) = (U, V)$, since $4 \sigma < 1/1000$.

We obtain $\gg \rho^{16} p V U^2 X^{-o(1)}$ tuples $(a, w, s, s')$ with $w \neq 0$ and $s \neq s'$, such that $h_1 := a + s w$ and $h_2 := a + s' w$ lie in $\mathcal{H}$ and $\xi(h_1) = \xi(h_2)$. For a fixed pair $(h_1, h_2)$, the non-zero integer $(s - s') w$ has absolute value at most $6 U V < p/2$, and so it is determined by $h_1 - h_2$. By the divisor bound there are $X^{o(1)}$ choices of $(s - s', w)$, then $O(U)$ choices of $s$, and then $a$ is determined. Hence, since $U V = X \asymp p$, two independent uniformly distributed elements $h_1, h_2$ of $\F_p$ satisfy $h_1, h_2 \in \mathcal{H}$ and $\xi(h_1) = \xi(h_2)$ with probability at least
$$
\rho^{16} X^{-o(1)} = X^{-64 \sigma - o(1)}.
$$
On the other hand, this probability is $\sum_{\zeta} \P_h(h \in \mathcal{H}, \xi(h) = \zeta)^2$, which is at most the largest atom in \eqref{eq:atom}. Since
$$
66 \sigma = 0.008976 < 0.00968 = 4 \upsilon,
$$
this is a contradiction for large $X$. Now the proof of Proposition~\ref{prop:cube} is completed.
\end{proof}

\section{A model for a convolution}\label{sec:model}
A convolution $C = \alpha * \beta$ of two sequences may have large Fourier coefficients near rationals with small denominators. Following Pouly \cite{PoulyBV1} and Li \cite{LRBBV319}, we construct a model $G$ for $C$ which retains these frequencies, while averaging in the logarithm of the variable. The model has two descriptions: an additive one, which is useful in arithmetic progressions, and a multiplicative one, which gives a bound for the total mass of its expansion into characters and Mellin frequencies. The difference from \cite{LRBBV319} is that we only need the Gowers norm of order three, which allows the larger values of the parameters below.

Throughout Sections~\ref{sec:model} and \ref{sec:uniformity}, $X$ is large, $B_2 > 0$ is fixed, and $U, V \geqslant 1$ satisfy $U V = X$ and $\min(U, V) \geqslant X^{3/10}$. Let $\alpha_u$ and $\beta_v$ be complex sequences supported on $u \sim U$ and $v \sim V$, with $|\alpha_u| \leqslant \tau(u)^{B_2}$ and $|\beta_v| \leqslant \tau(v)^{B_2}$, and put
$$
C(n) := \sum_{u v = n} \alpha_u \beta_v.
$$
Thus $C$ is supported on $(X, 4X]$ and $|C(n)| \leqslant X^{o(1)}$. We put
\begin{equation}\label{eq:modelrange}
R := X^{1/100}, \qquad T := R^{3/2}, \qquad Z := X^{0.00162}.
\end{equation}
The constants implied by $\ll$ and $O(\cdot)$ in Sections~\ref{sec:model} and \ref{sec:uniformity} may depend on $B_2$ and on the fixed functions $\Psi$ and $\Phi$ below.

Let $\Psi$ be a fixed smooth function supported in $(1/2, 5)$ with $0 \leqslant \Psi \leqslant 1$ and $\Psi = 1$ on $[1, 4]$, and let $\Phi$ be a fixed smooth function supported in $(-1, 1)$ with $|\Phi| \leqslant 1$ and $\Phi(0) = 1$. We put
$$
\mathcal{K}(w) := \int_{-1}^{1} \Phi(t) e(t w) \dd t, \qquad \mathcal{K}_T(w) := T \mathcal{K}(T w) = \int_{-T}^{T} \Phi\left(\frac{t}{T}\right) e(t w) \dd t.
$$
Then $\mathcal{K}$ is a Schwartz function and $\int_{\R} \mathcal{K}(w) \dd w = \Phi(0) = 1$. For $k \geqslant 1$ we write
$$
\mathfrak{c}_k(n) := \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} e_k(h n)
$$
for the Ramanujan sum, where $\sideset{}{^{*}}\sum$ denotes a sum over reduced residues. For $n > 0$ we define
\begin{equation}\label{eq:model}
G(n) := \Psi\left(\frac{n}{X}\right) \sum_{k \leqslant R} \sum_{y \geqslant 1} \frac{C(y)}{y} \mathfrak{c}_k(n - y) \mathcal{K}_T\left(\log \frac{n}{y}\right),
\end{equation}
and we put $G(n) := 0$ for $n \leqslant 0$. Thus $G$ is supported on $(X/2, 5X)$.
\begin{proposition}\label{prop:model}
We have
\begin{equation}\label{eq:basicmodel}
\max_{n} |G(n)| \leqslant X^{o(1)}, \qquad \sup_{\theta \in \R/\Z} \left| \wh{C}(\theta) - \wh{G}(\theta) \right| \leqslant X^{1 + o(1)} R^{-1/2}.
\end{equation}
Moreover, if $\mathcal{I}$ is an interval, then the second estimate remains true, with an additional factor $O(\log X)$ on the right-hand side, when $C$ and $G$ are replaced by $C \mathbbm{1}_{\mathcal{I}}$ and $G \mathbbm{1}_{\mathcal{I}}$.
\end{proposition}
The last assertion follows from the second estimate, since on the integers in $(0, 10X)$ the indicator function of $\mathcal{I}$ is a linear combination of the functions $n \mapsto e(r n/(10X))$ with coefficients of total modulus $O(\log X)$. The first estimate in \eqref{eq:basicmodel} is proved after Lemma~\ref{lem:mellin} below.

\subsection{Fourier approximation}
For real $y \in [X, 4X]$ and $\theta \in \R$ we put
$$
D_y(\theta) := \frac{1}{y} \int_0^{\infty} \Psi\left(\frac{v}{X}\right) \mathcal{K}_T\left(\log \frac{v}{y}\right) e(-\theta v) \dd v, \qquad E_y(\theta) := e(y \theta) D_y(\theta).
$$
\begin{lemma}\label{lem:arch}
For every fixed integer $B \geqslant 1$ and for $X \leqslant y \leqslant 4X$ we have
\begin{equation}\label{eq:arch}
|D_y(\theta)| \ll_B \left(1 + \frac{X |\theta|}{T}\right)^{-B}, \qquad |E_y(\theta)| + y \left| \frac{\partial}{\partial y} E_y(\theta) \right| \ll 1, \qquad E_y(\theta) = 1 + O\left( \frac{1 + X|\theta|}{T} \right).
\end{equation}
\end{lemma}
\begin{proof}
The function $v \mapsto y^{-1} \Psi(v/X) \mathcal{K}_T(\log(v/y))$ has $L^1$ norm $O(1)$, and its $B$-th derivative has $L^1$ norm $O_B((T/X)^B)$, by the rapid decay of $\mathcal{K}$ and its derivatives. Integration by parts $B$ times gives the first bound. For the other bounds we substitute $w = T \log(v/y)$, which gives
$$
E_y(\theta) = \int_{\R} \mathcal{K}(w) \Psi\left(\frac{y e^{w/T}}{X}\right) e^{w/T} e\left(-\theta y (e^{w/T} - 1)\right) \dd w.
$$
On the support of the integrand, $e^{w/T}$ lies between two positive constants, so that $|w| \ll T$. On the oscillatory factor, the operator $y \partial_y$ is equal to $T (1 - e^{-w/T}) \partial_w$. Integrating by parts in $w$ and using $T |1 - e^{-w/T}| \ll |w|$, we obtain the bound for $y \partial_y E_y(\theta)$. Finally, since $\Psi(y/X) = 1$ and $\int \mathcal{K} = 1$, the mean value theorem gives $E_y(\theta) - 1 \ll \int |\mathcal{K}(w)| (1 + X|\theta|) |w| T^{-1} \dd w \ll (1 + X|\theta|)/T$.
\end{proof}

We now prove the second estimate in \eqref{eq:basicmodel}. Let $\xi \in \R$. We expand $\mathfrak{c}_k$ and apply Poisson summation to the sum over $n$. Since $y \theta \equiv y \xi - y h/k \pmod 1$ for $\theta \in \xi - h/k + \Z$, we obtain
\begin{equation}\label{eq:poismodel}
\wh{G}(\xi) = \sum_{k \leqslant R} \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} \sum_{\theta \in \xi - h/k + \Z} \sum_{y} C(y) e(-y \xi) E_y(\theta).
\end{equation}
Distinct fractions $h/k$ with $k \leqslant R$ are separated by at least $R^{-2}$ modulo one, and $2 R^3/X < R^{-2}$. Hence at most one pair of a fraction $h/k$ and an element $\theta \in \xi - h/k + \Z$ satisfies $|\theta| \leqslant R^3/X$. For all other pairs we have $X|\theta|/T \geqslant R^{3/2}$, and by Lemma~\ref{lem:arch} with $B = 3$ and $\sum_y |C(y)| \leqslant X^{1 + o(1)}$, their total contribution to \eqref{eq:poismodel} is $\ll X^{1 + o(1)} R^{2} \cdot R^{-9/2} \leqslant X^{1 + o(1)} R^{-1}$.

Suppose first that there is a pair with $|\theta| \leqslant 2R/X$. By Lemma~\ref{lem:arch}, its term is
$$
\sum_{y} C(y) e(-y \xi) \left(1 + O\left(\frac{R}{T}\right)\right) = \wh{C}(\xi) + O\left(X^{1 + o(1)} R^{-1/2}\right),
$$
and so $\wh{G}(\xi) - \wh{C}(\xi) \ll X^{1 + o(1)} R^{-1/2}$.

Otherwise, let $h/d$ be a reduced fraction with $1 \leqslant d \leqslant \lfloor X/R \rfloor$ and $|\xi - h/d| \leqslant 1/(d \lfloor X/R \rfloor)$, which exists by Dirichlet's theorem. If $d \leqslant R$, then $\xi - h/d$ would be a lift with $|\xi - h/d| \leqslant 2R/X$, so that $d > R$. For every $Z' > 0$, Cauchy--Schwarz inequality in $u$ gives
\begin{align}
\nonumber \left| \sum_{y \leqslant Z'} C(y) e(-y \xi) \right|^2 \leqslant&\ X^{o(1)} U \sum_{v, v' \sim V} \left| \sum_{\substack{u \sim U \\ u v, u v' \leqslant Z'}} e(-(v - v') u \xi) \right| \\
\nonumber \leqslant&\ X^{1 + o(1)} \left( U + \sum_{1 \leqslant h' \leqslant 2V} \min\left(U, \|h' \xi\|^{-1}\right) \right) \\
\nonumber \ll&\ X^{2 + o(1)} \left( \frac{1}{U} + \frac{1}{V} + \frac{1}{d} + \frac{d}{X} \right),
\end{align}
since the conditions $u v, u v' \leqslant Z'$ define an interval of $u$, and since the points $h' \xi$ with $h'$ in an interval of length $d/2$ are separated by at least $1/(2d)$ modulo one. As $d > R$, $d \leqslant X/R$ and $\min(U, V) \geqslant X^{3/10} \geqslant R$, this is $\ll X^{2 + o(1)} R^{-1}$. In particular $\wh{C}(\xi) \ll X^{1 + o(1)} R^{-1/2}$. By partial summation and Lemma~\ref{lem:arch}, the same bound holds for the term in \eqref{eq:poismodel} with $|\theta| \leqslant R^3/X$, if it exists. Hence $\wh{G}(\xi) \ll X^{1 + o(1)} R^{-1/2}$, and the second estimate in \eqref{eq:basicmodel} follows.

\subsection{The multiplicative expansion}
In the following lemma, $\sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)}$ denotes a sum over primitive characters modulo $d$, including the trivial character of modulus one.
\begin{lemma}\label{lem:mellin}
There are measurable functions $B_{l, \chi} : [-T, T] \to \C$, defined for $l \leqslant R$ and for primitive characters $\chi$ modulo $d \leqslant R/l$, such that for every $n > 0$,
\begin{equation}\label{eq:mellin}
G(n) = \Psi\left(\frac{n}{X}\right) \sum_{\substack{l \leqslant R \\ l \mid n}} \sum_{d \leqslant R/l} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} B_{l, \chi}(t) \chi\left(\frac{n}{l}\right) e(t \log n) \dd t,
\end{equation}
and
\begin{equation}\label{eq:mass}
\max_{l \leqslant R} \sum_{d \leqslant R/l} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} |B_{l, \chi}(t)| \dd t \leqslant X^{o(1)}.
\end{equation}
\end{lemma}
By \eqref{eq:mellin}, \eqref{eq:mass} and the divisor bound, we have $|G(n)| \leqslant \tau(n) X^{o(1)} \leqslant X^{o(1)}$, which is the first estimate in \eqref{eq:basicmodel}. Clearly, \eqref{eq:mass} continues to hold if the functions $B_{l, \chi}$ are restricted to any measurable subset of the parameters.

We need a hybrid form of the multiplicative large sieve.
\begin{lemma}\label{lem:hybrid}
Let $T R^2 \leqslant N_1 \leqslant 4X$, and let $a_n$ be complex numbers supported on $n \sim N_1$ with $|a_n| \leqslant X^{o(1)}$. Then
\begin{equation}\label{eq:hybrid}
\sum_{d \leqslant R} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} \left| \sum_{n \sim N_1} \frac{a_n}{n} \chi(n) e(-t \log n) \right|^2 \dd t \leqslant X^{o(1)}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\phi$ be the indicator function of $[0, 1/(3T)]$. Its Fourier transform $\wh{\phi}(t) = \int \phi(\varsigma) e(-t \varsigma) \dd \varsigma$ satisfies $|\wh{\phi}(t)| \gg 1/T$ for $|t| \leqslant T$. For a fixed character $\chi$, the function $t \mapsto \wh{\phi}(t) \sum_n a_n n^{-1} \chi(n) e(-t \log n)$ is the Fourier transform of $\varsigma \mapsto \sum_n a_n n^{-1} \chi(n) \phi(\varsigma - \log n)$. By Plancherel's theorem, the left-hand side of \eqref{eq:hybrid} is
$$
\ll T^2 \int_{\R} \sum_{d \leqslant R} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \left| \sum_{\varsigma - 1/(3T) \leqslant \log n \leqslant \varsigma} \frac{a_n}{n} \chi(n) \right|^2 \dd \varsigma.
$$
For each $\varsigma$ the inner sum is over an interval of length $O(N_1/T)$, so that Lemma~\ref{lem:largesieve} bounds the sum over $d$ and $\chi$ by $O(R^2 + N_1/T)$ times the corresponding sum of $|a_n/n|^2$. Since each $n$ belongs to the interval for a set of $\varsigma$ of measure $1/(3T)$, the left-hand side of \eqref{eq:hybrid} is
$$
\ll T (R^2 + N_1/T) \sum_{n \sim N_1} \frac{|a_n|^2}{n^2} \leqslant X^{o(1)} \frac{T R^2 + N_1}{N_1} \leqslant X^{o(1)}.
$$
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mellin}]
For $k = d r$ and a primitive character $\chi$ modulo $d$, we put
$$
F_{k, \chi}(n) := \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} \chi(h) e_k(h n).
$$
The characters modulo $k$ are in bijection with the pairs $(d, \chi)$ with $d \mid k$ and $\chi$ primitive modulo $d$, so that the orthogonality of characters on the reduced residues modulo $k$ gives
$$
\mathfrak{c}_k(n - y) = \frac{1}{\varphi(k)} \sum_{d r = k} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} F_{k, \chi}(n) \ov{F_{k, \chi}(y)}.
$$
We claim that
\begin{equation}\label{eq:gauss}
F_{d r, \chi}(n) = \tau(\chi) \sum_{\substack{l \mid r \\ l \mid n}} l \mu\left(\frac{r}{l}\right) \chi\left(\frac{r}{l}\right) \ov{\chi}\left(\frac{n}{l}\right),
\end{equation}
where $\tau(\chi)$ is the Gauss sum, so that $|\tau(\chi)|^2 = d$, also for $d = 1$. Indeed, since $\chi(h) = 0$ unless $(h, d) = 1$, we may replace the condition $(h, d r) = 1$ by $(h, r) = 1$, which we detect by M\"obius inversion. Writing $h = (r/l) h'$ with $l \mid r$, the sum over $h' (\operatorname{mod} d l)$ of $\chi(h') e_{d l}(h' n)$ vanishes unless $l \mid n$, in which case it equals $l \tau(\chi) \ov{\chi}(n/l)$. We do not need to assume that $(d, r) = 1$.

We insert \eqref{eq:gauss} into both factors and $\mathcal{K}_T(\log(n/y)) = \int_{-T}^{T} \Phi(t/T) e(t \log n - t \log y) \dd t$ into \eqref{eq:model}, and we replace $\chi$ by $\ov{\chi}$. This gives \eqref{eq:mellin}, where $B_{l, \chi}(t)$ is $\Phi(t/T)$ times
$$
\sum_{\substack{r \leqslant R/d \\ l \mid r}} \frac{d \, l \, \mu(r/l) \ov{\chi}(r/l)}{\varphi(d r)} \sum_{e \mid r} e \, \mu\left(\frac{r}{e}\right) \chi\left(\frac{r}{e}\right) \sum_{e \mid y} \frac{C(y)}{y} \ov{\chi}\left(\frac{y}{e}\right) e(-t \log y).
$$
To prove \eqref{eq:mass}, it suffices to show that for every $l \leqslant R$,
\begin{equation}\label{eq:masssum}
\sum_{\substack{r \leqslant R \\ l \mid r}} \sum_{d \leqslant R/r} \frac{d l}{\varphi(d r)} \sum_{e \mid r} e \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} \left| \sum_{e \mid y} \frac{C(y)}{y} \chi\left(\frac{y}{e}\right) e(-t \log y) \right| \dd t \leqslant X^{o(1)}.
\end{equation}
In the innermost sum we write $y = u v$, $e_1 := (u, e)$ and $e_2 := e/e_1$. Then $u = e_1 u'$ with $(u', e_2) = 1$, and the condition $e \mid u v$ is equivalent to $v = e_2 v'$. Moreover $\chi(y/e) = \chi(u') \chi(v')$. Hence the innermost sum is $e^{-1} e(-t \log e)$ times a sum over the $\tau(e)$ factorizations $e = e_1 e_2$ of products of two sums of the shape \eqref{eq:hybrid}, with $a_{u'} = \alpha_{e_1 u'} \mathbbm{1}_{(u', e_2) = 1}$ and $a_{v'} = \beta_{e_2 v'}$, over $u' \sim U/e_1$ and $v' \sim V/e_2$ respectively. Both lengths are at least $X^{3/10}/R \geqslant T R^2$ by \eqref{eq:modelrange}. By Cauchy--Schwarz inequality in $d$, $\chi$ and $t$ and by Lemma~\ref{lem:hybrid}, the sum over $d \leqslant R/r$, $\chi$ and $t$ of the absolute value of the innermost sum is at most $X^{o(1)}/e$. Since $d/\varphi(d r) \leqslant X^{o(1)}/r$, the left-hand side of \eqref{eq:masssum} is
$$
\leqslant X^{o(1)} \sum_{\substack{r \leqslant R \\ l \mid r}} \frac{l}{r} \tau(r) \leqslant X^{o(1)}.
$$
Now the proof of Lemma~\ref{lem:mellin} is completed.
\end{proof}

\section{Third-order uniformity of the remainder}\label{sec:uniformity}
In this section we keep the notation of Section~\ref{sec:model}. Let $p_0$ be a prime with $4000 X < p_0 < 8000 X$, and put $F := C - G$. Since $C$ and $G$ are supported on $(X/2, 5X) \subseteq (0, p_0/2)$, we view them as functions on $\F_{p_0}$. The aim of this section is the following estimate.
\begin{proposition}\label{prop:U3}
We have
$$
\|F\|_{U^3(\F_{p_0})} \ll X^{-1.65 \cdot 10^{-5}}.
$$
Moreover, for every interval $\mathcal{I}$ we have $\|F \mathbbm{1}_{\mathcal{I}}\|_{U^3(\F_{p_0})} \ll X^{-1.65 \cdot 10^{-5}} \log X$.
\end{proposition}
The second assertion follows from the first one, by Lemma~\ref{lem:gowersbasic} (iii), since the indicator function of an interval of integers contained in $(0, p_0/2)$ is a linear combination of additive characters of $\F_{p_0}$ with coefficients of total modulus $O(\log X)$.

\subsection{The second-order norm}
The Fourier transform of $F$ on $\F_{p_0}$ is $\xi \mapsto p_0^{-1} (\wh{C} - \wh{G})(\xi/p_0)$. By Lemma~\ref{lem:gowersbasic} (v), Parseval's identity and Proposition~\ref{prop:model}, we obtain
\begin{equation}\label{eq:U2}
\|F\|_{U^2(\F_{p_0})}^4 = \sum_{\xi \in \F_{p_0}} |\wh{F}(\xi)|^4 \leqslant \max_{\xi} |\wh{F}(\xi)|^2 \E_x |F(x)|^2 \leqslant X^{o(1)} R^{-1},
\end{equation}
and hence $\|F\|_{U^2(\F_{p_0})} \ll X^{-0.00248}$. We split the parameters in \eqref{eq:mellin}: let $G_{\mathrm{lo}}$ be the function obtained by restricting them to $\max(d, |t|) < Z$, where $d$ is the modulus of $\chi$, and put $G_{\mathrm{hi}} := G - G_{\mathrm{lo}}$.

\subsection{Local and real Gowers norms}
\begin{lemma}\label{lem:charU3}
For every primitive character $\chi$ modulo $d$ we have
$$
\|\chi\|_{U^3(\Z/d\Z)} \ll d^{-1/24 + o(1)}.
$$
\end{lemma}
\begin{proof}
By the Chinese remainder theorem, $\chi$ is a product of primitive characters modulo the prime powers $r^k \| d$, and the Gowers norm of such a product is the product of the Gowers norms of the factors. Since a bound $O(1)$ at each prime factor of $d$ costs only $d^{o(1)}$, it suffices to show that $\|\chi\|_{U^3(\Z/r^k\Z)}^8 \ll (k + 1) r^{-k/3}$ for every primitive character $\chi$ modulo a prime power $r^k$.

Suppose first that $k = 1$. Then $\chi$ is non-trivial, of order $o_{\chi} \geqslant 2$ say, and $\ov{\chi}(y) = \chi(y^{o_{\chi} - 1})$ for all $y \in \F_r$. For all $h \in \F_r^3$ outside a set of proportion at most $64/r$, the eight elements $\omega \cdot h$ are distinct. For such $h$ we have $\prod_{\omega} \cC^{|\omega|} \chi(x + \omega \cdot h) = \chi(f_h(x))$, where
$$
f_h(x) := \prod_{|\omega| \text{ even}} (x + \omega \cdot h) \prod_{|\omega| \text{ odd}} (x + \omega \cdot h)^{o_{\chi} - 1}
$$
has eight distinct roots, among which the root $x = 0$ is simple. Thus $f_h$ is not a constant multiple of an $o_{\chi}$-th power, and Lemma~\ref{lem:weilchar} gives $|\sum_{x} \chi(f_h(x))| \leqslant 7 \sqrt{r}$. Hence $\|\chi\|_{U^3(\F_r)}^8 \leqslant 64/r + 7 r^{-1/2}$.

Now let $k \geqslant 2$ and $\kappa := \lfloor k/2 \rfloor$, so that $\kappa \geqslant k/3$. Since $2(k - \kappa) \geqslant k$, the map $z \mapsto 1 + r^{k - \kappa} z$ is an injective homomorphism from $\Z/r^{\kappa}\Z$ to the group of units modulo $r^k$. Hence there is an integer $\nu$ with $\chi(1 + r^{k - \kappa} z) = e_{r^{\kappa}}(\nu z)$ for all $z$, and $r \nmid \nu$, since the primitive character $\chi$ is non-trivial on the units $1 + r^{k - 1} z$. For $h$ modulo $r^k$ we put $D_h(x) := \chi(x + h) \ov{\chi(x)}$. We average the Fourier coefficient $\wh{D_h}(\xi)$ on $\Z/r^k\Z$ over the translations of $x$ by $r^{k - \kappa} z$. If $x$ and $x + h$ are units, then
$$
D_h(x + r^{k - \kappa} z) e_{r^k}\left(- \xi r^{k - \kappa} z\right) = D_h(x) e_{r^{\kappa}}\left( z \left( \nu \ov{(x + h)} - \nu \ov{x} - \xi \right) \right),
$$
where the bars denote inverses modulo $r^{\kappa}$. The average over $z$ vanishes unless
$$
\xi x (x + h) \equiv - \nu h \pmod{r^{\kappa}}.
$$
Let $v := v_r(h)$. If $v < \kappa$, this congruence forces $v_r(\xi) = v$ modulo $r^{\kappa}$, and after division by $r^v$ and multiplication by a unit it becomes a monic quadratic congruence in $x$ modulo $r^{\kappa - v}$. By Lemma~\ref{lem:twoclasses}, its solutions lie in at most two classes modulo $r^{\lceil (\kappa - v)/2 \rceil}$, so that $|\wh{D_h}(\xi)| \leqslant 2 r^{-\lceil (\kappa - v)/2 \rceil}$ for all $\xi$. By Parseval's identity,
$$
\sum_{\xi} \left| \wh{D_h}(\xi) \right|^4 \leqslant \max_{\xi} \left| \wh{D_h}(\xi) \right|^2 \leqslant 4 r^{-(\kappa - v)_{+}},
$$
where we use the trivial bound if $v \geqslant \kappa$. Since $\P(v_r(h) = v) \leqslant r^{-v}$, Lemma~\ref{lem:gowersbasic} (iv), (v) give
$$
\|\chi\|_{U^3(\Z/r^k\Z)}^8 = \E_h \|D_h\|_{U^2}^4 \leqslant 4 \sum_{0 \leqslant v < \kappa} r^{-v} r^{-(\kappa - v)} + r^{-\kappa} \ll (k + 1) r^{-k/3}.
$$
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:step}
Let $\chi$ be a character modulo $d$, and let $b, v$ be integers. Then
$$
\left\| \chi(v + b \cdot) \right\|_{U^3(\Z/d\Z)} \leqslant (b, d)^{1/2} \|\chi\|_{U^3(\Z/d\Z)}.
$$
The same holds with $\Z/d\Z$ replaced by $\Z/d'\Z$ for every multiple $d'$ of $d$.
\end{lemma}
\begin{proof}
Put $g := (b, d)$. As $x$ and $h_1, h_2, h_3$ run over $\Z/d\Z$, the elements $v + b x$ and $b h_i$ run uniformly over the class $v \pmod g$ and over the multiples of $g$ respectively. Hence the eighth power of the left-hand side is the average of $\prod_{\omega} \cC^{|\omega|} \chi(y + \omega \cdot k)$ over $y, k_1, k_2, k_3$ modulo $d$, conditioned on $y + \omega \cdot k \equiv v \pmod{g}$ for all $\omega$. The probability of this condition is $g^{-4}$. Thus the eighth power is $g^{4} \|\chi \mathbbm{1}_{\cdot \equiv v (\operatorname{mod} g)}\|_{U^3(\Z/d\Z)}^8$, and Lemma~\ref{lem:gowersbasic} (iii) gives the claim, since the indicator function of a residue class modulo $g$ is a combination of additive characters modulo $d$ with coefficients of total modulus one. The last assertion holds since the Gowers norm of a $d$-periodic function is the same on $\Z/d\Z$ and on $\Z/d'\Z$.
\end{proof}

For real $t$ we put $f_t(y) := \Psi(y) e(t \log y)$ for $y > 0$ and $f_t(y) := 0$ for $y \leqslant 0$.
\begin{lemma}\label{lem:real}
We have $\|f_t\|_{U^3(\R)} \ll (1 + |t|)^{-1/48}$.
\end{lemma}
\begin{proof}
We may assume that $|t| \geqslant 2$. The integrand in the definition of $\|f_t\|_{U^3(\R)}^8$ vanishes unless $1/2 < x < 5$ and $|h_i| < 5$ for all $i$. The region where $\min_i |h_i| \leqslant |t|^{-1/6}$ has volume $O(|t|^{-1/6})$ there. For fixed $h$ with $\min_i |h_i| > |t|^{-1/6}$, the integrand is non-zero only on the interval of $x$ on which all $x + \omega \cdot h$ lie in $(1/2, 5)$, and there it is $w_h(x) e(t \phi_h(x))$ with a weight $w_h$ of bounded variation and with
$$
\phi_h'(x) = \sum_{\omega} \frac{(-1)^{|\omega|}}{x + \omega \cdot h} = 6 h_1 h_2 h_3 \int_{[0, 1]^3} (x + \varsigma \cdot h)^{-4} \dd \varsigma.
$$
Since $x + \varsigma \cdot h$ lies in the convex hull of the points $x + \omega \cdot h$, the derivative $\phi_h'$ is monotone and satisfies $|\phi_h'(x)| \gg |h_1 h_2 h_3| > |t|^{-1/2}$. The first derivative test gives the bound $O(|t|^{-1/2})$ for the integral over $x$. Hence $\|f_t\|_{U^3(\R)}^8 \ll |t|^{-1/6}$.
\end{proof}

\subsection{Large conductors or large Mellin frequencies}
\begin{lemma}\label{lem:high}
We have $\|G_{\mathrm{hi}}\|_{U^3(\F_{p_0})} \ll X^{o(1)} Z^{-1/96}$.
\end{lemma}
\begin{proof}
We write $L_{\omega} := x + \omega \cdot h$ for $\omega \in \{0, 1\}^3$. Since $G_{\mathrm{hi}}$ is supported on $(X/2, 5X)$ and $p_0 > 4000 X$, there is no wrap-around in a contributing cube: if all vertices of a cube in $\F_{p_0}$ lie in the support, then $x$ and the differences $h_i$ have integer representatives with $x \in (X/2, 5X)$ and $|h_i| < 5X$, and then all the integers $L_{\omega}$ are less than $p_0/2$ in absolute value. Hence
$$
\|G_{\mathrm{hi}}\|_{U^3(\F_{p_0})}^8 = p_0^{-4} \sum_{(x, h) \in \Z^{4}} \prod_{\omega} \cC^{|\omega|} G_{\mathrm{hi}}(L_{\omega}).
$$
We insert \eqref{eq:mellin} at each vertex, with parameters $(l_{\omega}, \chi_{\omega}, t_{\omega})$, where $\chi_{\omega}$ is a primitive character modulo $d_{\omega}$ and $\max(d_{\omega}, |t_{\omega}|) \geqslant Z$. For fixed parameters we put
$$
F_{\omega}(y) := \mathbbm{1}_{l_{\omega} \mid y} \chi_{\omega}\left(\frac{y}{l_{\omega}}\right), \qquad P := \prod_{\omega} l_{\omega} d_{\omega} \leqslant R^8, \qquad C_{*} := \E_{(x, h) (\operatorname{mod} P)} \prod_{\omega} \cC^{|\omega|} F_{\omega}(L_{\omega}),
$$
and
$$
\mathcal{I}(\mathbf{t}) := \int_{\R^{4}} \prod_{\omega} \cC^{|\omega|} f_{t_{\omega}}(\varsigma + \omega \cdot \varrho) \dd \varsigma \dd \varrho.
$$
The functions $F_{\omega}$ are periodic modulo $P$. We split the sum over $(x, h)$ into residue classes modulo $P$ and compare each sum over a class with an integral. The function $\prod_{\omega} \cC^{|\omega|} \Psi(L_{\omega}/X) e(t_{\omega} \log L_{\omega})$ is supported in a box of side $O(X)$ and its gradient is $O((1 + T)/X)$. After the change of variables $(x, h) = X(\varsigma, \varrho)$, we obtain that the contribution of fixed parameters to $\|G_{\mathrm{hi}}\|_{U^3}^8$ is, up to a factor of modulus one, the product of $\prod_{\omega} \cC^{|\omega|} B_{l_{\omega}, \chi_{\omega}}(t_{\omega})$ and
$$
\left(\frac{X}{p_0}\right)^{4} C_{*} \mathcal{I}(\mathbf{t}) + O\left( \frac{P (1 + T)}{X} \right).
$$
By \eqref{eq:mass}, summed over $l_{\omega} \leqslant R$, the total contribution of the error term is $\ll X^{o(1)} R^{8} \cdot R^{8} (1 + T)/X \leqslant X^{-1/2}$.

\textit{The local factor.} Let $\rho(\mathbf{l})$ denote the density of the $(x, h) \in \Z^{4}$ with $l_{\omega} \mid L_{\omega}$ for all $\omega$, and put
$$
J := \operatorname{lcm}_{\omega} l_{\omega}, \qquad b_{\omega} := \frac{J}{l_{\omega}}, \qquad g_{\omega} := (d_{\omega}, b_{\omega}).
$$
We write $(x, h) = (x_0, h_0) + J (x', h')$, where $(x_0, h_0)$ runs over the residues modulo $J$ satisfying the divisibilities $l_{\omega} \mid L_{\omega}(x_0, h_0)$, and $(x', h')$ runs over the residues modulo $P/J$. Then $F_{\omega}(L_{\omega}) = \chi_{\omega}(v_{\omega} + b_{\omega} L_{\omega}(x', h'))$ with $v_{\omega} := L_{\omega}(x_0, h_0)/l_{\omega}$, and this is a $d_{\omega}$-periodic function of $L_{\omega}(x', h')$, where $d_{\omega} \mid P/J$. By Lemma~\ref{lem:gowersbasic} (i) on $\Z/(P/J)\Z$, Lemma~\ref{lem:step}, Lemma~\ref{lem:charU3} and the trivial bound, we obtain
$$
|C_{*}| \leqslant \rho(\mathbf{l}) \prod_{\omega} X^{o(1)} \min\left(1, g_{\omega}^{1/2} d_{\omega}^{-1/24}\right) \leqslant X^{o(1)} \rho(\mathbf{l}) \prod_{\omega} g_{\omega}^{1/8} d_{\omega}^{-1/96}.
$$
By Lemma~\ref{lem:gowersbasic} (i) on $\R$ and Lemma~\ref{lem:real}, we have $|\mathcal{I}(\mathbf{t})| \ll \prod_{\omega} (1 + |t_{\omega}|)^{-1/48}$. Since $\max(d_{\omega}, |t_{\omega}|) \geqslant Z$ for all $\omega$, it follows that
\begin{equation}\label{eq:localreal}
|C_{*} \mathcal{I}(\mathbf{t})| \leqslant X^{o(1)} Z^{-8/96} \rho(\mathbf{l}) \prod_{\omega} g_{\omega}^{1/8}.
\end{equation}

\textit{The divisibility densities.} We claim that, uniformly for fixed $l_0 \leqslant R$ and $d_0 \leqslant R$,
\begin{equation}\label{eq:rhog}
\sum_{(l_{\omega} \leqslant R)_{\omega \neq 0}} \rho(\mathbf{l}) g_0 \leqslant \frac{X^{o(1)}}{l_0}.
\end{equation}
We take $(x, h)$ uniformly distributed modulo a multiple of $\operatorname{lcm}(1, 2, \ldots, \lfloor R \rfloor)$, and we condition on $x$ with $l_0 \mid x$. Since $J/l_0$ divides $\operatorname{lcm}_{\omega \neq 0} l_{\omega}$, we have
$$
g_0 \leqslant \sum_{e \mid d_0} e \mathbbm{1}_{e \mid \operatorname{lcm}_{\omega \neq 0} l_{\omega}}.
$$
If $e \mid \operatorname{lcm}_{\omega \neq 0} l_{\omega}$, then for each prime power $r^{k} \| e$ we may choose a vertex $\omega \neq 0$ with $r^{k} \mid l_{\omega}$; there are at most $7^{\omega(e)}$ such assignments. For a fixed assignment, the divisibilities $l_{\omega} \mid L_{\omega}$ imply that $r^{k} \mid L_{\omega}$ for the assigned vertices, and conditionally on $x$ these divisibilities hold with probability exactly $1/e$, since each non-zero $\omega$ has a coordinate equal to one and the assigned prime powers are pairwise coprime. To count the possible $l_{\omega}$ on this event, we insert $\prod_{\omega \neq 0} \tau_R(L_{\omega})$, where $\tau_R(y) := \sum_{l \leqslant R} \mathbbm{1}_{l \mid y}$. For every fixed integer $k' \geqslant 1$, grouping the $k'$-tuples of divisors according to their least common multiple gives
$$
\E_y \tau_R(y)^{k'} \leqslant \sum_{j \leqslant R^{k'}} \frac{\tau(j)^{k'}}{j} \leqslant X^{o(1)},
$$
where $y$ is uniformly distributed modulo a multiple of $\operatorname{lcm}(1, 2, \ldots, \lfloor R \rfloor)$. Conditionally on $x$, each $L_{\omega}$ with $\omega \neq 0$ is uniformly distributed, and so H\"older's inequality with a fixed large integer exponent $A'$ bounds the conditional expectation of $\prod_{\omega \neq 0} \tau_R(L_{\omega})$ on the assigned event by $X^{o(1)} e^{-1 + 1/A'}$. Summing over the assignments and over $e \mid d_0$, we obtain the bound $X^{o(1)} l_0^{-1} d_0^{1/A'}$ for the left-hand side of \eqref{eq:rhog}. Since $A'$ is arbitrary and $d_0 \leqslant R$, this proves \eqref{eq:rhog}.

\textit{Completion of the proof.} By \eqref{eq:localreal} and H\"older's inequality with eight equal exponents, applied to the measure $\rho(\mathbf{l}) \prod_{\omega} |B_{l_{\omega}, \chi_{\omega}}(t_{\omega})|$ on the parameters, it suffices to show that for each vertex $\omega$ the first moment of $g_{\omega}$ with respect to this measure is at most $X^{o(1)}$. The affine automorphisms of the cube $\{0, 1\}^3$ preserve the uniform distribution of $(x, h)$ and permute the vertices transitively, so that it suffices to consider the origin. We sum the masses at the seven other vertices for fixed $\mathbf{l}$ by \eqref{eq:mass}, then we use \eqref{eq:rhog}, and finally we use \eqref{eq:mass} at the origin and $\sum_{l_0 \leqslant R} 1/l_0 \ll \log X$. This gives the bound $X^{o(1)}$ for each moment. Hence
$$
\|G_{\mathrm{hi}}\|_{U^3(\F_{p_0})}^8 \leqslant X^{o(1)} Z^{-8/96} + O(X^{-1/2}),
$$
which proves the lemma, since $Z^{-8/96} \geqslant X^{-1/2}$.
\end{proof}

\subsection{Small conductors and small Mellin frequencies}
For functions $f, F_1 : \F_{p_0} \to \C$ we put
$$
\mathcal{M}(f) := \sum_{\xi \in \F_{p_0}} \max_{h \in \F_{p_0}} \left| \wh{\Delta_h f}(\xi) \right|^2.
$$
\begin{lemma}\label{lem:mixed}
For all functions $f, F_1 : \F_{p_0} \to \C$ we have
$$
|\cU(f; F_1)| \leqslant \mathcal{M}(f)^{1/4} \|F_1\|_{U^2(\F_{p_0})} \|F_1\|_{U^3(\F_{p_0})}^{6}.
$$
\end{lemma}
\begin{proof}
For functions $g, G_1$ on $\F_{p_0}$ we put $\cU_2(g; G_1) := \E_{x, h_1, h_2} g(x) \ov{G_1(x + h_1)} \ov{G_1(x + h_2)} G_1(x + h_1 + h_2)$. Applying Cauchy--Schwarz inequality to the two opposite faces $\omega_3 = 0$ and $\omega_3 = 1$ of the cube, we obtain
$$
|\cU(f; F_1)|^2 \leqslant \|F_1\|_{U^3}^8 \E_{y} \left| \cU_2(\Delta_y f; \Delta_y F_1) \right|.
$$
Fourier inversion gives $|\cU_2(\Delta_y f; \Delta_y F_1)| \leqslant \sum_{\xi} a(\xi) |\wh{\Delta_y F_1}(\xi)|^3$ with $a(\xi) := \max_{y} |\wh{\Delta_y f}(\xi)|$. By Parseval's identity and Cauchy--Schwarz inequality,
$$
\E_y \left| \wh{\Delta_y F_1}(\xi) \right|^2 = \sum_{\alpha} \left| \wh{F_1}(\alpha) \right|^2 \left| \wh{F_1}(\alpha - \xi) \right|^2 \leqslant \|F_1\|_{U^2}^4
$$
for every $\xi$. Hence, by Cauchy--Schwarz inequality and Lemma~\ref{lem:gowersbasic} (iv), (v),
$$
\E_y |\cU_2(\Delta_y f; \Delta_y F_1)| \leqslant \mathcal{M}(f)^{1/2} \left( \sum_{\xi} \E_y \left| \wh{\Delta_y F_1}(\xi) \right|^2 \E_y \left| \wh{\Delta_y F_1}(\xi) \right|^4 \right)^{1/2} \leqslant \mathcal{M}(f)^{1/2} \|F_1\|_{U^2}^2 \|F_1\|_{U^3}^4,
$$
and the lemma follows.
\end{proof}

\begin{lemma}\label{lem:envelope}
We have $\mathcal{M}(G_{\mathrm{lo}}) \leqslant X^{o(1)} Z^{6}$.
\end{lemma}
\begin{proof}
Fix $h \in \F_{p_0}$ and let $r_h$ be its centred representative. In a non-zero value of $\Delta_h G_{\mathrm{lo}}(x)$, the centred representative of $x$ lies in $(X/2, 5X)$, and since any difference of two points of the support is already centred, the two arguments are the integers $x$ and $x + r_h$. We insert \eqref{eq:mellin}, restricted to $\max(d, |t|) < Z$, at both factors. For fixed parameters, each factor $\mathbbm{1}_{l \mid y} \chi(y/l)$ is a linear combination of at most $d \leqslant Z$ indicator functions of residue classes modulo $l d$, with coefficients of modulus at most one. The intersection of two such classes is empty or a single class modulo $m := \operatorname{lcm}(l_1 d_1, l_2 d_2) \leqslant R^2$. The product of the two smooth weights $\Psi(y/X) e(t \log y)$ has total variation $O(1 + Z)$ on the interval of $x$. Expanding the single residue class into additive characters modulo $m$ and summing by parts, we find that for fixed parameters the Fourier transform of $\Delta_h G_{\mathrm{lo}}$ at $\xi$ is
$$
\ll Z^{3} \frac{1}{m} \sum_{b' (\operatorname{mod} m)} \frac{1}{1 + X \|\xi/p_0 - b'/m\|}.
$$
For fixed $m$, both $l_1$ and $l_2$ divide $m$, so that there are at most $\tau(m)^2 \leqslant X^{o(1)}$ choices of $(l_1, l_2)$, and after fixing these divisors we use \eqref{eq:mass} to sum over all remaining parameters. Hence, uniformly in $h$,
$$
\left| \wh{\Delta_h G_{\mathrm{lo}}}(\xi) \right| \leqslant X^{o(1)} Z^{3} \sum_{m \leqslant R^2} \frac{1}{m} \sum_{b' (\operatorname{mod} m)} \frac{1}{1 + X \|\xi/p_0 - b'/m\|}.
$$
After reducing the fractions $b'/m$, a reduced fraction $b''/q$ receives the weight $\sum_{m \leqslant R^2,\, q \mid m} 1/m \ll (\log X)/q$. These fractions are separated by at least $R^{-4} \geqslant 1/X$. Hence for the kernel $(1 + X \|\xi/p_0 - b''/q\|)^{-1}$, the sum over the fractions at each $\xi$ and the sum over $\xi \in \F_{p_0}$ at each fraction are both $O(\log X)$. By Cauchy--Schwarz inequality with these weights, we obtain
$$
\mathcal{M}(G_{\mathrm{lo}}) \leqslant X^{o(1)} Z^{6} (\log X)^4 \sum_{q \leqslant R^2} \frac{\varphi(q)}{q^2} \leqslant X^{o(1)} Z^{6}.
$$
\end{proof}

\subsection{Proof of Proposition~\ref{prop:U3}}
By \eqref{eq:basicmodel} we have $\max_x |F(x)| \leqslant X^{o(1)}$. Put $B := \|F\|_{U^3(\F_{p_0})}$. Since $G = G_{\mathrm{lo}} + G_{\mathrm{hi}}$, we have
\begin{equation}\label{eq:threeparts}
B^8 = \cU(F; F) = \cU(C; F) - \cU(G_{\mathrm{lo}}; F) - \cU(G_{\mathrm{hi}}; F).
\end{equation}
For the first term we divide $\alpha_u$, $\beta_v$ and $F$ by upper bounds $X^{o(1)} \geqslant 1$ for their absolute values, and we apply Proposition~\ref{prop:cube}, interchanging the roles of $U$ and $V$ if necessary. The normalized function satisfies the hypothesis of Proposition~\ref{prop:cube}, since $\|F\|_{U^2} \ll X^{-0.00248}$ and $0.00248 > \upsilon$, and its $U^3$ norm is at most $B$. Hence
$$
|\cU(C; F)| \leqslant X^{o(1)} \left( X^{-0.000136} + X^{-0.000068} B^4 \right).
$$
For the second term, Lemma~\ref{lem:mixed}, Lemma~\ref{lem:envelope} and \eqref{eq:U2} give
$$
|\cU(G_{\mathrm{lo}}; F)| \leqslant X^{o(1)} Z^{3/2} X^{-0.00248} B^6 = X^{-0.00005 + o(1)} B^6.
$$
For the third term, Lemma~\ref{lem:gowersbasic} (i) and Lemma~\ref{lem:high} give
$$
|\cU(G_{\mathrm{hi}}; F)| \leqslant \|G_{\mathrm{hi}}\|_{U^3} B^7 \leqslant X^{-0.000016875 + o(1)} B^7.
$$
Inserting these bounds into \eqref{eq:threeparts}, we obtain
$$
B^8 \leqslant X^{o(1)} \left( X^{-0.000136} + X^{-0.000068} B^4 + X^{-0.00005} B^6 + X^{-0.000016875} B^7 \right).
$$
Comparing $B^8$ with the largest of the four terms on the right-hand side, we obtain $B \leqslant X^{-0.000016875 + o(1)}$ in each case. This proves Proposition~\ref{prop:U3}.

\section{Amplification on the longer side}\label{sec:amplification}
In this section we prove a power saving for the count of the solutions of $m n \equiv a \pmod q$ when the weight of $m$ has a small Gowers norm of order three. We follow the amplification argument of Pouly \cite{PoulyBV1}, in the form given by Li \cite{LRBBV319}, and we keep track of the ratios of the lengths, since the convolution will always be placed on the longer side. Throughout this section, $a$ is a fixed non-zero integer and $B_0 > 0$ is fixed. We put
\begin{equation}\label{eq:ampparams}
c := 1.6 \cdot 10^{-5}, \qquad \lambda := \frac{c}{32}, \qquad L := Y^{\lambda}, \qquad E := L^{1/24}, \qquad H := L^{0.09}, \qquad D_{*} := L^{0.36}.
\end{equation}
Here $H$ is the cutoff for greatest common divisors.
\begin{proposition}\label{prop:amp}
Let $Y$ be large and let $M, N, Q \geqslant 1$ satisfy
\begin{equation}\label{eq:amprange}
M N \asymp Y^2, \qquad 1 \ll S_M := \frac{M}{Y} \ll E, \qquad (\log Y)^{-B_0} \ll S_Q := \frac{Q}{Y} \ll E.
\end{equation}
Let $p_0$ be a prime with $10 M < p_0 < 20000 M$, and let $F$ and $\xi$ be $1$-bounded functions supported on $m \sim M$ and $n \sim N$ respectively. If $\|F\|_{U^3(\F_{p_0})} \leqslant Y^{-c}$, then
\begin{equation}\label{eq:amp}
\cS := \sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \xi_n \right| \ll Y^2 L^{-1/1000},
\end{equation}
where the implied constant depends on $a$, $B_0$ and the implied constants in \eqref{eq:amprange}.
\end{proposition}
We have $N \asymp Y/S_M$, and we put $U_0 := \max(1, M/Q)$. Powers of $\log Y$ and of $S_Q^{-1}$ are absorbed into $Y^{o(1)}$. We shall use repeatedly that
\begin{equation}\label{eq:ratios}
S_Q U_0 \leqslant \max(S_Q, S_M) \ll E, \qquad U_0 \leqslant Y^{o(1)} E.
\end{equation}

\subsection{The first square}
Let $\gamma_q$ be complex numbers of modulus at most one, supported on $q \sim Q$ with $(q, a) = 1$, such that
$$
\cS = \sum_{q} \gamma_q \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \xi_n.
$$
On the support we have $(n, q) = 1$. For each $n \sim N$ let $\mathcal{P}_n$ be the set of primes $p \sim L$ with $p \nmid n$, so that $|\mathcal{P}_n| \gg L/\log L$. We insert the average over $p \in \mathcal{P}_n$ and group the terms according to the reduced residue class $h \equiv q p \pmod n$. By Cauchy--Schwarz inequality over $n$ and $h$ we obtain
\begin{equation}\label{eq:firstsquare}
|\cS|^2 \leqslant \left(\sum_{n \sim N} \frac{\varphi(n)}{|\mathcal{P}_n|^2}\right) \sum_{n \sim N} \sum_{\substack{h (\operatorname{mod} n) \\ (h, n) = 1}} \left| \sum_{\substack{q \sim Q,\ p \in \mathcal{P}_n \\ q p \equiv h (\operatorname{mod} n)}} \gamma_q \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \right|^2,
\end{equation}
and the first factor is $\ll Y^{o(1)} N^2/L^2$. We expand the square. We call the moduli $q_1, q_2$, the primes $p, \ell$, and the two arguments of $F$ by $m$ and $m_2$; thus $m n \equiv a \pmod{q_1}$, $m_2 n \equiv a \pmod{q_2}$ and $q_1 p \equiv q_2 \ell \pmod n$. For given $n$ and $q_i$ the number of possible $m$ or $m_2$ is at most $M/Q + 1 \leqslant 2 U_0$, and for given $q_i$ and $m$ the number of possible $n$ is at most $N/Q + 1 \leqslant Y^{o(1)}$.

The terms with $q_1 p = q_2 \ell$ contribute $\ll Y^{o(1)} N Q L U_0^2$, by the divisor bound. Otherwise $n$ divides the non-zero integer $q_1 p - q_2 \ell$, so it has $\ll Y^{o(1)}$ possible values, and the total number of terms is $\ll Y^{o(1)} Q^2 L^2 U_0^2$. The terms with $p = \ell$ or $(q_1 q_2, p \ell) > 1$ contribute $\ll Y^{o(1)} Q^2 L U_0^2$, and we discard them. For the remaining terms we write
\begin{equation}\label{eq:rdef}
q_1 = g s, \qquad q_2 = g t, \qquad (s, t) = 1, \qquad s p - t \ell = r n.
\end{equation}
Here we have used $(g, n) = 1$, and $r$ is a non-zero integer with $|r| \leqslant 4 Q L/(g N) \ll L S_M S_Q/g$. Since $(s, t) = 1$, $p \neq \ell$ and $(s t, p \ell) = 1$, we have $(s p, t \ell) = 1$, and hence
$$
(r n, s t p \ell) = 1.
$$
The terms with $g > H$ contribute $\ll Y^{o(1)} \sum_{g > H} (Q/g)^2 L^2 U_0^2 \ll Y^{o(1)} Q^2 L^2 U_0^2/H$, and we discard them.

We further restrict the summation to
\begin{equation}\label{eq:regular}
|r| \geqslant \frac{L S_M S_Q}{H}, \qquad (m, r) \leqslant H.
\end{equation}
To bound the cost, fix $g \leqslant H$, $s$, $m$ and $\ell$. Since $(m, g s) = 1$, the congruence $m n \equiv a \pmod{g s}$ leaves $\ll Y^{o(1)}$ values of $n$. The number of rejected non-zero $r$ is $\ll Y^{o(1)} L S_M S_Q/H$, by counting the small integers and the multiples of the divisors of $m$ larger than $H$. Given also $r$, the congruence $s p \equiv r n \pmod \ell$ leaves at most two values of $p$, and then $t = (s p - r n)/\ell$ is fixed and there are at most $2 U_0$ values of $m_2$. Summing over $g \leqslant H$, $s$, $m$ and $\ell$, the cost is
$$
\ll Y^{o(1)} \sum_{g \leqslant H} \frac{Q}{g} \cdot M \cdot L \cdot \frac{L S_M S_Q}{H} \cdot U_0 \ll Y^{o(1)} \frac{Q M L^2 S_M S_Q U_0}{H}.
$$
Let $\mathcal{W}$ denote the sum of the remaining terms, with their coefficients. We multiply the costs by the first factor $Y^{o(1)} N^2/L^2$ and divide by $Y^4$. Since $N \asymp Y/S_M$, $Q = S_Q Y$ and $M = S_M Y$, the ratios of the four costs to $Y^4$ are, up to factors $Y^{o(1)}$,
$$
\frac{S_Q U_0^2}{S_M^3 L}, \qquad \frac{S_Q^2 U_0^2}{S_M^2 L}, \qquad \frac{S_Q^2 U_0^2}{S_M^2 H}, \qquad \frac{S_Q^2 U_0}{H},
$$
and by \eqref{eq:ratios} and $S_M \gg 1$ all of them are $\ll Y^{o(1)} E^2/H$. Hence
\begin{equation}\label{eq:firstloss}
\frac{|\cS|^2}{Y^4} \ll Y^{o(1)} \left( \frac{E^2}{H} + \frac{|\mathcal{W}|}{Y^2 L^2 S_M^2} \right).
\end{equation}

\subsection{The second square}
For coprime $s$ and $t$ let $u$ and $v$ be the unique integers with
$$
s u - t v = a, \qquad 1 \leqslant u \leqslant t.
$$
Then $|v| \leqslant 2 s$. We reduce the congruences $m n \equiv a \pmod s$ and $m_2 n \equiv a \pmod t$ by means of \eqref{eq:rdef}. Since $\ell m n \equiv \ell a \pmod s$ and $r v n = v(s p - t \ell) \equiv - t v \ell \equiv \ell a \pmod s$, and since $(n, s) = 1$, we have $\ell m \equiv r v \pmod s$. Similarly $p m_2 \equiv r u \pmod t$. Hence there are integers $j$ and $k$ with
\begin{equation}\label{eq:jk}
\ell m = j s + r v, \qquad p m_2 = k t + r u, \qquad |j|, |k| \ll L g \left( \frac{S_M}{S_Q} + S_M S_Q \right) \ll Y^{o(1)} L g E^2.
\end{equation}
Conversely, for integers $j, k, m, m_2, n$ satisfying \eqref{eq:rdef} and \eqref{eq:jk}, we have the identities
$$
s (v p - u \ell + j n) = \ell (m n - a), \qquad t (v p - u \ell + k n) = p (m_2 n - a),
$$
and so the two original congruences $m n \equiv a \pmod{g s}$ and $m_2 n \equiv a \pmod{g t}$ are equivalent to
\begin{equation}\label{eq:lifts}
g \ell \mid v p - u \ell + j n, \qquad g p \mid v p - u \ell + k n.
\end{equation}

We now apply Cauchy--Schwarz inequality, keeping $g, s, t$ and the prime $\ell$ outside. Write $z = (p, r, j, k)$ for the inner variables, and let $B_z := F(m) \ov{F(m_2)}$ if all the conditions hold and $B_z := 0$ otherwise, where $n$, $m$ and $m_2$ are given by \eqref{eq:rdef} and \eqref{eq:jk}. There are $\ll Q^2 L$ choices of $(g, s, t, \ell)$, and hence
\begin{equation}\label{eq:secondsquare}
|\mathcal{W}|^2 \ll Q^2 L \mathcal{V}, \qquad \mathcal{V} := \sum_{g, s, t, \ell} \left| \sum_{z} B_z \right|^2.
\end{equation}
We denote the variables of the second copy by $z' = (p', r', j', k')$, and the corresponding arguments by $n'$, $m'$ and $m'_2$. Both copies have the same $g$, $s$, $t$, $u$, $v$ and $\ell$. For given $g, s, t, \ell, p$ the number of possible $n$ is at most the number of divisors of $s p - t \ell$. Thus there are $\ll Y^{o(1)} Q^2 L^2 U_0^2$ choices of $(g, s, t, \ell, z)$, and $\ll Y^{o(1)} Q^2 L^3 U_0^4$ terms in the expansion of $\mathcal{V}$.

\subsection{An integral minor}
We define
\begin{equation}\label{eq:minor}
d := \frac{j r' - j' r}{\ell} = \frac{r' m - r m'}{s}, \qquad b := j t + r u, \qquad b' := j' t + r' u.
\end{equation}
The two fractions agree by \eqref{eq:jk}, and since $(s, \ell) = 1$, $d$ is an integer. Since $|r|, |r'| \ll L S_M S_Q/g$ and $s \asymp Q/g$, we have $|d| \ll L S_M^2$. We restrict the summation in $\mathcal{V}$ to the terms with
\begin{equation}\label{eq:transverse}
|d| > \frac{L S_M^2}{D_{*}}, \qquad r k' - r' k \neq 0.
\end{equation}
To bound the cost, fix $g, s, t, \ell$ and $z$. For each $d$, the equation $r' m - r m' = s d$ determines $r'$ modulo $|r|/(m, r) \geqslant L S_M S_Q/H^2$, by \eqref{eq:regular}. This leaves $O(H^2)$ values of $r'$, and each of them determines $m'$. There are $\ll Y^{o(1)}$ values of $n'$ with $m' n' \equiv a \pmod{g s}$. Now $p' = (t \ell + r' n')/s$ is determined, and there are at most $2 U_0$ values of $m'_2$. Thus the terms with $|d| \leqslant L S_M^2/D_{*}$, including $d = 0$, give $\ll Y^{o(1)} L S_M^2 H^2 U_0/D_{*}$ values of $z'$. If $r k' = r' k$, then \eqref{eq:jk} gives $r p' m'_2 = r' p m_2$. Since $(p', r') = 1$, the prime $p'$ divides $p m_2$, and this leaves $\ll Y^{o(1)}$ values of $p'$, $\ll Y^{o(1)}$ values of $n'$ and at most $4 U_0^2$ values of $(m', m'_2)$. Writing $\mathcal{V}_{*}$ for the restricted sum and putting
$$
\mathcal{V}_0 := \frac{Y^2 L^3 S_M^4}{S_Q^2},
$$
we obtain, since $S_Q^4 U_0^3/S_M^2 \ll E^4$ and $S_Q^4 U_0^4/S_M^4 \ll E^4$ by \eqref{eq:ratios},
\begin{equation}\label{eq:secondloss}
\frac{|\mathcal{V} - \mathcal{V}_{*}|}{\mathcal{V}_0} \ll Y^{o(1)} \frac{Q^2 L^3 S_M^2 H^2 U_0^3/D_{*} + Q^2 L^2 U_0^4}{\mathcal{V}_0} \ll Y^{o(1)} \left( \frac{E^4 H^2}{D_{*}} + \frac{E^4}{L} \right).
\end{equation}

We put $X_0 := (m, m')^{t}$ and $B := (b, b')^{t}$. The matrix identity
$$
\pmat{\ell m & b \\ \ell m' & b'} = \pmat{j & r \\ j' & r'} \pmat{s & t \\ v & u}
$$
and \eqref{eq:minor} give
\begin{equation}\label{eq:detXB}
\det(X_0, B) = a d, \qquad s b = t \ell m + a r, \qquad s b' = t \ell m' + a r',
\end{equation}
and
\begin{equation}\label{eq:recover}
s = \frac{r' m - r m'}{d}, \qquad v = \frac{j m' - j' m}{d}, \qquad t = \frac{r' b - r b'}{\ell d}, \qquad u = \frac{j b' - j' b}{\ell d}.
\end{equation}
In particular, $L M/3 \leqslant b, b' \leqslant 9 L M$ for large $Y$, since $s, t \in (Q/g, 2Q/g]$ and $|a r| + |a r'| \ll L S_M S_Q/g$.

\subsection{The third square}
We first count the matrices $(X_0, B)$. For fixed $X_0$ put $h := (m, m')$. The integer $d$ must satisfy $h \mid a d$ and $|d| \ll L S_M^2$, so there are $\ll |a| L S_M^2/h$ possible values of $d \neq 0$. For each of them, the possible $B$ lie in a coset of $\Z X_0/h$, and there are $\ll L h$ of them in the box $b, b' \ll L M$. Summing over $X_0$, we see that there are $\ll_a Y^{2} L^2 S_M^4$ possible matrices $(X_0, B)$.

For a fixed matrix $(X_0, B)$, the integer $d = \det(X_0, B)/a$ is determined. We call a choice
$$
\pi = (g, \ell, z, z')
$$
admissible for $(X_0, B)$ if \eqref{eq:recover} and the formulas above give a term of $\mathcal{V}_{*}$ satisfying all the conditions; this term is unique. The remaining two arguments of $F$ are linear forms in $B$:
\begin{align}
\nonumber m_2 = L_{\pi, 1}(B) :=&\ \frac{b + (k - j) t}{p} = \frac{(k r' - r j') b + r (j - k) b'}{p \ell d}, \\
\nonumber m'_2 = L_{\pi, 2}(B) :=&\ \frac{b' + (k' - j') t}{p'} = \frac{(k' - j') r' b + (j r' - k' r) b'}{p' \ell d}.
\end{align}
The determinant of the two rows of numerator coefficients is $\ell d (k r' - k' r)$, which is non-zero by \eqref{eq:transverse}. We apply Cauchy--Schwarz inequality to remove $F(m) \ov{F(m')}$, and we obtain
\begin{equation}\label{eq:thirdsquare}
|\mathcal{V}_{*}|^2 \ll Y^2 L^2 S_M^4 \cdot \cU, \qquad \cU := \sum_{X_0, B} \left| \sum_{\pi \text{ admissible}} \ov{F(L_{\pi, 1}(B))} F(L_{\pi, 2}(B)) \right|^2.
\end{equation}
In particular, with $\cU_0 := Y^2 L^4 S_M^4/S_Q^4$ we have $|\mathcal{V}_{*}|^2/\mathcal{V}_0^2 \ll \cU/\cU_0$.

\subsection{How often can a direction recur?}
\begin{lemma}\label{lem:recur}
Fix a matrix $(X_0, B)$ and a non-zero vector $y_0 \in \Z^2$. The number of admissible $\pi$ such that the vector of numerator coefficients of $L_{\pi, 1}$, or of $L_{\pi, 2}$, is proportional to $y_0$ is
\begin{equation}\label{eq:multiplicity}
\ll Y^{o(1)} D_{*} H^4 U_0.
\end{equation}
\end{lemma}
\begin{proof}
Consider first the form $L_{\pi, 1}$, and let $(A, C)$ be the primitive vector proportional to $y_0$. Then
$$
(k r' - r j', r(j - k)) = h_0 (A, C), \qquad p \ell d m_2 = h_0 (A b + C b')
$$
for some non-zero integer $h_0$, and $A b + C b' \neq 0$. If $p \nmid h_0$, then $p$ divides the fixed non-zero integer $A b + C b'$. If $p \mid h_0$, then $p \mid j - k$, since $(p, r) = 1$, and then $p \mid b$, since $b = p m_2 - (k - j) t$ by \eqref{eq:jk} and \eqref{eq:minor}. Thus there are $\ll Y^{o(1)}$ values of $p$. Next, by \eqref{eq:detXB} and \eqref{eq:rdef},
$$
s(p m - b) = r(m n - a), \qquad (s, r) = 1,
$$
and $m n \neq a$. Hence $r$ divides the non-zero integer $p m - b$, which leaves $\ll Y^{o(1)}$ values of $r$.

Now both $r' m \equiv r m'$ and $r' b \equiv r b'$ hold modulo $|d|$, by \eqref{eq:recover}. They determine $r'$ in at most one class modulo $|d|/(m, b, d)$. By \eqref{eq:detXB} and \eqref{eq:regular}, $(m, b)$ divides $(m, a r)$, so that $(m, b) \leqslant |a| H$. Since $|d| > L S_M^2/D_{*}$ and $|r'| \ll L S_M S_Q$, there are $\ll_a 1 + D_{*} H S_Q/S_M$ values of $r'$. The prime $\ell$ divides the non-zero integer $r' b - r b' = \ell d t$, which leaves $\ll Y^{o(1)}$ values of $\ell$. As above, $r'$ divides $p' m' - b' \neq 0$, and since $|r'|/(m', r') \geqslant L S_M S_Q/H^2$, this leaves $O(1 + H^2/(S_M S_Q))$ values of $p'$. Since $S_M \gg 1$ and $S_Q \ll E \leqslant H$, the number of pairs $(r', p')$ is
$$
\ll \left(1 + \frac{D_{*} H S_Q}{S_M}\right) \left(1 + \frac{H^2}{S_M S_Q}\right) \ll Y^{o(1)} D_{*} H^3.
$$
Finally $g \leqslant H$. The moduli $s$ and $t$ are now given by \eqref{eq:recover}, without using $j$ and $j'$, and they determine $u$ and $v$. Then $j = (\ell m - r v)/s$ and $j' = (\ell m' - r' v)/s$ are determined. The prescribed direction gives
$$
k (C r' + A r) = r (A j + C j').
$$
If $C r' + A r = 0$, then also $A j + C j' = 0$, so that $(A, C)$ would be orthogonal to both $(r, r')$ and $(j, j')$, which forces $j r' - j' r = \ell d = 0$. Hence $k$ is determined. The variable $k'$ is not determined by $(X_0, B)$ and the direction, since $m'_2$ is not an entry of $(X_0, B)$. However, by \eqref{eq:lifts} for the second copy, $k'$ lies in a single residue class modulo $g p'$, because $n' = (s p' - t \ell)/r'$ is coprime to $g p'$. Moreover $p' m'_2 = k' t + r' u$ restricts $k'$ to an interval of length $O(p' M/t) = O(L g M/Q)$, so that there are $O(1 + M/Q) = O(U_0)$ values of $k'$. Altogether we obtain \eqref{eq:multiplicity} for $L_{\pi, 1}$. Interchanging the two copies changes the sign of $d$ and gives the same bound for $L_{\pi, 2}$.
\end{proof}

In the expansion of $\cU$ there are $\ll Y^{o(1)} Q^2 L^3 U_0^4$ pairs of a matrix $(X_0, B)$ and an admissible choice $\pi$, by the count after \eqref{eq:secondsquare}. For each of the four possible pairings of a form of $\pi$ with a form of the second choice $\widetilde{\pi}$, we apply Lemma~\ref{lem:recur} to $\widetilde{\pi}$. Hence the terms in which a form of $\widetilde{\pi}$ is proportional to a form of $\pi$ contribute $\ll Y^{o(1)} Q^2 L^3 U_0^5 D_{*} H^4$ to $\cU$. Since $S_Q^6 U_0^5/S_M^4 \ll E^6$ by \eqref{eq:ratios}, this gives
\begin{equation}\label{eq:thirdloss}
\frac{1}{\cU_0} \cdot Y^{o(1)} Q^2 L^3 U_0^5 D_{*} H^4 = Y^{o(1)} \frac{S_Q^6 U_0^5}{S_M^4} \cdot \frac{D_{*} H^4}{L} \ll Y^{o(1)} \frac{E^6 D_{*} H^4}{L}.
\end{equation}

\subsection{Reading the conditions in the new coordinates}
For the rest of $\cU$ we fix $d$ and two admissible choices $\pi$ and $\widetilde{\pi}$ such that no two of the four forms $L_{\pi, 1}, L_{\pi, 2}, L_{\widetilde{\pi}, 1}, L_{\widetilde{\pi}, 2}$ are proportional. Each prime is at most $2L$, $|r|, |r'| \ll L E^2$, $|d| \ll L E^2$, $g \leqslant H$ and $|j|, |k|, |j'|, |k'| \ll Y^{o(1)} L H E^2$. Since
$$
1 + \frac{2}{24} + 2 \left( 0.09 + 3 + 2 \left(1 + \frac{2}{24}\right) + 4 \left(1 + 0.09 + \frac{2}{24}\right) \right) < 22,
$$
there are at most $L^{22}$ such triples $(d, \pi, \widetilde{\pi})$. We then sum over the matrices $(X_0, B)$ with $\det(B, X_0) = - a d$. It is important that no conditions with large moduli remain on the columns.

The formulas \eqref{eq:recover} give $s u - t v = a$ for both choices, by the determinant. Requiring $(g s t, a) = 1$ then ensures $(s, t) = 1$. All the other conditions on $g, s, t$ are size restrictions or coprimality conditions with fixed integers, such as $p$, $p'$, $\ell$, $r$ and $r'$. The integrality of $s, t, u, v$, of $n = (s p - t \ell)/r$ and $n' = (s p' - t \ell)/r'$, of the arguments $m_2$ and $m'_2$, and the conditions \eqref{eq:lifts} for both copies, are congruence conditions on $(X_0, B)$. All of them, as well as the conditions $p, \ell \nmid n$, $p', \ell \nmid n'$ and \eqref{eq:regular} for both copies, are congruence conditions modulo divisors of
$$
a g \ell^2 d r r' p p',
$$
which has size $O_a(L^{7 + 0.09 + 6/24})$. In particular, $(n, g s t) = (n', g s t) = 1$ hold automatically, since $m n \equiv a \pmod{g s}$, $m_2 n \equiv a \pmod{g t}$ and $(a, g s t) = 1$. Conversely, these conditions, the size conditions (including $1 \leqslant u \leqslant t$) and the conditions on $\pi$ itself recover the terms of \eqref{eq:thirdsquare} exactly. The same holds for $\widetilde{\pi}$.

We also impose explicitly the redundant conditions $L M/3 \leqslant b, b' \leqslant 9 L M$ and $m, m' \sim M$. Thus all the conditions are given by a common modulus $m_{*} \leqslant L^{16}$ and by at most $100$ linear inequalities. After clearing denominators, their coefficients and the coefficients of the four forms have height at most $L^4$, by \eqref{eq:jk}, \eqref{eq:minor} and \eqref{eq:recover}; indeed the numerators of the recovery formulas at the common denominator $\ell d$ have entries $O(Y^{o(1)} L^2 H E^2)$, and the recovery of $n$ and $n'$ costs at most another factor $O(L)$.

We apply Proposition~\ref{prop:det} with $v = B$, $w = X_0$, $D = - a d$, $m = m_{*}$, $J = 100$ and
$$
H_1 = L^{16} = Y^{8 \cdot 10^{-6}}, \qquad V_1 = \frac{L M}{3}, \qquad W_1 = 3M, \qquad U = L^{24},
$$
and with the functions $\ov{F}, F, F, \ov{F}$, which all have the same Gowers norms. The product of the two $U^3$ norms is at most $Y^{-2c} = L^{-64}$, so that Proposition~\ref{prop:det} applies with $2c$ in place of $c$. Its hypotheses hold, since $|a d| \ll_a L E^2$, $V_1, W_1, p_0 \in [Y/H_1, Y H_1]$, $\|B\| \leqslant 13 L M \leqslant 100 V_1$ and $\|X_0\| \leqslant 3M$. For every divisor $h \mid |a d|$ we have $h \ll_a L E^2$, $p_0 \asymp M$ and
$$
\frac{h W_1}{V_1} \left( p_0 + \frac{V_1}{h} \right)^2 \ll M^2 \left( \frac{h}{L} + 1 + \frac{L}{h} \right) \ll M^2 L, \qquad \frac{h W_1}{V_1} \cdot \frac{(V_1/h)^2}{U} \ll \frac{M^2 L}{U}.
$$
Hence the contribution of these triples to $\cU$ is
$$
\ll L^{22} \left( Y^{2 - 2 \cdot 10^{-5}} + Y^{o(1)} M^2 L \left( L^{-24} + L^{16 + 24 - 64} \right) \right) \ll Y^2 L^{-1/2} \ll \cU_0 L^{-4},
$$
since $22 \lambda < 2 \cdot 10^{-5}$, $M^2 \ll Y^2 E^2$ and $S_Q \ll E$.

\subsection{Completion of the proof}
By \eqref{eq:thirdloss} and the preceding bound we have $\cU/\cU_0 \ll Y^{o(1)} E^6 D_{*} H^4/L$. By \eqref{eq:ampparams} we have
$$
\frac{E^2}{H} = L^{-1/150}, \qquad \frac{E^4 H^2}{D_{*}} = L^{-1/75}, \qquad \frac{E^6 D_{*} H^4}{L} = L^{-3/100}.
$$
Hence, by \eqref{eq:thirdsquare} and \eqref{eq:secondloss}, we have $\mathcal{V}/\mathcal{V}_0 \ll Y^{o(1)} L^{-1/75}$. By \eqref{eq:secondsquare},
$$
\frac{|\mathcal{W}|^2}{Y^4 L^4 S_M^4} \ll \frac{Q^2 L \mathcal{V}_0}{Y^4 L^4 S_M^4} \cdot \frac{\mathcal{V}}{\mathcal{V}_0} = \frac{\mathcal{V}}{\mathcal{V}_0} \ll Y^{o(1)} L^{-1/75}.
$$
By \eqref{eq:firstloss}, we obtain $|\cS|^2 \ll Y^{4 + o(1)} L^{-1/150}$, which gives \eqref{eq:amp}. Now the proof of Proposition~\ref{prop:amp} is completed.

\section{Returning to residue classes}\label{sec:central}
In this section we prove Theorem~\ref{thm:central}. For an integer $q \geqslant 1$ with $(q, a) = 1$ and for $Z' \geqslant 1$ we put
$$
D_q(l) := \mathbbm{1}_{l \equiv a (\operatorname{mod} q)}, \qquad P_{q, Z'}(l) := \frac{1}{\varphi(q)} \sum_{\substack{\chi (\operatorname{mod} q) \\ \operatorname{cond}(\chi) \leqslant Z'}} \ov{\chi}(a) \chi(l),
$$
so that $P_{q, 1}(l) = \mathbbm{1}_{(l, q) = 1}/\varphi(q)$.

\subsection{The large sieve for intermediate conductors}
\begin{lemma}\label{lem:ls}
Let $Y \geqslant 2$, $\Theta \geqslant 1$ and $1 \leqslant M_1, N_1, D \leqslant Y^2$. Let $f$ and $g$ be complex sequences supported on $[1, 4M_1]$ and $[1, 4N_1]$, with $\|f\|_2^2 \leqslant M_1 \Theta$ and $\|g\|_2^2 \leqslant N_1 \Theta$. Let $\mathcal{X}$ be a set of pairs $(q, \chi)$, where $q \leqslant Y^2$ and $\chi$ is a character modulo $q$ with $D < \operatorname{cond}(\chi) \leqslant 2D$. Then
\begin{equation}\label{eq:ls}
\sum_{(q, \chi) \in \mathcal{X}} \frac{1}{\varphi(q)} \left| \sum_{m} f(m) \chi(m) \right| \left| \sum_{n} g(n) \chi(n) \right| \ll \Theta \log Y \left( \frac{M_1 N_1}{D} + \sqrt{M_1 N_1} D + M_1 \sqrt{N_1} + N_1 \sqrt{M_1} \right).
\end{equation}
\end{lemma}
\begin{proof}
We may assume that $\mathcal{X}$ contains all such pairs. A character $\chi$ modulo $q$ of conductor $d$ is induced by a primitive character $\chi^{*}$ modulo $d$, and writing $q = d j$ we have $\chi(m) = \chi^{*}(m) \mathbbm{1}_{(m, j) = 1}$. Since $\varphi(d j) \geqslant \varphi(d) \varphi(j)$, Cauchy--Schwarz inequality and Lemma~\ref{lem:largesieve} show that the contribution of a fixed $j$ is
\begin{align}
\nonumber \leqslant&\ \frac{1}{D \varphi(j)} \sum_{d \leqslant 2D} \frac{d}{\varphi(d)} \sideset{}{^{*}}\sum_{\chi^{*} (\operatorname{mod} d)} \left| \sum_{(m, j) = 1} f(m) \chi^{*}(m) \right| \left| \sum_{(n, j) = 1} g(n) \chi^{*}(n) \right| \\
\nonumber \ll&\ \frac{1}{D \varphi(j)} \sqrt{(D^2 + M_1)(D^2 + N_1)} \|f\|_2 \|g\|_2.
\end{align}
Summing over $j \leqslant Y^2$ gives \eqref{eq:ls}.
\end{proof}

\subsection{Choice of the parameters}
Let $a$, $\delta_0$, $A$, $B_0$ and $B_2$ be as in Theorem~\ref{thm:central}, and let $U, V, N, Q$, $\alpha_u, \beta_v, \xi_n$ be as there. We let $c, \lambda, L, E$ be as in \eqref{eq:ampparams}. Since $\delta_0 < 1/96000000 = \lambda/48$, we have $Y^{2 \delta_0} \leqslant E$, and so \eqref{eq:centralrange} implies
$$
1 \leqslant \frac{M}{Y} \leqslant E, \qquad (\log Y)^{-B_0} \leqslant \frac{Q}{Y} \leqslant E.
$$
Thus the ratios satisfy \eqref{eq:amprange}, also with $2M$ in place of $M$. In this section, all sums over moduli run over $q \sim Q$ with $(q, a) = 1$, and we write
$$
\Delta_q(f; \Pi) := \sum_{m, n} f(m) \xi_n \Pi(m n)
$$
for a function $f$ supported on $(M, 4M]$ and an arithmetic function $\Pi$. Let $C := \alpha * \beta$, which is supported on $(M, 4M]$. We must show that
\begin{equation}\label{eq:centralgoal}
\sum_{q} \left| \Delta_q(C; D_q - P_{q, 1}) \right| \ll Y^2 (\log Y)^{-A}.
\end{equation}

\textit{Powerful moduli.} For $q \geqslant 1$ let $\mathfrak{f}(q)$ be the product of the prime powers $r^k \| q$ with $k \geqslant 2$. Every powerful integer can be written as $b^2 c^3$, whence $\sum_{\mathfrak{f} > Z',\ \mathfrak{f} \text{ powerful}} 1/\mathfrak{f} \ll Z'^{-1/2}$ by summing over $b$ first. Hence there are $\ll Q Y^{-1/20000}$ moduli $q \sim Q$ with $\mathfrak{f}(q) > Y^{1/10000}$. For each of them we have $|\Delta_q(C; D_q - P_{q, 1})| \ll Y^{2 + o(1)}/Q$, by counting the products $u v n \asymp Y^2$ in the progression and bounding the multiplicities by the divisor bound. Thus these moduli contribute $\ll Y^{2 - 1/20000 + o(1)}$, and from now on all sums over moduli are restricted to $\mathfrak{f}(q) \leqslant Y^{1/10000}$.

\textit{The decomposition.} We put
$$
R := M^{1/100}, \qquad T_0 := R^{3/2}, \qquad W := R^{1/10}.
$$
Let $p_0$ be a prime with $4000 M < p_0 < 8000 M$, and let $G$ be the model \eqref{eq:model} of $C$ with $X = M$, so that the parameters of Section~\ref{sec:model} are $R$ and $T = T_0$. This is possible since $\min(U, V) \geqslant M^{3/10}$. We restrict $G$ and $F := C - G$ to $(M, 4M]$. Then
\begin{equation}\label{eq:decomposition}
\Delta_q(C; D_q - P_{q, 1}) = \Delta_q(F; D_q - P_{q, W}) + \Delta_q(G; D_q - P_{q, R}) + \Delta_q(G; P_{q, R} - P_{q, W}) + \Delta_q(C; P_{q, W} - P_{q, 1}).
\end{equation}
We bound the contributions of the four terms in the next subsections.

\subsection{The uniform part}
Let $F_1 := F \mathbbm{1}_{(M, 2M]}$ and $F_2 := F \mathbbm{1}_{(2M, 4M]}$. By Proposition~\ref{prop:U3} with $X = M$, we have $\|F_i\|_{U^3(\F_{p_0})} \ll M^{-1.65 \cdot 10^{-5}} \log M$. We divide $F_i$ and $\xi$ by upper bounds $Y^{o(1)} \geqslant 1$ for their absolute values. The resulting $1$-bounded functions satisfy the hypotheses of Proposition~\ref{prop:amp}, with $M$ or $2M$ in place of $M$, since $M \geqslant Y$, $1.65 > 1.6$ and $4000 M < p_0 < 8000 M$. Hence
$$
\sum_{q} \left| \Delta_q(F; D_q) \right| \leqslant \sum_{i = 1}^{2} \sum_{q} \left| \sum_{m n \equiv a (\operatorname{mod} q)} F_i(m) \xi_n \right| \ll Y^{2 + o(1)} L^{-1/1000}.
$$

For the projection, let $\chi$ be a character modulo $q$ of conductor $d \leqslant W$, induced by $\chi^{*}$. Detecting $(m, q) = 1$ by M\"obius inversion and writing $\chi^{*}$ as a combination of at most $d$ indicator functions of residue classes, we see that $\chi(m)$ is a combination of $\tau(q) d$ indicator functions of single residue classes, with coefficients of modulus at most one. Each of them is a combination of additive characters with coefficients of total modulus one. By Proposition~\ref{prop:model}, applied with the interval $(M, 4M]$, we obtain
$$
\left| \sum_{m} F(m) \chi(m) \right| \leqslant Y^{o(1)} \tau(q) d M R^{-1/2}.
$$
There are at most $\tau(q) W$ characters in $P_{q, W}$, and $\sum_n |\xi_n| \leqslant Y^{o(1)} N$. Hence
$$
\sum_{q} \left| \Delta_q(F; P_{q, W}) \right| \leqslant Y^{o(1)} M N W^2 R^{-1/2} = Y^{2 + o(1)} R^{-3/10},
$$
which saves a power of $Y$.

\subsection{Intermediate and small conductors}
\textit{Intermediate conductors.} The function $\Delta_q(G; P_{q, R} - P_{q, W})$ involves the characters with $W < \operatorname{cond}(\chi) \leqslant R$. Taking absolute values for each character and applying Lemma~\ref{lem:ls} on $O(\log Y)$ dyadic ranges $W/2 \leqslant D \leqslant R$, with $f = G$, $g = \xi$ and $\Theta = Y^{o(1)}$, we see that
$$
\sum_q \left| \Delta_q(G; P_{q, R} - P_{q, W}) \right| \ll Y^{o(1)} \left( \frac{M N}{W} + \sqrt{M N} R + M \sqrt{N} + N \sqrt{M} \right) \ll \frac{Y^{2 + o(1)}}{\min(W, Y R^{-1}, Y^{0.4})},
$$
since $M \sqrt{N} = Y \sqrt{M} \leqslant Y^{3/2 + \delta_0}$ and $N \sqrt{M} \leqslant Y^{3/2}$. This saves a power of $Y$.

\textit{Small conductors.} Let $B_3 > 0$ be large in terms of $A$. For the characters in $P_{q, W} - P_{q, 1}$ with $(\log Y)^{B_3} < \operatorname{cond}(\chi) \leqslant W$, we argue in the same way with $f = C$ and $\Theta = (\log Y)^{O(1)}$, which is possible by the moments of the divisor function. On each dyadic range of conductors $D > (\log Y)^{B_3}/2$, the right-hand side of \eqref{eq:ls} is $\ll (\log Y)^{O(1)} (Y^2 (\log Y)^{-B_3} + Y W + Y^{3/2 + \delta_0})$, and so these characters contribute $\ll Y^2 (\log Y)^{-A}$.

For the non-principal characters with $\operatorname{cond}(\chi) = d \leqslant (\log Y)^{B_3}$, we write $q = d j$ and $\chi(l) = \chi^{*}(l) \mathbbm{1}_{(l, j) = 1}$ with $\chi^{*}$ primitive modulo $d$, $d > 1$. Then
$$
\sum_{(n, j) = 1} \xi_n \chi^{*}(n) = \sideset{}{^{*}}\sum_{e (\operatorname{mod} d)} \chi^{*}(e) \sum_{\substack{n \equiv e (\operatorname{mod} d) \\ (n, j) = 1}} \xi_n.
$$
By \eqref{eq:SW} with $k = d$, the inner sum is $\varphi(d)^{-1} \sum_{(n, d j) = 1} \xi_n + O_{A'}(N \tau(j)^{B_1} (\log N)^{-A'})$ for every $A' > 0$. The main term does not depend on $e$, so that it cancels against the non-principal character $\chi^{*}$. Hence each such character satisfies $|\sum_n \xi_n \chi(n)| \ll_{A'} d N \tau(j)^{B_1} (\log N)^{-A'}$. There are at most $d$ characters for given $d$ and $j$, $1/\varphi(d j) \leqslant 1/(\varphi(d) \varphi(j))$, and $\sum_m |C(m)| \ll M (\log Y)^{O(1)}$. Thus the total contribution of these characters is
$$
\ll Y^2 (\log Y)^{O(1) - A'} \sum_{d \leqslant (\log Y)^{B_3}} \frac{d^2}{\varphi(d)} \sum_{j \leqslant Y^{3}} \frac{\tau(j)^{B_1}}{\varphi(j)} \ll Y^2 (\log Y)^{-A},
$$
if $A'$ is large enough. Altogether, the last term in \eqref{eq:decomposition} contributes $\ll Y^2 (\log Y)^{-A}$.

\subsection{The rational phases}
It remains to bound the contribution of $\Delta_q(G; D_q - P_{q, R})$. By \eqref{eq:model}, for $m \in (M, 4M]$ we have
$$
G(m) = \sum_{k \leqslant R} \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} \sum_{y} \frac{C(y)}{y} e_k(-h y) \cdot e_k(h m) w_y(m), \qquad w_y(m) := \Psi\left(\frac{m}{M}\right) \mathcal{K}_{T_0}\left(\log \frac{m}{y}\right).
$$
The substitution $w = T_0 \log(m/y)$ shows that $w_y$ has supremum and total variation $O(T_0)$. There are at most $R^2$ pairs $(k, h)$, and $\sum_y |C(y)|/y \leqslant Y^{o(1)}$. By partial summation in $m$, with the partial sums taken over the intervals $(M, t]$, which are common to all the moduli, it suffices to show that for every $k \leqslant R$, every $h$ with $(h, k) = 1$ and every interval $\mathcal{J} \subseteq (M, 4M]$, we have
\begin{equation}\label{eq:singlephase}
\cS(k, h, \mathcal{J}) := \sum_{q} \left| \sum_{n} \xi_n \sum_{m \in \mathcal{J}} e_k(h m) \left( D_q(m n) - P_{q, R}(m n) \right) \right| \ll Y^{1.964},
\end{equation}
since $R^2 T_0 = M^{0.035} \leqslant Y^{0.0351}$.

Fix $n$ and $q$. We may assume that $(n, q) = 1$, since otherwise both terms vanish. We claim that the means in $m$, over a common period, of $e_k(h m) D_q(m n)$ and of $e_k(h m) P_{q, R}(m n)$ are both equal to
\begin{equation}\label{eq:zeromode}
\frac{1}{q} \mathbbm{1}_{k \mid q} e_k(h a \ov{n}),
\end{equation}
where $\ov{n}$ is the inverse of $n$ modulo $q$. If $k \nmid q$, the sum of $e_k(h m)$ over the lifts of a residue class modulo $q$ to a common period vanishes, so both means vanish. If $k \mid q$, the first mean is clearly given by \eqref{eq:zeromode}. For the second one, we expand $e_k(h m)$ on the reduced residues modulo $q$ into characters modulo $q$; only characters induced from characters modulo $k$ occur, all of conductor at most $R$, and so the orthogonality of characters shows that the second mean is also given by \eqref{eq:zeromode}. Moreover, detecting $(m, q) = 1$ by M\"obius inversion, we see that on the multiples of each divisor of $q$, the product of $e_k(h m)$ and a character of conductor at most $R$ has period at most $R^2$ in the new variable. Hence replacing $\sum_{m \in \mathcal{J}} e_k(h m) P_{q, R}(m n)$ by the number $|\mathcal{J}|$ of integers in $\mathcal{J}$ times \eqref{eq:zeromode} costs $O(R^3 \tau(q)^2/\varphi(q))$, which contributes $\ll Y^{o(1)} N R^3 \leqslant Y^{1.04}$ to \eqref{eq:singlephase} in total.

Now write $q = z q'$, where $z$ is the largest divisor of $q$ composed of primes dividing $k$, so that $(q', z k) = 1$. Since $z$ divides $\mathfrak{f}(q) \prod_{r \mid k} r$, we have $z \leqslant k Y^{1/10000}$. For every fixed $\epsilon > 0$ we have $\sum_{z \mid k^{\infty}} z^{-\epsilon} = \prod_{r \mid k} (1 - r^{-\epsilon})^{-1} \leqslant Y^{o(1)}$, and so for fixed $k$ there are $Y^{o(1)}$ possible values of $z$.

We detect the congruence $m \equiv a \ov{n} \pmod q$ by additive characters. For $i \pmod q$ we choose the lift of $i$ such that $l := k i - h q$ satisfies $-k q/2 < l \leqslant k q/2$. The term $l = 0$ occurs only if $k \mid q$, and it is exactly $|\mathcal{J}|$ times \eqref{eq:zeromode}. Hence the count minus $|\mathcal{J}|$ times \eqref{eq:zeromode} is
$$
\sum_{\substack{i (\operatorname{mod} q) \\ l \neq 0}} e_q(i a \ov{n}) \frac{1}{q} \sum_{m \in \mathcal{J}} e\left( -\frac{l m}{k q} \right),
$$
and the inner weight is $O(k/|l|)$. We remove the absolute values on $q$ by $1$-bounded coefficients. We fix $z$, $l$ and a reduced residue class of $n$ modulo $z$. By the Chinese remainder theorem, $e_q(i a \ov{n})$ is the product of a factor modulo $z$, which now depends only on $q$, and of the factor
$$
e_{q'}\left( a l \, \ov{z k n} \right),
$$
since $k i \equiv l \pmod{q'}$ and $q'$ is coprime to $z k$. The conditions on $i = (l + h q)/k$ also depend only on $q$. There is an additional sparsity condition: writing $g := (k, z)$, we must have
\begin{equation}\label{eq:sparse}
g \mid l, \qquad h z q' \equiv - l \pmod k.
\end{equation}
Since $(h, k) = 1$ and $(z/g, k/g) = 1$, this confines $q'$ to a single residue class modulo $k/g$. In particular, the numbers of available $n$ and $q'$ are $O(N/z)$ and $O(Q g/(z k))$ respectively.

We now apply Lemma~\ref{lem:BC} with $\vartheta = a l$, with the sequence $\nu_{a'}$ supported on $a' = 1$, with the first sequence supported on the multiples $z k n$ of $z k$, of length $O(z k N)$, and with the second sequence supported on $q' \asymp Q/z$, absorbing the weight $O(k/|l|)$ into its coefficients. The product of the two lengths is $\asymp k N Q$, which dominates $|a l|$. The product of the two $\ell^2$ norms is $\ll Y^{o(1)} (k/|l|) \sqrt{g/k} \sqrt{N Q}/z$. We have
$$
k \leqslant Y^{0.01001}, \qquad \max(z k N, Q/z) \ll Y^{1.0202}, \qquad k N Q \ll Y^{2.0101}, \qquad \sqrt{N Q} \leqslant Y^{1 + \delta_0},
$$
since $N \leqslant Y \leqslant M$. Hence the corresponding sum is
$$
\ll Y^{o(1)} \frac{k}{|l|} \sqrt{\frac{g}{k}} \frac{Y^{1 + \delta_0}}{z} \left( Y^{2.0101 \cdot 7/20 + 1.0202/4} + Y^{2.0101 \cdot 3/8 + 1.0202/8} \right) \ll \frac{k}{|l|} \sqrt{\frac{g}{k}} \frac{Y^{1.9587}}{z}.
$$
The at most $z$ classes of $n$ modulo $z$ cancel the denominator $z$. We sum over $0 < |l| \leqslant k Q$ with $g \mid l$, gaining the factor $1/g$ in the harmonic sum. Thus the cost for fixed $z$ is $\ll Y^{1.9587 + o(1)} \sqrt{k/g}$. Summing over the $Y^{o(1)}$ values of $z$ gives $O(Y^{1.964})$, since $1.9587 + 0.01001/2 < 1.964$. This proves \eqref{eq:singlephase}.

\subsection{Proof of Theorem~\ref{thm:central}}
By \eqref{eq:singlephase} and the reduction preceding it, we have
$$
\sum_q \left| \Delta_q(G; D_q - P_{q, R}) \right| \ll Y^{o(1)} R^2 T_0 Y^{1.964} \ll Y^{1.9992}.
$$
Inserting this bound and the bounds of the previous subsections into \eqref{eq:decomposition}, and adding the contribution of the powerful moduli, we obtain \eqref{eq:centralgoal}. Now the proof of Theorem~\ref{thm:central} is completed.

\section{Divisor functions in arithmetic progressions}\label{sec:divisor}
In this section we deduce Theorem~\ref{thm:main} from Theorem~\ref{thm:central}. Throughout this section, $a \neq 0$ and $k \geqslant 1$ are fixed integers. We put
\begin{equation}\label{eq:divparams}
\eta := 10^{-8}, \qquad \theta := 1.01 \cdot 10^{-8}, \qquad \delta := 1.02 \cdot 10^{-8}, \qquad \delta_0 := 1.03 \cdot 10^{-8}, \qquad \varepsilon := 10^{-13},
\end{equation}
so that $\eta < \theta < \delta < \delta_0 < 1/96000000$ and $\varepsilon < (\delta - \theta)/100$. More generally, for any fixed $0 < \eta < 1/96000000$ one may choose $\theta, \delta, \delta_0$ strictly between $\eta$ and $1/96000000$ in this order, and $0 < \varepsilon < (\delta - \theta)/100$; the inequalities below then hold with the same margins, except for the positive gaps between these parameters. We also put
$$
z_0 := x^{1/(\log\log x)^3}, \qquad Z_0 := \exp\left( (\log x)^{1/1000} \right).
$$
For $x < y \leqslant 2x$, an integer $q \geqslant 1$ with $(q, a) = 1$ and a function $f$ on the integers, we write
$$
\mathcal{D}_q(f) := \sum_{x < n \leqslant y} f(n) \left( \mathbbm{1}_{n \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(n, q) = 1}}{\varphi(q)} \right).
$$
The main step is the following estimate in dyadic ranges.
\begin{proposition}\label{prop:dyadic}
Let $B > 0$ and $A_1 > 0$ be fixed. For large $x$, for $x < y \leqslant 2x$ and for
$$
\frac{1}{2} x^{1/2} (\log x)^{-B} \leqslant Q \leqslant x^{1/2 + \theta},
$$
we have
$$
\sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \mathcal{D}_q(d_k) \right| \ll \frac{x}{(\log x)^{A_1}},
$$
where the implied constant depends only on $a$, $k$, $B$ and $A_1$.
\end{proposition}
We prove Proposition~\ref{prop:dyadic} in Sections~\ref{subsec:deletion}--\ref{subsec:dyadicproof}, and we deduce Theorem~\ref{thm:main} in Section~\ref{subsec:mainproof}. Until then, $x$, $y$ and $Q$ are as in Proposition~\ref{prop:dyadic}, and all sums over moduli run over $q \sim Q$ with $(q, a) = 1$.

\subsection{Deleting tuples}\label{subsec:deletion}
We write $d_k(n) = \sum_{n_1 \cdots n_k = n} 1$ as a sum over $k$-tuples $\mathbf{n} = (n_1, \ldots, n_k)$ of positive integers, and we write $\Pi(\mathbf{n}) := n_1 \cdots n_k$.
\begin{lemma}\label{lem:deletion}
Let $\mathcal{T}$ be a set of $k$-tuples of positive integers whose products lie in $(x, 2x]$. Then
$$
\sum_{q \leqslant x} \sum_{\mathbf{n} \in \mathcal{T}} \left| \mathbbm{1}_{\Pi(\mathbf{n}) \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(\Pi(\mathbf{n}), q) = 1}}{\varphi(q)} \right| \ll (x |\mathcal{T}|)^{1/2} (\log x)^{O_k(1)}.
$$
\end{lemma}
\begin{proof}
For $n \in (x, 2x]$ we have $n \neq a$, and the inner expression summed over $q \leqslant x$ is at most $\tau(|n - a|) + \sum_{q \leqslant x} 1/\varphi(q) \ll \tau(|n - a|) + \log x$. By Cauchy--Schwarz inequality over the tuples, the left-hand side is
$$
\ll |\mathcal{T}|^{1/2} \left( \sum_{x < n \leqslant 2x} d_k(n) \left( \tau(|n - a|) + \log x \right)^2 \right)^{1/2} \ll |\mathcal{T}|^{1/2} \left( x (\log x)^{O_k(1)} \right)^{1/2},
$$
by Lemma~\ref{lem:divisorAP} with $q = 1$ and $d_k(n) \leqslant \tau(n)^{k - 1}$.
\end{proof}
In the course of the proof we delete several sets of tuples, and we always estimate their total contribution by Lemma~\ref{lem:deletion}. By Lemma~\ref{lem:divisorAP} with $q = 1$, a short interval of length $\ell \geqslant x^{1/2}$ contained in $(x/2, 4x]$ contains $\ll \ell (\log x)^{O_k(1)}$ tuples, counted by the products.

\textit{Powerful moduli.} Let $\mathfrak{f}(q)$ be the powerful part of $q$, as in Section~\ref{sec:central}. As there, the moduli $q \sim Q$ with $\mathfrak{f}(q) > x^{1/1000}$ number $\ll Q x^{-1/2000}$, and each of them satisfies $|\mathcal{D}_q(d_k)| \ll x^{1 + o(1)}/Q$ by the divisor bound. Their contribution is negligible, and from now on all sums over moduli are restricted to $\mathfrak{f}(q) \leqslant x^{1/1000}$. The estimates of Lemmas~\ref{lem:LRB87}--\ref{lem:FR} and of Theorem~\ref{thm:central} remain valid for this restricted sum, since they are bounds for sums of absolute values.

\subsection{Boxes}\label{subsec:boxes}
Let $B_4 > 0$ be large in terms of $A_1$ and $k$, and put $\Delta := (\log x)^{-B_4}$. We partition $(1/2, 2x]$ into the intervals $((1 + \Delta)^{\nu}/2, (1 + \Delta)^{\nu + 1}/2]$ with $\nu \geqslant 0$, and we split the two of them which contain $Z_0$ and $x^{0.16}$ at these points. We obtain $\ll \Delta^{-1} \log x$ intervals $\mathcal{I}$, each of the form $(\lambda, \lambda']$ with $\lambda' \leqslant (1 + \Delta) \lambda$, and each of them is contained in one of $(1/2, Z_0]$, $(Z_0, x^{0.16}]$ and $(x^{0.16}, 2x]$. A box is a product $\mathfrak{B} = \mathcal{I}_1 \times \cdots \times \mathcal{I}_k$ of such intervals, $\mathcal{I}_i = (\lambda_i, \lambda'_i]$. We call $\mathfrak{B}$ \textit{kept} if
$$
\lambda_1 \cdots \lambda_k \geqslant x, \qquad \lambda'_1 \cdots \lambda'_k \leqslant y.
$$
All tuples in a kept box have their products in $(x, y]$. A tuple with product in $(x, y]$ which does not lie in a kept box has its product in $(x, (1 + \Delta)^k x]$ or in $((1 + \Delta)^{-k} y, y]$, and so there are $\ll \Delta x (\log x)^{O_k(1)}$ such tuples. For a set $\mathfrak{B}'$ of tuples we write
$$
\mathcal{D}_q(\mathfrak{B}') := \sum_{\mathbf{n} \in \mathfrak{B}'} \left( \mathbbm{1}_{\Pi(\mathbf{n}) \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(\Pi(\mathbf{n}), q) = 1}}{\varphi(q)} \right).
$$
There are $(\log x)^{O_k(B_4)}$ kept boxes. In the following subsections we shall see that each kept box $\mathfrak{B}$ is, apart from a set of deleted tuples, a union of $(\log x)^{O_k(B_4)}$ sets $\mathfrak{B}'$ which satisfy
\begin{equation}\label{eq:boxgoal}
\sum_q \left| \mathcal{D}_q(\mathfrak{B}') \right| \ll_{A'} \frac{x}{(\log x)^{A'}}
\end{equation}
for every fixed $A' > 0$, uniformly, and that the total number of deleted tuples, including the ones above, is $\ll \Delta x (\log x)^{O_k(1)}$. By Lemma~\ref{lem:deletion}, this proves Proposition~\ref{prop:dyadic} if $B_4$ is large enough.

For a kept box we call the index $i$ \textit{tiny} if $\mathcal{I}_i \subseteq (1/2, Z_0]$, \textit{medium} if $\mathcal{I}_i \subseteq (Z_0, x^{0.16}]$ and \textit{large} if $\mathcal{I}_i \subseteq (x^{0.16}, 2x]$. We write $\mathcal{S}_t$, $\mathcal{S}_m$ and $\mathcal{S}_l$ for the sets of these indices, and $j := |\mathcal{S}_l|$. We order the large indices so that $\lambda_{i_1} \geqslant \cdots \geqslant \lambda_{i_j}$, and we put $t_r := \log \lambda_{i_r}/\log x$ for $1 \leqslant r \leqslant j$. If $\mathcal{S}_m = \emptyset$, then the product of the tiny coordinates is at most $Z_0^k = x^{o(1)}$, so that
\begin{equation}\label{eq:sumt}
t_1 \geqslant \cdots \geqslant t_j \geqslant 0.16, \qquad 1 - o(1) \leqslant t_1 + \cdots + t_j \leqslant 1 + o(1).
\end{equation}
In particular $1 \leqslant j \leqslant 6$, since $7 \cdot 0.16 > 1$.

We need the following simple facts on the Siegel--Walfisz condition.
\begin{lemma}\label{lem:SWintervals}
For $N \geqslant 2$ and every interval $\mathcal{J} \subseteq (N, 2N]$, the sequence $\mathbbm{1}_{\mathcal{J}}(n)$ satisfies \eqref{eq:SW} with $B_1 = 1$, with implied constants independent of $N$ and $\mathcal{J}$. In particular, for $x^{1/10} \leqslant N \leqslant x$, a convolution of the indicator function of such an interval with a sequence $\lambda_l$ supported on $l \sim L$ with $|\lambda_l| \leqslant \tau(l)^{k}$, restricted to any interval $(N', 2N']$ with $N' \asymp L N$, satisfies \eqref{eq:SW} with $B_1 = k$.
\end{lemma}
\begin{proof}
Let $\mathcal{I} \subseteq (N, 2N]$ be an interval, $j, k' \geqslant 1$ and $(b, k') = 1$, and let $|\mathcal{I} \cap \mathcal{J}|$ denote the length of the interval $\mathcal{I} \cap \mathcal{J}$. Detecting $(n, j) = 1$ and $(n, j k') = 1$ by M\"obius inversion, we see that both sums in \eqref{eq:SW} are equal to
$$
\frac{|\mathcal{I} \cap \mathcal{J}|}{k'} \prod_{\substack{p \mid j \\ p \nmid k'}} \left( 1 - \frac{1}{p} \right) + O\left( \tau(j) + \frac{\tau(j k')}{\varphi(k')} \right),
$$
and the error term is $O(\tau(j))$. This proves the first claim. The second claim follows from the first one and Lemma~\ref{lem:rough}, since \eqref{eq:SW} with $B_1 = 1$ implies \eqref{eq:SW} with $B_1 = k$.
\end{proof}

\subsection{A factor of intermediate size}\label{subsec:medium}
\begin{lemma}\label{lem:medium}
Let $\mathfrak{B}$ be a kept box with $\mathcal{S}_m \neq \emptyset$. Then \eqref{eq:boxgoal} holds for $\mathfrak{B}' = \mathfrak{B}$.
\end{lemma}
\begin{proof}
Let $i_0 \in \mathcal{S}_m$, and put $\beta_n := \mathbbm{1}_{\mathcal{I}_{i_0}}(n)$, which is supported on $n \sim N := \lambda_{i_0}$ and satisfies \eqref{eq:SW} by Lemma~\ref{lem:SWintervals}. Let $\alpha_m$ be the number of tuples $(n_i)_{i \neq i_0}$ with $n_i \in \mathcal{I}_i$ and $\prod_{i \neq i_0} n_i = m$. Then $|\alpha_m| \leqslant d_{k - 1}(m) \leqslant \tau(m)^{k - 2}$, and $\alpha_m$ is supported on $m \sim M := \prod_{i \neq i_0} \lambda_i$. Since $\mathfrak{B}$ is kept, the products $m n$ lie in $(x, y] \subseteq (x, 2x]$, and $M N/2 \leqslant x \leqslant 4 M N$. Hence $\mathcal{D}_q(\mathfrak{B})$ is the inner sum in Lemma~\ref{lem:FR} with $x' = x$. We apply Lemma~\ref{lem:FR} with $\varepsilon = 10^{-4}$. Its hypotheses hold, since
$$
\exp\left( (\log x)^{10^{-4}} \right) \leqslant Z_0 \leqslant N \leqslant x^{0.16} \leqslant x^{101/630 - 10^{-4}}, \qquad 2Q \leqslant 2 x^{1/2 + \theta} \leqslant x^{53/105 - 10^{-4}},
$$
and this proves \eqref{eq:boxgoal}.
\end{proof}

\subsection{At most three large factors}\label{subsec:three}
For $j \leqslant 3$ we use exponential sums. We use the correlation method for hyper-Kloosterman sums of [\cite{MaynardLargeModuliI}, Section 20], as in \cite{PoulyBV1} and \cite{WilliamZhou}.
\begin{lemma}\label{lem:intervals}
Let $q \geqslant x^{1/2 - 1/1000}$ with $\mathfrak{f}(q) \leqslant x^{1/1000}$, let $(b, q) = 1$, and let $\mathcal{I}_1, \ldots, \mathcal{I}_j$ be intervals, $1 \leqslant j \leqslant 3$, whose lengths $T_1, \ldots, T_j$ satisfy $T_1 \cdots T_j \leqslant 16 x$. Put
$$
\mathcal{E}_q(b) := \sum_{n_1 \in \mathcal{I}_1} \cdots \sum_{n_j \in \mathcal{I}_j} \left( \mathbbm{1}_{n_1 \cdots n_j \equiv b (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(n_1 \cdots n_j, q) = 1}}{\varphi(q)} \right).
$$
Then $\mathcal{E}_q(b) \ll 1 + \tau(q)/\varphi(q)$ for $j = 1$ and $\mathcal{E}_q(b) \ll q^{1/2 + o(1)}$ for $j = 2$. If $j = 3$ and $T_i \leqslant x^{0.41}$ for $i = 1, 2, 3$, then $\mathcal{E}_q(b) \ll q x^{-0.008}$.
\end{lemma}
\begin{proof}
For one interval, counting the integers in a residue class and detecting $(n, q) = 1$ by M\"obius inversion, we see that both terms are $T_1/q + O(1)$ and $T_1/q + O(\tau(q)/\varphi(q))$.

For $h \pmod q$ let $G_i(h) := \sum_{n \in \mathcal{I}_i} e_q(-h n)$, so that $|G_i(h)| \ll \min(T_i, q/|h|)$ for the centred representative $h$. For two intervals, Fourier inversion gives
$$
\mathcal{E}_q(b) = \frac{1}{q^2} \sum_{h, h' (\operatorname{mod} q)} G_1(h) G_2(h') \left( \sideset{}{^{*}}\sum_{x' (\operatorname{mod} q)} e_q(h x' + h' b \ov{x'}) - \frac{\mathfrak{c}_q(h) \mathfrak{c}_q(h')}{\varphi(q)} \right).
$$
The terms with $h = 0$ or $h' = 0$ cancel. By Lemma~\ref{lem:kloosterman} and $|\mathfrak{c}_q(h)| \leqslant (h, q)$, the remaining terms are bounded in total by a constant times
$$
\sum_{1 \leqslant |h|, |h'| \leqslant q/2} \frac{\tau(q) \sqrt{q} (h, h', q)^{1/2} + (h, q)(h', q)/\varphi(q)}{|h h'|} \ll q^{1/2 + o(1)}.
$$

Now let $j = 3$. Write $q = \mathfrak{f} r$ with $\mathfrak{f} := \mathfrak{f}(q)$, so that $r$ is square-free and $(r, \mathfrak{f}) = 1$. We may assume that $T_1 \leqslant T_2 \leqslant T_3$, so that $T_3 \leqslant x^{0.41}$ and $T_1 T_2 \leqslant (16 x)^{2/3}$. Put
$$
F_q(\mathbf{h}; b) := \sum_{\substack{b_1, b_2, b_3 (\operatorname{mod} q) \\ b_1 b_2 b_3 \equiv b (\operatorname{mod} q)}} e_q(\mathbf{h} \cdot \mathbf{b}),
$$
so that $\operatorname{Kl}_3(t; m) = m^{-1} F_m((1, 1, 1); t)$. Fourier inversion gives
\begin{equation}\label{eq:kl3}
\mathcal{E}_q(b) = \frac{1}{q^3} \sum_{\mathbf{h} (\operatorname{mod} q)} \prod_{i = 1}^{3} G_i(h_i) \left( F_q(\mathbf{h}; b) - \frac{\prod_i \mathfrak{c}_q(h_i)}{\varphi(q)} \right).
\end{equation}
The bracket vanishes if some $h_i = 0$. Otherwise, using $|\mathfrak{c}_q(h)| \leqslant (h, q)$, we see that the Ramanujan term costs $\ll q^{-1 + o(1)}$. We fix signs and dyadic ranges $|h_i| \sim H_i$, allowing $H_i = 1/2$, and we put $B_i := \min(T_i, q/H_i)$ and $\zeta_i := H_i B_i/q$. Then $|G_i(h_i)| \ll B_i$ and $\zeta_i \leqslant 1$.

For each prime factor of $r$ we prescribe which $h_i$ vanish modulo that prime; there are $x^{o(1)}$ such patterns. Let $D$ be the product of the primes with at least one vanishing index, let $d'_i$ be the product of the primes at which $h_i$ vanishes, and let $g$ be the product of the primes at which all three indices vanish. At a prime $\varpi \mid D$, the local factor for one, two or three vanishing indices is $1$, $-(\varpi - 1)$ or $(\varpi - 1)^2$ respectively, by summing over the remaining units. At $m := r/D$, the factor is $m \operatorname{Kl}_3(b \ov{(\mathfrak{f} D)^3} h_1 h_2 h_3; m)$, by the Chinese remainder theorem. By Lemma~\ref{lem:Kl3} (i) and $|F_{\mathfrak{f}}| \leqslant \mathfrak{f}^2$, we have
$$
|F_q(\mathbf{h}; b)| \leqslant x^{o(1)} q \mathfrak{f} g.
$$
Counting multiples of $d'_i$ and using $g/\prod_i d'_i \leqslant 1/D$, we see that this gives a contribution $\leqslant x^{o(1)} q \mathfrak{f} D^{-1} \prod_i \zeta_i$ to \eqref{eq:kl3}, which is $\leqslant q x^{-0.009 + o(1)}$ if $D > x^{0.01}$.

Otherwise $m \geqslant x^{0.488}$ for large $x$. We fix $h_3$ modulo $\mathfrak{f}$, so that the remaining factor at $\mathfrak{f}$ depends only on $h_1$ and $h_2$. We put $J := H_1 H_2$ and $Z_1 := H_3$, and we group the terms according to $l := |h_1 h_2|$ and $k' := |h_3|$, absorbing the divisibility conditions, the normalized local factors and $G_i/B_i$ into the coefficients. We need the bound
\begin{equation}\label{eq:corr}
\sum_{\substack{J < l \leqslant 4J,\ k' \sim Z_1 \\ (l k', m) = 1}} \mathsf{A}_l \mathsf{C}_{k'} \operatorname{Kl}_3(t l k'; m) \leqslant x^{o(1)} J Z_1 \left( Z_1^{-1/2} + \frac{m^{1/4}}{\sqrt{J}} + m^{-1/4} \right),
\end{equation}
where $|\mathsf{A}_l| \ll \tau(l)$, $|\mathsf{C}_{k'}| \ll 1$ and $(t, m) = 1$. For $J < 2$ this follows from Lemma~\ref{lem:Kl3} (i). Otherwise we apply Cauchy--Schwarz inequality in $l$, keeping $(l, m) = 1$ in the second factor, we majorize the interval of $l$ by a non-negative smooth cutoff of scale $J$, and we expand the square. By Lemma~\ref{lem:Kl3} (i) for the diagonal terms and Lemma~\ref{lem:Kl3} (ii) for the others, the square of the left-hand side of \eqref{eq:corr} is
$$
\leqslant x^{o(1)} J \left( J Z_1 + \left(1 + \frac{J}{m}\right) \sqrt{m} \sum_{\substack{k'_1, k'_2 \sim Z_1 \\ k'_1 \neq k'_2}} (k'_1 - k'_2, m)^{1/2} \right).
$$
Counting the non-zero differences divisible by each divisor of $m$, we bound the last sum by $x^{o(1)} Z_1^2$. This proves \eqref{eq:corr}.

We return to \eqref{eq:kl3} and sum over the at most $\mathfrak{f}$ classes of $h_3$ modulo $\mathfrak{f}$. Since $\zeta_i/\sqrt{H_i} \leqslant \sqrt{T_i/q}$ and $m \leqslant q$, the bound \eqref{eq:corr} gives the contribution
$$
\leqslant x^{o(1)} q \mathfrak{f}^2 g \left( \sqrt{\frac{T_3}{q}} + \frac{\sqrt{T_1 T_2}}{q^{3/4}} + m^{-1/4} \right) \ll q x^{-0.028},
$$
using $\mathfrak{f}^2 g \leqslant x^{0.012}$ and $q \geqslant x^{1/2 - 1/1000}$. Summing over the $x^{o(1)}$ patterns, signs and dyadic ranges, we obtain $\mathcal{E}_q(b) \ll q x^{-0.008}$.
\end{proof}

\begin{corollary}\label{cor:intervals}
Let $\mathfrak{B}$ be a kept box with $\mathcal{S}_m = \emptyset$, and suppose that $j \leqslant 2$, or that $j = 3$ and $t_1 \leqslant 0.41$. Then $\sum_q |\mathcal{D}_q(\mathfrak{B})| \ll x^{1 - 0.007}$.
\end{corollary}
\begin{proof}
We fix the tiny coordinates, which can be done in at most $Z_0^k = x^{o(1)}$ ways, and let $t$ be their product. If $(t, q) > 1$, both terms vanish. Otherwise, the sum over the large coordinates is $\mathcal{E}_q(a \ov{t})$ for the intervals $\mathcal{I}_i$ with $i \in \mathcal{S}_l$, whose lengths are at most $\lambda_i$. By Lemma~\ref{lem:intervals}, we obtain
$$
\sum_q |\mathcal{D}_q(\mathfrak{B})| \ll x^{o(1)} \left( Q + Q^{3/2} + Q^2 x^{-0.008} \right) \ll x^{1 - 0.007},
$$
since $Q \leqslant x^{1/2 + \theta}$.
\end{proof}

\subsection{Estimates away from the centre}\label{subsec:away}
\textit{Smooth and rough parts.} Let $\mathfrak{B}$ be a kept box with $\mathcal{S}_m = \emptyset$, and let $\mathcal{K}, \mathcal{L} \subseteq \mathcal{S}_l$ be disjoint non-empty sets with $\mathcal{K} \cup \mathcal{L} \neq \mathcal{S}_l$. We put
$$
k_{*} := \sum_{i \in \mathcal{K}} \frac{\log \lambda_i}{\log x}, \qquad l_{*} := \sum_{i \in \mathcal{L}} \frac{\log \lambda_i}{\log x}, \qquad s' := k_{*} + l_{*}, \qquad \vartheta := \frac{\log Q}{\log x}.
$$
For $i \in \mathcal{K} \cup \mathcal{L}$ we write $n_i = d_i \ell_i$ with $d_i := \sm(n_i; z_0)$, so that $P^{-}(\ell_i) \geqslant z_0$. We delete the tuples in $\mathfrak{B}$ with $d_i > x^{\varepsilon}$ for some $i \in \mathcal{K} \cup \mathcal{L}$. For such a tuple we have $\sm(\Pi(\mathbf{n}); z_0) > x^{\varepsilon}$, and so, by Cauchy--Schwarz inequality and Lemma~\ref{lem:smooth}, the deleted tuples in all boxes number
$$
\ll \left( \# \left\{ n \leqslant 2x : \sm(n; z_0) > x^{\varepsilon} \right\} \right)^{1/2} \left( \sum_{n \leqslant 2x} d_k(n)^2 \right)^{1/2} \ll_{C} \frac{x}{(\log x)^{C}}
$$
for every fixed $C > 0$. Next we partition the ranges of $d_i$ and $\ell_i$ into intervals $\mathcal{J}_i$ and $\mathcal{J}'_i$ of the form $(\mu, \mu']$ with $\mu' \leqslant (1 + \Delta^2) \mu$. We keep the pairs with $\mathcal{J}_i \mathcal{J}'_i \subseteq \mathcal{I}_i$, where $\mathcal{J}_i \mathcal{J}'_i$ denotes the interval spanned by the products of their elements, and we delete the tuples in the pairs for which $\mathcal{J}_i \mathcal{J}'_i$ meets both $\mathcal{I}_i$ and its complement. A deleted tuple of this kind has a large coordinate $n_i$ within a factor $(1 + \Delta^2)^2$ of an endpoint of the partition of Section~\ref{subsec:boxes}. In each dyadic interval $(E', 2E']$ with $E' \geqslant x^{0.16}/2$ there are $O(\Delta^{-1})$ such endpoints, and so the set of such values of $n_i$ has $\ll \Delta E'$ elements in $(E', 2E']$. Summing over the other coordinates, we see that the deleted tuples of this kind number $\ll \Delta x (\log x)^{O_k(1)}$ in total. The kept pairs define sets $\mathfrak{B}'$ of tuples, which we call sub-boxes. There are $(\log x)^{O_k(B_4)}$ sub-boxes in each box.

For a sub-box $\mathfrak{B}'$ we put
$$
\eta_{k'} := \# \left\{ (\ell_i)_{i \in \mathcal{K}} : \ell_i \in \mathcal{J}'_i, \ P^{-}(\ell_i) \geqslant z_0, \ \prod_{i \in \mathcal{K}} \ell_i = k' \right\},
$$
and we define $\lambda_{l'}$ in the same way with $\mathcal{L}$ in place of $\mathcal{K}$. Let $\alpha_{m'}$ be the number of tuples consisting of the coordinates $n_i \in \mathcal{I}_i$ with $i \notin \mathcal{K} \cup \mathcal{L}$ and of the $z_0$-smooth $d_i \in \mathcal{J}_i$ with $i \in \mathcal{K} \cup \mathcal{L}$, with product $m'$. Then
$$
\mathcal{D}_q(\mathfrak{B}') = \sum_{k', l', m'} \eta_{k'} \lambda_{l'} \alpha_{m'} \left( \mathbbm{1}_{k' l' m' \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(k' l' m', q) = 1}}{\varphi(q)} \right),
$$
the three sequences are bounded by $\tau(\cdot)^{k}$, and they are supported on $k' \sim K$, $l' \sim L$ and $m' \sim M$, where $K$, $L$ and $M$ are the products of the left endpoints of the corresponding intervals. We have $K L M \asymp x$, $\min(K, L, M) \geqslant x^{0.15}$, and
\begin{equation}\label{eq:roughscales}
k_{*} - 6 \varepsilon - o(1) \leqslant \frac{\log K}{\log x} \leqslant k_{*} + o(1), \qquad l_{*} - 6 \varepsilon - o(1) \leqslant \frac{\log L}{\log x} \leqslant l_{*} + o(1).
\end{equation}
By Lemma~\ref{lem:rough}, $\eta$ and $\lambda$ satisfy \eqref{eq:SW} with $B_1 = k$, and they are supported on integers whose prime factors are all at least $z_0$.

\begin{lemma}\label{lem:tests}
In the situation above, suppose that $s' > 1/2 + \delta$ and that one of the following conditions holds.

$\operatorname{(i)}$. $s' \leqslant 0.565$.

$\operatorname{(ii)}$. $\mathcal{L}$ consists of a single index, and
$$
3 k_{*} - l_{*} + \vartheta < 0.99, \qquad k_{*} - l_{*} + 2 \vartheta < 0.99.
$$

$\operatorname{(iii)}$. We have
$$
k_{*} + \vartheta < 0.97, \qquad s' + \frac{\vartheta}{7} < 0.68, \qquad s' + 3 l_{*} + \vartheta < 1.77.
$$
Then \eqref{eq:boxgoal} holds for every sub-box $\mathfrak{B}'$.
\end{lemma}
\begin{proof}
By \eqref{eq:roughscales} and $\varepsilon < (\delta - \theta)/100$, we have $Q x^{\varepsilon} < K L$ in all three cases, since $s' > 1/2 + \delta$ and $Q \leqslant x^{1/2 + \theta}$. All the other inequalities below hold with margins much larger than $10 \varepsilon$, so that the losses $O(\varepsilon) + o(1)$ in the exponents are harmless.

(i). Since both $\eta$ and $\lambda$ satisfy \eqref{eq:SW}, we may exchange $\mathcal{K}$ and $\mathcal{L}$, and so we may assume that $L \leqslant K$. Each block contains a large index, so that $\log L/\log x \geqslant 0.16 - 7 \varepsilon - o(1) > s'/4$. Hence $K \leqslant (K L)^{3/4}$. Moreover $s' \leqslant 0.565 < 4/7 - \varepsilon$ and $x^{1/2 - \varepsilon/2} < Q < x^{127/224 - 10 \varepsilon}$. Lemma~\ref{lem:LRB87} gives \eqref{eq:boxgoal}.

(ii). Here $\lambda_{l'}$ is the indicator function of the integers $l' \in \mathcal{J}'_{i}$ with $P^{-}(l') \geqslant z_0$, where $\mathcal{L} = \{i\}$. The conditions in (ii) and \eqref{eq:roughscales} give $K^3 Q < L x^{1 - \varepsilon}$ and $K Q^2 < L x^{1 - \varepsilon}$, and Lemma~\ref{lem:Maynard85} gives \eqref{eq:boxgoal}.

(iii). The conditions in (iii) give $Q K < x^{1 - 2\varepsilon}$, $K L Q^{1/7} < x^{153/224 - 10 \varepsilon}$ and $K L^4 Q < x^{57/32 - 10 \varepsilon}$, since $0.68 < 153/224 - 10 \varepsilon$ and $1.77 < 57/32 - 10 \varepsilon$. Also $Q < x^{7/10 - \varepsilon}$ and $Q \geqslant x^{1/2} (\log x)^{-B - 1}$. Lemma~\ref{lem:Maynard83}, applied with a saving exponent larger than $B + 1$, gives \eqref{eq:boxgoal}.
\end{proof}

\begin{lemma}\label{lem:noncentral}
Let $\mathfrak{B}$ be a kept box with $\mathcal{S}_m = \emptyset$ which is not covered by Corollary~\ref{cor:intervals}, so that $3 \leqslant j \leqslant 6$. We define two disjoint sets of large indices, called the sides of $\mathfrak{B}$, as follows: $\{i_1, i_4\}$ and $\{i_2, i_3\}$ if $j = 4$; $\{i_1, i_2\}$ and $\{i_3, i_4, i_5\}$ if $j = 5$; and $\{i_1, i_2, i_3\}$ and $\{i_4, i_5, i_6\}$ if $j = 6$. If $j = 3$, or if the sum of the numbers $t_r$ over one of the sides exceeds $1/2 + \delta$, then Lemma~\ref{lem:tests} applies to $\mathfrak{B}$ with a suitable choice of $\mathcal{K}$ and $\mathcal{L}$.
\end{lemma}
\begin{proof}
We use \eqref{eq:sumt} throughout, and we write $\Sigma := t_1 + \cdots + t_j$ and $\vartheta \leqslant 1/2 + \theta$.

\textit{Three large factors with $t_1 > 0.41$.} We take $\mathcal{K} = \{i_3\}$ and $\mathcal{L} = \{i_1\}$. Then $t_3 \leqslant (\Sigma - t_1)/2 \leqslant 0.295 + o(1)$, and $s' = t_1 + t_3 \geqslant (\Sigma + t_3)/2 \geqslant 0.58 - o(1)$, since $t_2 \leqslant t_1$. Moreover
$$
3 t_3 - t_1 \leqslant \frac{3}{2} \Sigma - \frac{5}{2} t_1 < 0.475 + o(1), \qquad t_3 - t_1 \leqslant \frac{\Sigma}{2} - \frac{3}{2} t_1 < - 0.115 + o(1),
$$
so that (ii) applies.

\textit{Four large factors.} Let $A' := t_1 + t_4$ and $B' := t_2 + t_3$ be the sums over the two sides. Since $B' \leqslant 2(\Sigma - t_4)/3 \leqslant 0.56 + o(1)$, a sum larger than $0.565$ must be $A'$. In this case we take $\mathcal{K} = \{i_4\}$ and $\mathcal{L} = \{i_1\}$. Then $t_4 \leqslant t_3 \leqslant (\Sigma - 0.565)/2 \leqslant 0.218$, so that $t_1 \geqslant 0.565 - t_4 \geqslant 0.347$, $3 t_4 - t_1 = 4 t_4 - A' < 0.31$ and $t_4 - t_1 < - 0.12$. Hence (ii) applies. If $1/2 + \delta < A' \leqslant 0.565$, we take $\mathcal{K} = \{i_1\}$ and $\mathcal{L} = \{i_4\}$ and use (i). If $B' > 1/2 + \delta$, we take $\mathcal{K} = \{i_2\}$ and $\mathcal{L} = \{i_3\}$ and use (i).

\textit{Five large factors.} Let $A' := t_1 + t_2$ and $B' := t_3 + t_4 + t_5$. Then $A' \leqslant \Sigma - 0.48 \leqslant 0.52 + o(1)$, so that we may use (i) with $\mathcal{K} = \{i_1\}$ and $\mathcal{L} = \{i_2\}$ if $A' > 1/2 + \delta$. If $B' > 1/2 + \delta$, we take $\mathcal{K} = \{i_3, i_4\}$ and $\mathcal{L} = \{i_5\}$. Since $A' \geqslant 2B'/3$, we have $s' = B' \leqslant 0.6 + o(1)$, $l_{*} = t_5 \leqslant 0.2 + o(1)$ and $k_{*} = B' - t_5 \leqslant 0.44 + o(1)$, so that
$$
k_{*} + \vartheta \leqslant 0.94 + o(1), \qquad s' + \frac{\vartheta}{7} \leqslant 0.672 + o(1), \qquad s' + 3 l_{*} + \vartheta \leqslant 1.7 + o(1),
$$
and (iii) applies.

\textit{Six large factors.} Let $A' := t_1 + t_2 + t_3$ and $B' := t_4 + t_5 + t_6$. Then $A' \leqslant \Sigma - 0.48 \leqslant 0.52 + o(1)$ and $B' \leqslant \Sigma/2 < 1/2 + \delta$. If $A' > 1/2 + \delta$, we take $\mathcal{K} = \{i_1, i_2\}$ and $\mathcal{L} = \{i_3\}$ and use (i).

In all cases $\mathcal{K} \cup \mathcal{L} \neq \mathcal{S}_l$, and each of $\mathcal{K}$, $\mathcal{L}$ contains a large index.
\end{proof}

\subsection{The central boxes}\label{subsec:centralboxes}
\begin{lemma}\label{lem:centralbox}
Let $\mathfrak{B}$ be a kept box with $\mathcal{S}_m = \emptyset$ and $4 \leqslant j \leqslant 6$, such that the sums of the numbers $t_r$ over both sides of $\mathfrak{B}$ are at most $1/2 + \delta$. Then \eqref{eq:boxgoal} holds for $\mathfrak{B}' = \mathfrak{B}$.
\end{lemma}
\begin{proof}
Let $\mathcal{A}_1$ be one side of $\mathfrak{B}$, and let $\mathcal{A}_2$ be the union of the other side and $\mathcal{S}_t$. Each of $\mathcal{A}_1$ and $\mathcal{A}_2$ contains at least two large indices. Let $\mathcal{C}$ be the one of $\mathcal{A}_1$, $\mathcal{A}_2$ for which the product of the left endpoints $\lambda_i$ is larger, and let $\mathcal{C}'$ be the other one. We choose a large index $i_0 \in \mathcal{C}$, and we put
$$
\alpha_u := \mathbbm{1}_{\mathcal{I}_{i_0}}(u), \quad \beta_v := \# \left\{ (n_i)_{i \in \mathcal{C} \setminus \{i_0\}} : n_i \in \mathcal{I}_i, \ \prod n_i = v \right\}, \quad \xi_n := \# \left\{ (n_i)_{i \in \mathcal{C}'} : n_i \in \mathcal{I}_i, \ \prod n_i = n \right\}.
$$
These sequences are supported on $u \sim U$, $v \sim V$ and $n \sim N$, where $U := \lambda_{i_0}$, $V$ and $N$ are the products of the left endpoints over $\mathcal{C} \setminus \{i_0\}$ and $\mathcal{C}'$. They are bounded by $\tau(\cdot)^{k}$, and $\xi_n$ satisfies \eqref{eq:SW} with $B_1 = k$ by Lemma~\ref{lem:SWintervals}, applied to a large index in $\mathcal{C}'$. Moreover $\mathcal{D}_q(\mathfrak{B})$ is the inner sum in \eqref{eq:central}. Put $M := U V$ and $Y := \sqrt{M N}$. Since $\mathfrak{B}$ is kept, we have $x/2 \leqslant M N \leqslant 2x$, and by the choice of $\mathcal{C}$ we have $M \geqslant N$. Since both sides have sums at most $1/2 + \delta$ and the tiny coordinates contribute $x^{o(1)}$, we have $M \leqslant x^{1/2 + \delta + o(1)}$ and $N \geqslant x^{1/2 - \delta - o(1)}$, so that
$$
Y \leqslant M \leqslant Y^{1 + 2\delta + o(1)} \leqslant Y^{1 + 2 \delta_0}, \qquad \min(U, V) \geqslant 2^{-k} x^{0.16} \geqslant M^{3/10},
$$
since $\lambda_i \geqslant 1/2$ for all $i$, each of $\mathcal{C} \setminus \{i_0\}$ and $\{i_0\}$ contains a large index, and $0.3 (1/2 + \delta) < 0.16$. Also
$$
Y (\log Y)^{-B - 1} \leqslant \frac{1}{2} x^{1/2} (\log x)^{-B} \leqslant Q \leqslant x^{1/2 + \theta} \leqslant Y^{1 + 2 \delta_0}.
$$
Theorem~\ref{thm:central}, applied with $B_0 = B + 1$, $B_2 = k$ and with $A'$ in place of $A$, gives \eqref{eq:boxgoal}. The implied constants are uniform in $\mathfrak{B}$, since the constants in \eqref{eq:SW} given by Lemma~\ref{lem:SWintervals} do not depend on the box.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:dyadic}}\label{subsec:dyadicproof}
Let $\mathfrak{B}$ be a kept box. If $\mathcal{S}_m \neq \emptyset$, we use Lemma~\ref{lem:medium}. Otherwise $1 \leqslant j \leqslant 6$. If $j \leqslant 2$, or if $j = 3$ and $t_1 \leqslant 0.41$, we use Corollary~\ref{cor:intervals}. If $j = 3$ and $t_1 > 0.41$, or if $4 \leqslant j \leqslant 6$ and the sum over one of the sides exceeds $1/2 + \delta$, we split $\mathfrak{B}$ into sub-boxes as in Section~\ref{subsec:away}, with the sets $\mathcal{K}$ and $\mathcal{L}$ given by Lemma~\ref{lem:noncentral}, and we use Lemma~\ref{lem:tests}. In the remaining case we use Lemma~\ref{lem:centralbox}. Thus every kept box is, apart from deleted tuples, a union of $(\log x)^{O_k(B_4)}$ sets $\mathfrak{B}'$ satisfying \eqref{eq:boxgoal}, and the deleted tuples number $\ll \Delta x (\log x)^{O_k(1)}$ in total. Taking $A' := A_1 + O_k(B_4)$ in \eqref{eq:boxgoal} and $B_4$ large enough in terms of $A_1$ and $k$, we obtain Proposition~\ref{prop:dyadic} from Lemma~\ref{lem:deletion}.

\subsection{Proof of Theorem~\ref{thm:main}}\label{subsec:mainproof}
Let $A > 0$, and let $X$ be large. We prove the estimate of Theorem~\ref{thm:main} with $X$ in place of $x$. By \eqref{eq:BVdk}, there is $B = B(A, k) > 0$ such that the moduli $q \leqslant X^{1/2} (\log X)^{-B}$ contribute $\ll X (\log X)^{-A}$. Let $C_1, C_2 > 0$ be large in terms of $A$ and $k$, and put $y_0 := X (\log X)^{-A - C_1}$. From now on, $q$ runs over the integers with $X^{1/2} (\log X)^{-B} < q \leqslant X^{1/2 + \eta}$ and $(q, a) = 1$.

\textit{Small values of $y$.} For $y \leqslant y_0$, both counts in $\Delta_k(y; q, a)$ are non-decreasing in $y$, so that $|\Delta_k(y; q, a)| \leqslant D_k(y_0; q, a) + D_k(y_0; q)/\varphi(q)$. Summing over $q$ and using Lemma~\ref{lem:divisorAP} with $q = 1$, we obtain
$$
\sum_{q} \max_{y \leqslant y_0} \left| \Delta_k(y; q, a) \right| \leqslant \sum_{\substack{n \leqslant y_0 \\ n \neq a}} d_k(n) \left( \tau(|n - a|) + O(\log X) \right) + O_a\left( X^{1/2 + \eta} \right) \ll \frac{X}{(\log X)^{A}}.
$$

\textit{Dyadic intervals.} For $y_0 < y \leqslant X$, we split $(y_0, y]$ into the intervals $(x_r, \min(2 x_r, y)]$ with $x_r := 2^r y_0$, where $0 \leqslant r \ll \log\log X$. For each $r$ we put $x := x_r$, so that $X (\log X)^{-A - C_1} \leqslant x \leqslant X$. For large $X$ we have $X^{1/2 + \eta} \leqslant x^{1/2 + \theta}$ and $X^{1/2} (\log X)^{-B} \geqslant x^{1/2} (\log x)^{-B}$, so that the moduli $q$ lie in $O(\log X)$ dyadic ranges $q \sim Q$ covered by Proposition~\ref{prop:dyadic}. Since
$$
\max_{y_0 < y \leqslant X} \left| \Delta_k(y; q, a) \right| \leqslant \left| \Delta_k(y_0; q, a) \right| + \sum_{r} \max_{x_r < y \leqslant 2 x_r} \left| \mathcal{D}_q(d_k; x_r, y) \right|,
$$
where $\mathcal{D}_q(d_k; x, y)$ denotes $\mathcal{D}_q(d_k)$ for the interval $(x, y]$, it suffices to show that for each $r$ and each dyadic range,
\begin{equation}\label{eq:maxy}
\sum_{q \sim Q} \max_{x < y \leqslant 2x} \left| \mathcal{D}_q(d_k; x, y) \right| \ll \frac{x}{(\log x)^{A + 3}}.
\end{equation}

\textit{The maximum over $y$.} Let $A_2 := A + C_2$, and consider the points $y_{\nu} := \min(x + \nu x (\log x)^{-A_2}, 2x)$ with $0 \leqslant \nu \leqslant \lceil (\log x)^{A_2} \rceil$. For $y_{\nu} < y \leqslant y_{\nu + 1}$, the monotonicity of both counts gives
$$
|\mathcal{D}_q(d_k; x, y)| \leqslant |\mathcal{D}_q(d_k; x, y_{\nu})| + |\mathcal{D}_q(d_k; x, y_{\nu + 1})| + \frac{1}{\varphi(q)} \sum_{y_{\nu} < n \leqslant y_{\nu + 1}} d_k(n).
$$
By Lemma~\ref{lem:divisorAP} with $q = 1$, the last sum is $\ll x (\log x)^{-A_2 + O_k(1)}$. We sum over $q \sim Q$, use $\sum_{q} 1/\varphi(q) \ll \log x$, and apply Proposition~\ref{prop:dyadic} with $A_1 := A + A_2 + 3$ at the $O((\log x)^{A_2})$ points $y_{\nu}$. This gives \eqref{eq:maxy}, if $C_2$ is large enough in terms of $A$ and $k$. Summing \eqref{eq:maxy} over $r \ll \log\log X$ and over the $O(\log X)$ dyadic ranges, we obtain
$$
\sum_{\substack{q \leqslant X^{1/2 + \eta} \\ (q, a) = 1}} \max_{y \leqslant X} \left| \Delta_k(y; q, a) \right| \ll_{a, k, A} \frac{X}{(\log X)^{A}}.
$$
This proves Theorem~\ref{thm:main}, and the same argument with the parameters described after \eqref{eq:divparams} proves the remark following it.

\appendix
\section{Numerical constants}\label{app:constants}
In this appendix we collect the numerical constants and the elementary inequalities between them which are used in the proof. All of them can be checked by hand.

\subsection{The determinant estimate}
In Section~\ref{sec:det} we have $H_1 \leqslant Y^{8 \cdot 10^{-6}}$, $H = H_1^2$, $\alpha = 95 \cdot 10^{-6}$, $K = \lceil Y^{2\alpha} \rceil$ and $Y^{1/5} \leqslant P \leqslant 2 Y^{1/5}$. The boundary errors and the non-zero modes satisfy
$$
Y^2 H_1^{9} Y^{-\alpha} \leqslant Y^{2 - 23 \cdot 10^{-6}}, \qquad H^4 Y^{2 - \alpha} \leqslant Y^{2 - 31 \cdot 10^{-6}}, \qquad Y^2 H_1^{16} Y^{2\alpha - 1/2560} \leqslant Y^{2 - 72 \cdot 10^{-6}},
$$
since $1/2560 = 390.625 \cdot 10^{-6}$. All three exponents are less than $2 - 2 \cdot 10^{-5}$.

\subsection{The mixed cube, the model and the uniformity}
In Section~\ref{sec:cube} we have $\sigma = 0.000136$ and $\upsilon = 0.00242$, so that
$$
4 \sigma = 0.000544 < 0.001, \qquad 66 \sigma = 0.008976 < 0.00968 = 4 \upsilon.
$$
In Sections~\ref{sec:model} and \ref{sec:uniformity} we have $R = X^{0.01}$, $T = R^{3/2}$ and $Z = X^{0.00162}$. Then $2R^5 < X$, $X^{3/10}/R = X^{0.29} \geqslant T R^2 = X^{0.035}$ and $R^{16} T = X^{0.175} \leqslant X^{1/2}$. In the proof of Proposition~\ref{prop:U3}, we have $\|F\|_{U^2} \leqslant X^{-0.0025 + o(1)}$, $Z^{3/2} X^{-0.00248} = X^{-0.00005}$ and $Z^{-1/96} = X^{-0.000016875}$, and the four terms give the exponents
$$
\frac{0.000136}{8} = 0.000017, \qquad \frac{0.000068}{4} = 0.000017, \qquad \frac{0.00005}{2} = 0.000025, \qquad 0.000016875,
$$
all of which exceed $1.65 \cdot 10^{-5}$.

\subsection{Amplification and residue classes}
In Section~\ref{sec:amplification} we have $c = 1.6 \cdot 10^{-5}$, $\lambda = c/32 = 5 \cdot 10^{-7}$, $E = L^{1/24}$, $H = L^{0.09}$ and $D_{*} = L^{0.36}$, so that
$$
\frac{E^2}{H} = L^{-1/150}, \qquad \frac{E^4 H^2}{D_{*}} = L^{-1/75}, \qquad \frac{E^6 D_{*} H^4}{L} = L^{-3/100}.
$$
Moreover $H_1 = L^{16} = Y^{8 \cdot 10^{-6}}$, $U = L^{24}$, $Y^{-2c} = L^{-64}$ and $22 \lambda = 1.1 \cdot 10^{-5} < 2 \cdot 10^{-5}$. The condition $Y^{2 \delta_0} \leqslant E$ is equivalent to $\delta_0 \leqslant \lambda/48 = 1/96000000$.

In Section~\ref{sec:central} we have $R = M^{0.01}$, $T_0 = R^{3/2}$ and $W = R^{1/10}$, so that $R^2 T_0 = M^{0.035} \leqslant Y^{0.0351}$ and $W^2 R^{-1/2} = R^{-3/10}$. In the application of Lemma~\ref{lem:BC},
$$
2.0101 \cdot \frac{7}{20} + \frac{1.0202}{4} = 0.958585, \quad 2.0101 \cdot \frac{3}{8} + \frac{1.0202}{8} = 0.8813125, \quad 1.9587 + \frac{0.01001}{2} = 1.963705 < 1.964.
$$

\subsection{The case analysis of Section~\ref{sec:divisor}}
In Section~\ref{sec:divisor} we have $\eta = 10^{-8} < \theta = 1.01 \cdot 10^{-8} < \delta = 1.02 \cdot 10^{-8} < \delta_0 = 1.03 \cdot 10^{-8} < 1/96000000$ and $\varepsilon = 10^{-13}$. For Lemma~\ref{lem:FR} we use
$$
0.16 < \frac{101}{630} - 10^{-4} = 0.16022\ldots, \qquad \frac{1}{2} + \theta < \frac{53}{105} - 10^{-4} = 0.50466\ldots,
$$
and for Theorem~\ref{thm:central} we use $0.3 (1/2 + \delta) < 0.16$. In Lemma~\ref{lem:intervals} we have
$$
\frac{0.41 - 0.499}{2} = -0.0445, \quad \frac{1}{3} - \frac{3}{4} \cdot 0.499 < -0.0409, \quad 0.012 - 0.0409 < -0.028, \quad 0.001 - 0.01 = -0.009.
$$
The following table gives, for each application of Lemma~\ref{lem:tests} in Lemma~\ref{lem:noncentral}, the maximum of the difference between the left-hand side and the right-hand side of each condition over the corresponding region. These maxima were computed by linear programming over the regions defined by \eqref{eq:sumt} with $t_1 + \cdots + t_j = 1$, $1/2 \leqslant \vartheta \leqslant 1/2 + 10^{-8}$ and the stated inequalities, with $1/2 + \delta$ replaced by $1/2$. For (i) we list the maximum of $s'$, which must be less than $4/7$, and the maximum of $k - 3l$, where $k \geqslant l$ are the exponents of the two blocks, which must be negative.
\begin{center}
\begin{tabular}{llll}
\hline
Case & Test & Blocks & Maxima \\
\hline
$j = 3$, $t_1 > 0.41$ & (ii) & $\{i_3\}$, $\{i_1\}$ & $-0.0150$, $-0.1050$ \\
$j = 4$, $t_1 + t_4 > 0.565$ & (ii) & $\{i_4\}$, $\{i_1\}$ & $-0.1850$, $-0.1200$ \\
$j = 4$, $1/2 < t_1 + t_4 \leqslant 0.565$ & (i) & $\{i_1\}$, $\{i_4\}$ & $0.5650$, $-0.0750$ \\
$j = 4$, $t_2 + t_3 > 1/2$ & (i) & $\{i_2\}$, $\{i_3\}$ & $0.5600$, $-0.1400$ \\
$j = 5$, $t_1 + t_2 > 1/2$ & (i) & $\{i_1\}$, $\{i_2\}$ & $0.5200$, $-0.1200$ \\
$j = 5$, $t_3 + t_4 + t_5 > 1/2$ & (iii) & $\{i_3, i_4\}$, $\{i_5\}$ & $-0.0500$, $-0.0086$, $-0.0700$ \\
$j = 6$, $t_1 + t_2 + t_3 > 1/2$ & (i) & $\{i_1, i_2\}$, $\{i_3\}$ & $0.5200$, $-0.1200$ \\
\hline
\end{tabular}
\end{center}
Moreover, on the same regions the maximum of $t_2 + t_3$ for $j = 4$ is $0.56$, the maxima of $t_1 + t_2$ and $t_3 + t_4 + t_5$ for $j = 5$ are $0.52$ and $0.6$, the maxima of $t_1 + t_2 + t_3$ and $t_4 + t_5 + t_6$ for $j = 6$ are $0.52$ and $0.5$, and the region for $j = 7$ is empty. In each case of Lemma~\ref{lem:tests}, the condition $s' > 1/2 + \delta$ holds by the definition of the case, and all the other margins are at least $0.0086$, which is much larger than the losses $O(\varepsilon) + o(1)$ in the exponents.

\section*{AI declaration}
Claude Fable 5.2 and Opus 5.5 (Anthropic) were used in checking the proofs in \cite{PoulyBV1}, \cite{Pei} and \cite{WilliamZhou}, numerical calculations and in the preparation of the manuscript, including language editing and formatting.

\bibliographystyle{plain}
\bibliography{bib}
\end{document}